\documentclass[12pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks,hypertexnames=false,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\gap}{\mathfrak g}
\title[Singular solutions in dimension three]{Singular Solutions of Fully Nonlinear Uniformly Elliptic Equations in Dimension Three}
\hypersetup{pdftitle={Singular Solutions of Fully Nonlinear Uniformly Elliptic Equations in Dimension Three},pdfauthor={}}
\allowdisplaybreaks[2]
\begin{document}

\begin{abstract}
We report a construction by ChatGPT-6.3 Astra of a $C^{1,1}$ viscosity solution $u$ of a uniformly elliptic
equation $F(D^2u)=0$ in $\R^3$ such that $F$ is smooth, $u$ is real
analytic in $\R^3\setminus\{0\}$, and $u$ is not twice differentiable
at $0$. We also report constructions by ChatGPT-6.3 Astra of viscosity solutions whose Hessians grow at the rate
$|\log |x||$ or $|x|^{-\eps}$ near $0$, for every sufficiently small
$\eps>0$.
\end{abstract}
\maketitle

\section{Introduction}

For $n\ge2$, let $\Sym(n)$ denote the space of $n\times n$ real symmetric
matrices. Consider the equation
\begin{equation}\label{eq-u}
                         F(D^2u)=0,
\end{equation}
where $F:\Sym(n)\to\R$ is uniformly elliptic, i.e., for some
$0<\lambda\le\Lambda$,
\begin{equation}\label{eq:ell}
 \lambda\tr N\le F(M+N)-F(M)\le\Lambda\tr N
 \quad\text{for every }M\in\Sym(n)\text{ and }N\ge0.
\end{equation}

A fundamental question in the study of second-order elliptic
equations is the following. Here and throughout the paper, $B_r$ denotes the open ball of radius $r$
centered at the origin.  

\begin{question}\label{q-reg}
Let $u$ be a continuous viscosity solution of \eqref{eq-u} in $B_1$. Must $u$ be in $C^2(B_1)$? 
\end{question}

The answer in dimension two is positive due to a classical result of Nirenberg \cite{Nirenberg} in the 1950s. Over the past two decades, after a series of works progressively bringing down the dimension,
Nadirashvili--Tkachev--Vl\u{a}du\c{t} \cite{NTV} gave a negative answer to this question in dimensions five and higher. The solution in \cite{NTV} is given by $P_5(x)/|x|$, where $P_5$ is
the five-dimensional Cartan isoparametric cubic form. It is homogeneous
of degree two, real analytic away from $0$, and not twice differentiable
at $0$. 
Nadirashvili--Vl\u{a}du\c{t} \cite{NV5} further showed that, for every $0<\delta<1$, $P_5(x)/|x|^{1+\delta}$ solves a uniformly elliptic Hessian equation in the unit ball with a smooth operator.
See also Chu \cite{Chu, Chu-3} for a family of homogeneous of degree two solutions on spaces of traceless symmetric matrices, and more generally, spaces of simple Euclidean Jordan algebras.
Very recently, a negative answer in dimension four was obtained through the AI assistance; see for example \cite{Four,Kim}.

 An important point in Question \ref{q-reg} is that we do not assume convexity or concavity on $F$, since otherwise $u$ must be $C^{2,\alpha}_{\mathrm{loc}}$ by the Evans--Krylov theorem \cite{Evans-82,Krylov-82}.
Some extensions of the Evans--Krylov theorem 
were established by Cabr\'e--Caffarelli \cite{CC-jmpa} and
Caffarelli--Yuan \cite{CY}.

For $F\in C^1$ with uniformly continuous derivative, Armstrong--Silvestre--Smart \cite{ASC} proved that viscosity solutions are locally $C^{2,\alpha}$ outside a relatively closed set of Hausdorff dimension at most $n-\varepsilon$, where $\varepsilon>0$ depends only on $n,\lambda$ and $\Lambda$. Under uniform ellipticity alone, Chu \cite{Chu-1} showed that for $n\ge5$ the set of points at which $u$ has no $C^2$ neighborhood can have positive Lebesgue measure, while the set of points at which $u$ is not twice differentiable still has Hausdorff dimension bounded away from $n$.
For more background and related surveys on Question \ref{q-reg}, see, for example, \cite{Caffarelli1995FullyNE, XX-book, Mooney-review, NTVBook, Teixeira-survey} and references therein.

In dimension three, it was known that there is no singular homogeneous solution $u$ of \eqref{eq-u} through earlier work of Han--Nadirashvili--Yuan
\cite{HNY} and Nadirashvili--Yuan
\cite{NY}.

In this paper, we give a negative answer to Question~\ref{q-reg} in
dimension three. The first main result is as follows.

\begin{theorem}\label{main-thm}
For every sufficiently small $\rho\in(0,1)$, there exist a smooth
uniformly elliptic operator $F:\Sym(3)\to\R$ and a viscosity solution
$u\in C^{1,1}(\R^3)$ of \eqref{eq-u} in $\R^3$ such that $u$ is
real analytic in $\R^3\setminus\{0\}$, and is not twice differentiable
at $0$.
Moreover, for any $s\in(0,1)$,
\begin{equation}\label{eq-bounded}
    u(sx)=s^2u(x)\quad\text{for every }x\in\R^3
\end{equation}
if and only if $s=\rho^k$ for some positive integer $k$.
\end{theorem}

To prove Theorem \ref{main-thm}, we first construct a solution
with a logarithmic singularity as in the following theorem. For $M\in\Sym(3)$, write
$$
       q_M(x):=\tfrac12 x^T M x \quad \text{and}\quad J:=\diag\{ -1,1,-1\}.
$$

\begin{theorem}\label{thm-log}
There exist a smooth uniformly elliptic operator $F:\Sym(3)\to\R$ and
a viscosity solution $U$ of \eqref{eq-u} in $\R^3$ such that $U$ is
real analytic in $\R^3\setminus\{0\}$,
\[
 U\in\bigcap_{0<\nu<1}C^{1,\nu}(B_1),\quad \text{and}\quad
 U\notin C^{1,1}(B_r)\quad\text{for any }r>0. 
\]
Moreover, for some $T>0$,
\begin{equation}\label{eq-period}
 U(\exp(-T)x)=\exp(-2T)\big(U(x)+Tq_J(x)\big)
                       \quad\text{for every }x\in\R^3.
\end{equation}
\end{theorem}

As a consequence of \eqref{eq-period}, the above solution $U$ satisfies
\begin{equation}\label{eq-log}
             D^2 U(x)=J\log(1/|x|)+O(1)\quad\text{as }x\to0 .
\end{equation}

As mentioned above, in dimension five there are homogeneous of degree $2-\delta$
singular solutions for every $0<\delta<1$.
In dimension three, we obtain the following result.

\begin{theorem}\label{thm-power}
There exists $\eps_0\in(0,1)$ such that, for each $\eps\in(0,\eps_0)$,
there exist a smooth uniformly elliptic operator $F:\Sym(3)\to\R$ and
a viscosity solution $u_\eps\in C^{1,1-\eps}(B_1)$ of \eqref{eq-u}
in $B_1\subset\R^3$ such that $u_\eps$ is real analytic in
$B_1\setminus\{0\}$,
\[
 |Du_\eps(x)|\asymp_\eps |x|^{1-\eps} \quad 
 \text{and}\quad
 |D^2u_\eps(x)|\asymp_\eps |x|^{-\eps}\qquad \text{for }0<|x|<1.
\]
In particular, $u_\eps\notin C^{1,\nu}(B_r)$ for
$1-\eps<\nu\le1$ and $0<r<1$. With $T$ as in Theorem~\ref{thm-log},
\[
 u_\eps(\exp(-T)x)=\exp(-(2-\eps)T)u_\eps(x)\quad\text{for every }x\in B_1 .
\]
Furthermore, the ellipticity constants of $F_\eps$ can be chosen independently of $\eps$.
\end{theorem}

Here $\asymp_\eps$ means that the ratio is bounded above and below
by positive constants which may depend on $\eps$.
The operator $F$ may be different in the three theorems. In each case,
we may require that all its derivatives of positive orders be bounded.

We describe the main idea of the proofs. Let $\lambda_1(M)$ be the
largest eigenvalue of $M\in\Sym(3)$. For a matrix we use the
Frobenius norm $\norm M=(\tr(M^TM))^{1/2}$ unless specified otherwise.
We use $|\cdot|$ for the
Euclidean norm.
For $U$ as in Theorem~\ref{thm-log} we will prove, for some $c>0$,
\begin{equation}\label{eq:gap}
 \lambda_1(A-B)\ge c\norm{A-B}\quad\text{for every }A,B\in\cH,
\end{equation}
where $\cH:=\{D^2U(x)\mid x\ne0\}$.

Consider the cubic
\[
             p(v):=v_1v_2v_3\quad 
             \text{and}\quad w_i:=p_i(v)=v_jv_k,
\]
where $i,j,k$ are distinct. The Hessian of $p$ has zero diagonal
and its three mixed entries are $v_1,v_2,v_3$. Thus \eqref{eq:gap}
holds with $U$ replaced by $p$. Indeed, the difference of two
such Hessians has trace zero. For a trace free symmetric matrix
with largest eigenvalue $a$ and smallest eigenvalue $-b$, we have
$a,b\ge0$, $a\le2b$ and $b\le2a$, by summing the three eigenvalues.
Thus its norm is at most $\sqrt3\max(a,b)\le2\sqrt3\min(a,b)$. To obtain \eqref{eq-period} we vary
the graph of $Dp$ on the boundary of $[-1,1]^3$. The reason for
using the cube is the identity
\begin{equation}\label{eq-product}
         1-p^2-\sum_{i=1}^3(v_i^2-w_i^2)=\prod_{i=1}^3(1-v_i^2).
\end{equation}
As we will see in Section~\ref{sec:cube}, the left hand side occurs
when we differentiate the formula defining the solution. Its vanishing
on each face of the cube gives the desired first derivatives. The
main difficulty is to choose the variation so that \eqref{eq:gap}
holds also for Hessians at points on different surfaces.

Once we have $U$, the other two constructions are relatively simple.
In logarithmic radius $t=-\log|x|$, the unbounded part of $D^2U$
is the line $tJ$. For Theorem~\ref{main-thm}, we replace the line
by a closed curve of large period. For Theorem~\ref{thm-power}, we
change the speed along the line by the factor $\exp(\eps t)$.
In either case we make a corresponding change in the bounded part
of the solution. The same estimate on a fixed annulus then applies
to all three functions.

In Section~\ref{sec:formulas} we give the formulas for the three
solutions and reduce the estimates for their Hessians to
Proposition~\ref{prop-main}. In Sections~\ref{sec:cube}
and \ref{sec:controls} we construct a family of functions using
\eqref{eq-product}. Sections~\ref{sec:halfsheets}--\ref{sec:early}
are devoted to the comparisons of their Hessians. We prove
Proposition~\ref{prop-main} in Section~\ref{sec:approx} and complete
the proofs of the three theorems in Section~\ref{sec:end}.

\medskip
\noindent\textit{Guide to the proof.} The proof of
Proposition~\ref{prop-main} is independent of the other results
of Section~\ref{sec:formulas}. After reading its statement one may
go directly to Section~\ref{sec:cube}. To see first why the
piecewise smooth construction suffices, one may instead start at
page~\pageref{sec:approx}, where we list the three properties needed
from Sections~\ref{sec:cube}--\ref{sec:early}.

\medskip
\noindent\textit{Formal verification.} The accompanying Lean~4
development proves Proposition~\ref{prop-main} and
Theorems~\ref{main-thm}--\ref{thm-power}. The comparison before
smoothing is Proposition~\ref{prop-global}. A guide to the formal
statements is given on page~\pageref{sec:verification}.

\section*{AI disclosure}
This paper was generated by AI with little human input. We first used ChatGPT Astra~6.3 to find a computer-assisted proof of the existence of a singular solution in dimension three. We then used the same model to develop a purely analytic proof, write and revise the manuscript, and formalize the arguments in Lean~4. We claim no credit for any of the mathematical discoveries presented here. We welcome independent study of the argument and further work toward a more conceptual exposition.

\section{Construction of the solutions}\label{sec:formulas}

\subsection{The definition of the three functions}
For $A,B\in\Sym(3)$ we write $A\ge B$ if $v^T(A-B)v\ge0$ for every
$v\in\R^3$. For $M\in\Sym(3)$ the Frobenius norm is
$\norm M=(\tr M^2)^{1/2}$. In particular, $|D^2u_\eps|$ in
Theorem~\ref{thm-power} is the Euclidean norm of the array of second
derivatives, which we write as $\norm{D^2u_\eps}$ below.
For $M\in\Sym(3)$ let
\[
 \gap(M):=\min\{\lambda_1(M),\lambda_1(-M)\}.
\]
Thus $\gap(M)>0$ if and only if $M$ has both a positive and a
negative eigenvalue. We shall use
\begin{equation}\label{eq:gap-basic}
 \gap(sM)=|s|\gap(M),\qquad
            |\gap(M)-\gap(N)|\le\norm{M-N}\qquad(s\in\R).
\end{equation}
The first formula uses the interchange of the two entries in the
minimum when $s<0$. For the second, $|p^T(M-N)p|\le\norm{M-N}$ for
$|p|=1$ by Cauchy--Schwarz applied to $M-N$ and $pp^T$.
Maximizing over $p$ gives the same Lipschitz bound for $\lambda_1$.
It holds also after negating the matrices. The minimum of two real
numbers changes by at most the larger of the two changes in absolute
value, giving \eqref{eq:gap-basic}.

We use $D^3 g(x)[\xi,p,p]$ for the trilinear third derivative
evaluated on $\xi,p,p$, so that for fixed $p$ it is the derivative
of $p^T D^2 g(x)p$ in the direction $\xi$. In particular, the
direction $\xi$ of motion in the domain and the vector $p$ testing
a quadratic form need not coincide.

The following is the main point in our construction.

\begin{proposition}\label{prop-main}
There exist $T>0$ and a function $P(t,\omega)$, a trigonometric
polynomial of period $T$ in $t$ with polynomial coefficients in
$\omega\in\Sph^2$, with the following property. Let
\begin{equation}\label{def-U}
 U(x):=tq_J(x)+|x|^2P(t,\omega),\qquad
 t=-\log|x|,\quad \omega=x/|x|,\quad x\ne0 .
\end{equation}
For every $R>1$ there is $c_R>0$ such that
\begin{equation}\label{eq-ann}
 \gap\big(D^2U(x)-D^2U(y)\big)\ge c_R|x-y|
                  \quad\text{if }R^{-1}\le |x|,|y|\le R .
\end{equation}
\end{proposition}

The order of the quantifiers is important. Both $T$ and $P$ are
chosen before $R$. We shall obtain $c_R=c_*/R$ for a single $c_*>0$,
as shown in \eqref{eq:normalized-global}. To help locate the individual
arguments, we spell out the proof in the order in which the conclusions
are used.
\begin{enumerate}[label={\rm(\arabic*)},leftmargin=*]
\item Lemma~\ref{lem-cube} on page~\pageref{lem-cube} gives conditions
on a map of the moving cube which allow us to recover a function
$u_0(x)$ from its graph. Lemma~\ref{lem-cubic} on
page~\pageref{lem-cubic} gives two common directions for testing
third derivatives at a point, even if several faces meet there.
\item Lemma~\ref{lem:period-data} on page~\pageref{lem:period-data}
chooses the motion.
Lemma~\ref{lem:limitingsheets} on page~\pageref{lem:limitingsheets}
checks the two required determinant signs. This verifies the
hypotheses in the preceding step.
\item Proposition~\ref{prop-global} on page~\pageref{prop-global}
uses Sections~\ref{sec:arc} and \ref{sec:early} to show that the
Hessians at any two distinct points are incomparable. Here two
matrices $A,B$ are incomparable if neither $A\ge B$ nor $B\ge A$.
\item Section~\ref{sec:approx} constructs the polynomials $P_N$.
Lemmas~\ref{lem:concentration} and \ref{lem:avgfields} describe
the averaging. Lemma~\ref{lem:local-tests} gives the sign estimates
near any point in any given direction, and
Lemma~\ref{lem:gap-annulus} treats all pairs on a fixed annulus.
The scaling argument on page~\pageref{eq:period-all} then fixes $N$
for all annuli at once.
\end{enumerate}

\subsection{From the logarithmic solution to the other two functions}
Fix $T$ and $P$ as in Proposition~\ref{prop-main} and let $U$ be
given by \eqref{def-U}. We use the same $T$ and $P$ in both
constructions below, for every sufficiently small $\rho$ in
Theorem~\ref{main-thm} and every sufficiently small $\eps$ in
Theorem~\ref{thm-power}. We set all three functions equal to zero
at the origin. For $s\in\R$ let
\begin{equation}\label{def-Us}
 U_s(y):=\exp(2s)U(\exp(-s)y)-s q_J(y).
\end{equation}
For $y\ne0$ write $t=-\log|y|$ and $\omega=y/|y|$.
The logarithmic radius of $\exp(-s)y$ is $t+s$, and multiplying
a quadratic form evaluated there by $\exp(2s)$ gives its value at
$y$. Consequently
\begin{equation}\label{eq:Usformula}
 U_s(y)=tq_J(y)+|y|^2P(t+s,\omega),\qquad
 D^2U_s(y)=D^2U(\exp(-s)y)-sJ .
\end{equation}
In particular $U_{s+T}=U_s$. All mixed derivatives of any fixed order
in $s,y$ are uniformly bounded for $s\in\R$ and $y$ on a fixed
compact annulus, by continuity on the product with $[0,T]$.
For $R^{-1}\le |y|,|y'|\le R$ and $0\le s\le T$, the rescaled
points lie in the annulus for $R'=R\exp(T)$. Subtract the two
Hessians in \eqref{eq:Usformula}. The terms $-sJ$ cancel and
\eqref{eq-ann} gives
\begin{equation}\label{eq:Usuniform}
 \gap(D^2U_s(y)-D^2U_s(y'))
      \ge c_{R'}\exp(-T)|y-y'| .
\end{equation}
By periodicity the estimate holds for all $s$.

We first explain the choice of $u$ in Theorem~\ref{main-thm}.
We would like to replace $tJ$ in \eqref{def-U} by a periodic matrix
$A(t)$. When $t$ is close to $s$, we have
$A(t)-A(s)=(t-s)A'(s)+o(|t-s|)$. To use \eqref{eq-ann}, we would like
$A'(s)$ to have the form $B^TJB$ for some invertible $B$.

For $\theta\in\R$, let
\[
 X=x_1\cos\theta+x_2\sin\theta,\qquad
 Y=-x_1\sin\theta+x_2\cos\theta,
\]
and define $M(\theta)\in\Sym(3)$ and $B(\theta)$ by
\begin{equation}\label{eq-M}
 q_{M(\theta)}(x)=-Y(X/2+x_3),\qquad
             B(\theta)x=(Y,X+x_3,x_3).
\end{equation}
Since $X'=Y$ and $Y'=-X$, we have
\[
 \frac{d}{d\theta}q_{M(\theta)}(x)
     =\tfrac12(X^2-Y^2)+Xx_3=q_J(B(\theta)x).
\]
Equality of the two quadratic forms for all $x$ implies
$M'=B^TJB$ by polarization. The map $B$ is invertible since its last
two components give $x_3$ and $X$, and its first gives $Y$. The
inverse rotation recovers $x_1,x_2$. Both $B$ and $B^{-1}$ are
bounded uniformly by periodicity and continuity. Moreover,
\begin{equation}\label{eq-circle}
    \gap(M(\theta)-M(\phi))\ge c|\theta-\phi|
                         \qquad\text{if }|\theta-\phi|\le\pi .
\end{equation}
In the orthonormal coordinates $X,Y,x_3$, the polynomial
$-XY/2-Yx_3$ has no squared term. Thus $M(\theta)$ has trace zero.
Its third column is $(\sin\theta,-\cos\theta,0)^T$. By the trace
free estimate in the introduction,
\[
 \gap(M(\theta)-M(\phi))
 \ge\frac{|(M(\theta)-M(\phi))e_3|}{2\sqrt3}
 =\frac{|\sin((\theta-\phi)/2)|}{\sqrt3}.
\]
Use $\sin s\ge 2s/\pi$ for $0\le s\le\pi/2$, which follows from
concavity of sine on this interval.

For a direct test, put $m=(\theta+\phi)/2$, $w_z=(\cos m,\sin m,z)$.
Then
\[
 q_{M(\theta)-M(\phi)}(w_z)
  =\sin((\theta-\phi)/2)\big(\cos((\theta-\phi)/2)+2z\big).
\]
For $z=1,-1$ these are the Rayleigh quotients since $|w_z|^2=2$.
When $\theta\ne\phi$ and $|\theta-\phi|\le\pi$ they have opposite
signs and absolute value at least $|\theta-\phi|/\pi$.
Also $|B(\theta)x|^2=Y^2+(X+x_3)^2+x_3^2\le3|x|^2$.
Writing $X=(X+x_3)-x_3$ gives the reverse bound
$|x|^2\le3|B(\theta)x|^2$.

The two terms in \eqref{eq-M} have different roles. The term
$-Yx_3$ alone gives \eqref{eq-circle}, but its derivative is
singular as a quadratic form. Adding $-XY/2$ gives the desired
identity for $M'$. In fact a curve $C\cos\theta+D\sin\theta$
cannot have its derivative congruent to $J$ at every point. Indeed,
the derivatives at $\theta$ and $\theta+\pi$ are negatives of one
another, and $J$ and $-J$ have different numbers of positive eigenvalues.

Given $\rho\in(0,1)$ small, put
\[
 \ell=\log(1/\rho),\qquad \delta=2\pi/\ell,\qquad
 \gamma=mT/\ell,
\]
where $m$ is an integer nearest to $\ell/T$ (either choice in case
of a tie). Since $|m-\ell/T|\le1/2$, we have
$|\gamma-1|\le T\delta/(4\pi)$. The factor $\gamma$ makes the
second term below periodic in $t$ with period $\ell$ after division
by $|x|^2$. In particular if $\ell=mT$ we may take $\gamma=1$. With
$t,\omega$ as in \eqref{def-U}, set
\begin{align}
 u(x)&:=\delta^{-1}q_{M(\delta t)}(x)
                 +|x|^2 U_{\gamma t}(B(\delta t)\omega),\label{def-u}\\
 u_\eps(x)&:=|x|^{-\eps}\big(\eps^{-1}q_J(x)+|x|^2P(t,\omega)\big).
                                                   \label{def-power}
\end{align}
The three functions in \eqref{def-u}, \eqref{def-U} and
\eqref{def-power} are real analytic away from $0$. Indeed $|x|$, $\log|x|$ and
$x/|x|$ are real analytic there, $B(\delta t)\omega$ never vanishes,
and $P$ is a finite polynomial in its angular variables and the
sines and cosines of the time variable. Replacing $x$ by $\rho x$
adds $\ell$ to $t$. In \eqref{def-u} the angles of $M,B$ increase by
$2\pi$ and the subscript of $U$ by $mT$, so the only remaining factor
is $\rho^2$. Thus \eqref{eq-bounded} holds with $s=\rho$, and
iteration gives it for every $s=\rho^k$ with $k$ a positive integer.
To exclude other $s\in(0,1)$ we shall use Lemma~\ref{lem-hess}.

Replacing $x$ by $\exp(-T)x$ adds $T$ to $t$. In
\eqref{def-U} this adds the term $Tq_J(x)$ before multiplication by
$\exp(-2T)$, while in \eqref{def-power} the factor is
$\exp(\eps T)\exp(-2T)$. This proves \eqref{eq-period} and the
scaling identity in Theorem~\ref{thm-power} with the same $T$.
All these identities hold also at $0$ by definition.

\subsection{Differences of Hessians}
The following argument applies to all three functions. When we
apply \eqref{eq:gap} to a function $v$, we take
$\cH=\{D^2v(x)\mid x\ne0\}$.

\begin{lemma}\label{lem-hess}
For $\rho,\eps>0$ sufficiently small,
\eqref{eq:gap} holds for $u,U$ and $u_\eps$ with the same $c>0$.
The map $x\mapsto D^2U(x)$ is one-to-one and has differential of
rank three on $\R^3\setminus\{0\}$. The same is true for $u_\eps$.
For $u$ the differential has rank three, and $D^2u(x)=D^2u(y)$ if
and only if $x=\rho^k y$ for some $k\in\mathbb Z$.
\end{lemma}

\begin{proof}
Denote any of the three functions by $v$ and write
\begin{equation}\label{common}
              v(x)=q_{A(t)}(x)+a(t)|x|^2 U_{\gamma t}(L(t)\omega).
\end{equation}
Here we take $\gamma=1$ for $U,u_\eps$ and use
$U_t(\omega)=P(t,\omega)$. The choices of the coefficients are
\[
\begin{array}{c|ccc|c}
 v&A(t)&a(t)&L(t)&\mu\\ \hline
 u&\delta^{-1}M(\delta t)&1&B(\delta t)&\delta\\
 U&tJ&1&I&0\\
 u_\eps&\eps^{-1}\exp(\eps t)J&\exp(\eps t)&I&\eps .
\end{array}
\]
In each case
\begin{equation}\label{eq-vel}
                   A'(t)=a(t)L(t)^T J L(t).
\end{equation}

\smallskip
\noindent\emph{Step 1. An estimate on annuli.}
For $s\in\R$, $z\ne0$, let
\[
 v_s(z):=\frac{\exp(2s)v(\exp(-s)z)-q_{A(s)}(z)}{a(s)}.
\]
We claim that for every $R>1$,
\begin{equation}\label{eq-freeze}
 \norm{v_s-U_{\gamma s}(L(s)\,\cdot)}_{C^3(\{R^{-1}\le |z|\le R\})}
                       \le C_R\mu .
\end{equation}
Here and below the parameter in the row in question satisfies
$0\le\mu\le1$. For a fixed $R$ the estimate will hold for all
sufficiently small $\mu$, with constants independent of $s$.

To derive it we first record an identity. For real $b,h$,
\[
   U_{b+h}(w)=\exp(2h)U_b(\exp(-h)w)-h q_J(w).
\]
This follows by substituting \eqref{def-Us} twice and using the
degree two of $q_J$. Write $h=-\log|z|$, so $z=\exp(-h)\omega$,
and $b=\gamma s+(\gamma-1)h$. Then $b+h=\gamma(s+h)$.
Applying the identity with $w=L(s+h)\omega$ gives
\[
 |z|^2 U_{\gamma(s+h)}(L(s+h)\omega)
   =U_b(L(s+h)z)-h q_{L(s+h)^TJL(s+h)}(z).
\]
After substitution into \eqref{common}, this last quadratic term
combines with the first one, by \eqref{eq-vel}, to give
\begin{align*}
 a(s)v_s(z)
 &=a(s+h)U_b(L(s+h)z)\\
 &\quad+q_{A(s+h)-A(s)-hA'(s+h)}(z).
\end{align*}
Integrating the derivative of $rA'(s+rh)$ in $0\le r\le1$ gives
\[
 A(s+h)-A(s)-hA'(s+h)=-h^2\int_0^1 r A''(s+rh)\,dr .
\]
This identity is valid for both signs of $h$ and also for $h=0$.
We have proved the exact formula
\begin{equation}\label{eq:exact-rescale}
 \begin{split}
 v_s(z)&=\frac{a(s+h)}{a(s)}
             U_{\gamma s+(\gamma-1)h}(L(s+h)z)\\
       &\quad-h^2\int_0^1 r\,q_{A''(s+rh)/a(s)}(z)\,dr .
 \end{split}
\end{equation}

We give details of the $C^3$ estimate because bounds just for the
values and the Hessians will not suffice for the comparison of two
very close points. In $R^{-1}\le|z|\le R$, all derivatives of $h$ of
orders at most three are bounded by constants depending only on $R$.
In what follows $O_R(\mu)$ in $C^3$ means that the supremum of the
absolute value of the function and of each partial derivative of
orders one through three is at most $C_R\mu$. For a matrix this
is understood entry by entry. Uniformly for $0\le r\le1$ we have
\begin{equation}\label{eq:coef-est}
 \frac{a(s+h)}{a(s)}-1,\quad L(s+h)-L(s),\quad
  (\gamma-1)h,\quad\frac{A''(s+rh)}{a(s)}
               \quad\text{are }O_R(\mu)\text{ in }C^3 .
\end{equation}
Indeed, in the middle row all four expressions vanish. In the last
row the only nonzero expressions are
$\exp(\eps h)-1$ and $\eps\exp(\eps rh)J$. For the first write
$\exp(\eps h)-1=\eps h\int_0^1\exp(\eps h l)\,dl$.
The exponential and its derivatives through order three are bounded
on the annulus for $0\le\eps,r,l\le1$. In the first row the ratio
of the two values of $a$ is one,
\[
 L(s+h)-L(s)=\delta h\int_0^1 B'(\delta s+l\delta h)\,dl,\qquad
       A''(s+rh)=\delta M''(\delta s+r\delta h).
\]
All derivatives of $M,B$ are bounded by periodicity, and
$|\gamma-1|\le T\delta/(4\pi)$. These formulas prove
\eqref{eq:coef-est}. Differentiation of the integrals is permitted
by the uniform bounds just obtained.

For example, if $f$ is one entry of $B'$ or $M''$ and
$w=\delta s+r\delta h$, a third partial derivative of $f(w)$ is
\[
 f'''(w)w_iw_jw_k+
 f''(w)(w_{ij}w_k+w_{ik}w_j+w_{jk}w_i)+f'(w)w_{ijk}.
\]
Here subscripts denote derivatives in $z$. Every derivative of $w$
in this formula is $r\delta$ times the corresponding derivative of $h$.
The prefactor $\delta$ outside $f$ in the preceding formulas is
preserved even when all three derivatives fall on the other factors.
The same bounds hold on the slightly larger annulus obtained by
replacing $R$ by $2R$, so they also justify the differentiations at
the two boundary spheres.

For clarity about the composition in \eqref{eq:exact-rescale}, let
$\Psi(b,w)=U_b(w)$, $Z=(\gamma s,L(s)z)$ and
$\Delta Z=((\gamma-1)h,(L(s+h)-L(s))z)$. The spatial part of $Z$ has
length between $1/(CR)$ and $CR$, since $L,L^{-1}$ are uniformly
bounded. By \eqref{eq:coef-est}, for small $\mu$ the spatial part
of $Z+l\Delta Z$ stays between $1/(2CR)$ and $2CR$, $0\le l\le1$.
Use
\[
          \Psi(Z+\Delta Z)-\Psi(Z)=\int_0^1 D\Psi(Z+l\Delta Z)[\Delta Z]\,dl ,
\]
where $D\Psi$ denotes the differential of $\Psi$. Every derivative
of order at most three of the integrand contains a factor $\Delta Z$ or
one of its derivatives. This factor is $O_R(\mu)$, while the
other factors involve only derivatives of $\Psi$ through order
four and derivatives of $Z+l\Delta Z$ of orders one through three.
They are bounded independently of $s$ by \eqref{eq:Usformula} and
\eqref{eq:coef-est}. Thus the difference is $O_R(\mu)$ in $C^3$.
Multiplying by the ratio of the two values of $a$ and estimating
the integral of quadratic forms by \eqref{eq:coef-est} proves
\eqref{eq-freeze}.

In the power case it is useful to see explicitly how the pole at
$\eps=0$ disappears. Put
\[
 E_1(p)=\int_0^1 e^{rp}\,dr,\qquad
 E_2(p)=\int_0^1(1-r)e^{rp}\,dr .
\]
Then $e^p=1+pE_1(p)=1+p+p^2 E_2(p)$, also for $p=0$.
With $h=-\log|z|$ and $P_s(z)=|z|^2P(s+h,z/|z|)$ we have
\[
 v_s(z)=U_s(z)+\eps\big\{
 h^2 E_2(\eps h)q_J(z)+h E_1(\eps h)P_s(z)\big\}.
\]
Indeed the coefficient of $q_J$ in $v_s$ is
$(e^{\eps h}-1)/\eps$ and that of $P_s$ is $e^{\eps h}$.
The expression in braces is smooth jointly in $\eps,s,z$ for $z\ne0$.
Thus on a fixed closed annulus we may bound its first three spatial
derivatives by taking $0\le\eps\le1$ and $0\le s\le T$.

For the bounded solution the integer $m$ may change as $\delta$
decreases. To see why this causes no loss of uniformity, let
$\theta=\delta s\bmod 2\pi$, $p=\gamma s\bmod T$ and
$\lambda=(\gamma-1)/\delta$. Directly from \eqref{def-u},
\[
 \begin{aligned}
 v_s(z)&=h\int_0^1 q_{M'(\theta+r\delta h)}(z)\,dr\\
       &\quad + |z|^2 U_{p+(1+\lambda\delta)h}
                  \big(B(\theta+\delta h)\omega\big).
 \end{aligned}
\]
The first term is the difference of the two quadratic forms divided
by $\delta$, with its value at $\delta=0$ supplied by continuity.
Hold $\theta,p,\lambda$ fixed. At $\delta=0$ the first term is
$h q_J(B(\theta)z)$, and the identity preceding
\eqref{eq:exact-rescale} gives $U_p(B(\theta)z)$ for the sum.
On the product of the annulus with $[0,2\pi]\times[0,T]$,
$|\lambda|\le T/(4\pi)$ and $0\le\delta\le1$, the mixed derivatives
with one $\delta$ derivative and at most three $z$ derivatives are
bounded. Integration in $\delta$ gives \eqref{eq-freeze} for every
allowed $m$, without differentiating $m$ or a choice of representative
of either angle.

By differentiating the definition of $v_s$ twice in $z$, with $s$
held fixed, we find
\begin{equation}\label{eq:hs-rescale}
             D^2v(\exp(-s)z)=A(s)+a(s)D^2 v_s(z).
\end{equation}
At $s=t$, $z=\omega$, use \eqref{eq-freeze} with $R=2$ and the
uniform bounds on $U_{\gamma t}$ at the points $L(t)\omega$.
There is a constant $C_0$, fixed before any larger annulus is chosen,
such that
\begin{equation}\label{eq-rough}
                    \norm{D^2v(x)-A(t)}\le C_0 a(t).
\end{equation}
In particular, the middle row gives a direct estimate of the
remainder in \eqref{eq-log}. We shall also deduce \eqref{eq-log}
from \eqref{eq-period} and $C^2$ regularity off the origin in the
proof of Theorem~\ref{thm-log}.

\smallskip
\noindent\emph{Step 2. Pairs with a large difference of logarithmic radii.}
Write $t=-\log|x|$, $s=-\log|y|$. When $v=u$ the Hessian is
unchanged under multiplication of $x$ by any power of $\rho$,
by differentiating $u(\rho x)=\rho^2u(x)$ twice and iterating in
both directions. This adds a multiple of $\ell=2\pi/\delta$ to $t$.
Choose that multiple so that $|t-s|\le\pi/\delta$ and use the same
notation for the adjusted point. In all three cases interchange
$x,y$ if necessary to have $d=t-s\ge0$, which is allowed by
\eqref{eq:gap-basic}.

Explicitly, before interchanging the points, take
$k=\lfloor(s-t)/\ell+1/2\rfloor$ and replace $x$ by $\rho^k x$.
The new difference is $t+k\ell-s\in(-\ell/2,\ell/2]$.
The invariance for negative $k$ follows by applying the one-step
identity at $\rho^{-1}x$. If the adjusted points coincide, the
original points satisfy $x=\rho^{-k}y$, irrespective of the
interchange.

Let $b=d$ in the first two rows and
$b=(1-\exp(-\eps d))/\eps$ in the last row. There exist
$c_1,C_1>0$, independent of $s,t$ and $\mu$, such that
\[
 \gap(A(t)-A(s))\ge c_1a(t)b,\qquad
              \norm{A(t)-A(s)}\le C_1a(t)b.
\]
In the last two rows $A(t)-A(s)=a(t)bJ$ and $\gap(J)=1$.
In the first row divide \eqref{eq-circle} by $\delta$, using
$\delta|t-s|\le\pi$. The upper bound follows by integrating $M'$
and using its uniform bound.

Choose $D_0>1$ so large that $c_1 D_0>8C_0$. If $d\ge D_0$
then $b\ge D_0/2$, provided $\eps D_0\le\log2$ in the last row.
Indeed in that row
$b=\int_0^d\exp(-\eps r)\,dr\ge D_0\exp(-\eps D_0)$.
By \eqref{eq-rough} the error in replacing the difference of
Hessians by $A(t)-A(s)$ is bounded by
\[
   C_0(a(t)+a(s))\le2C_0a(t)\le (c_1/2)a(t)b,
\]
where we used $a(s)\le a(t)$. For $Q=D^2v(x)-D^2v(y)$ this yields
\[
     \gap(Q)\ge(c_1/2)a(t)b>0,\qquad
                    \norm Q\le(C_1+c_1/2)a(t)b.
\]
In particular $\gap(Q)\ge c_1\norm Q/(2C_1+c_1)$.

One can also compare the two power coefficients without integrating.
If $p\ge q>0$ and $p/q=\exp(\eps d)$, then
\[
 \frac{p-q}{\eps p}\ge\frac{d}{1+\eps d}.
\]
Indeed $p/q\ge1+\eps d$. For $d\ge D_0$ the right hand side is
at least $D_0/(1+\eps D_0)$ by cross multiplication. Hence even
$\eps D_0\le1$ suffices for the lower bound $D_0/2$.

\smallskip
\noindent\emph{Step 3. Pairs with a bounded difference of logarithmic radii.}
If $0\le d\le D_0$, put $x=\exp(-s)z$, $y=\exp(-s)z'$. Then
$|z|=\exp(-d)$ and $|z'|=1$. To allow variation in all directions
we prove the estimate on the larger set
\[
      \mathcal A=\{z\mid m\le |z|\le2\},\qquad
                        m=\tfrac12\exp(-D_0).
\]
For fixed $s$ write $W_s(z)=U_{\gamma s}(L(s)z)$. We first claim
\begin{equation}\label{eq:frozen-gap}
       \gap(D^2 W_s(z)-D^2 W_s(z'))\ge c_2 |z-z'|
                           \quad(z,z'\in\mathcal A)
\end{equation}
for some $c_2>0$ independent of $s$ and $\mu$. Take $K\ge1$ bounding
the operator norms of $L=L(s)$ and $L^{-1}$. Apply
\eqref{eq:Usuniform} on the annulus with parameter $R=2K/m$ to
$Lz,Lz'$ and use $|Lz-Lz'|\ge K^{-1}|z-z'|$. The required Hessian
difference is $L^T Q L$, with $Q$ the difference in
\eqref{eq:Usuniform}. For $z\ne z'$ take a unit eigenvector $w$
for the positive largest eigenvalue of $Q$ and test on
$L^{-1}w/|L^{-1}w|$. This gives a value
$\lambda_1(Q)/|L^{-1}w|^2\ge K^{-2}\lambda_1(Q)$.
Apply the same argument to $-Q$. These two tests prove
\eqref{eq:frozen-gap} with a loss of at most $K^3$ in the constant,
including the change of distance. For $z=z'$ the inequality is automatic.

We detail the upper bounds for differences of Hessians on an annulus.
If $\norm{D^2 g}$ and $\norm{D^3g}$ are bounded by $B$ on
$m/2\le|z|\le3$, with the norm of the third derivative taken as
the maximum Frobenius norm of its contractions with unit vectors,
then
\[
 \norm{D^2g(z)-D^2g(z')}\le \max\{1,4/m\} B |z-z'|
                                           \quad(z,z'\in\mathcal A).
\]
If $|z-z'|\le m/2$, the segment stays in the larger annulus by the
triangle inequality, and the fundamental theorem of calculus
gives the estimate. Otherwise $2B\le (4B/m)|z-z'|$.
For $g=W_s$ use the uniform derivative bounds following
\eqref{eq:Usformula}. For $g=v_s-W_s$ use \eqref{eq-freeze}
on a fixed annulus containing $m/2\le|z|\le3$. We obtain upper
bounds $C_2|z-z'|$ and $C_3\mu|z-z'|$, respectively.
Now choose $\mu$ so small that $C_3\mu\le c_2/2$ and all the
preceding bounds hold. This is possible because $D_0,m$ were fixed
using only the estimate on the annulus with $R=2$ in Step 1 and
the constants of Step 2. By \eqref{eq:gap-basic} and
\eqref{eq:frozen-gap}, for $Q_s=D^2v_s(z)-D^2v_s(z')$,
\begin{equation}\label{eq-small}
        \gap(Q_s)\ge(c_2/2)|z-z'|,\qquad
                \norm{Q_s}\le (C_2+c_2/2)|z-z'|.
\end{equation}

\smallskip
\noindent\emph{Step 4. Equality and the rank assertion.}
By \eqref{eq:hs-rescale} the original Hessian difference is
$a(s)Q_s$. As $a(s)>0$, Steps 2 and 3 give \eqref{eq:gap} with
\[
           c=\min\{c_1/(2C_1+c_1),c_2/(2C_2+c_2)\}>0 .
\]
They also show that equality of the Hessians requires $z=z'$ in
Step 3. Thus the points are the same after the possible adjustment
by a power of $\rho$. Conversely that adjustment preserves $D^2u$,
which proves the equivalence in the statement.

There is also a local estimate in the original coordinates. Fix
$y\ne0$ and let $s=-\log|y|$. If $|x-y|<|y|/2$, both
$z=e^s x$ and $z'=e^s y$ belong to $\mathcal A$, since
$1/2<|z|<3/2$ and $|z'|=1$. We need no adjustment by a period here.
Using $\norm Q\ge\gap(Q)$ and \eqref{eq-small} gives
\[
 \norm{D^2v(x)-D^2v(y)}
       \ge \tfrac12 c_2 a(s)e^s|x-y|.
\]
In particular the lower bound is in every direction at $y$, including
directions tangent to the sphere of radius $|y|$.

Finally fix $y\ne0$, $s=-\log|y|$, $z'=y/|y|$ and a unit vector
$\xi$. Apply \eqref{eq-small} with $z=z'+l\xi$ for small $l>0$,
divide by $l$ and let $l\downarrow0$. By continuity of $\gap$,
\[
              \gap(D^3v_s(z')[\xi,\cdot,\cdot])\ge c_2/2 .
\]
The left hand tensor inside $\gap$ equals
$\exp(-s)D^3v(y)[\xi,\cdot,\cdot]/a(s)$ by \eqref{eq:hs-rescale}.
Thus the differential of $x\mapsto D^2 v(x)$ at $y$ has trivial
kernel, hence rank three. This concludes the proof.
\end{proof}

\section{The cubic \texorpdfstring{$v_1v_2v_3$}{v1 v2 v3}}\label{sec:cube}

We start the construction in Proposition~\ref{prop-main}. Our first
function $u_0$ will be smooth on pieces and twice continuously
differentiable across their boundaries. For this function we need to
control the third derivatives from \emph{all} the pieces meeting at
a point. Lemma~\ref{lem-cubic} gives this control.

In Sections~\ref{sec:cube}--\ref{sec:early} we use $t$ as a parameter
of a family of surfaces. It need not equal $-\log|x|$. Increasing $t$
by $8$ will decrease $\log |x|$ by a fixed positive number $T$.

\smallskip
\noindent\emph{Notation for the construction.}
The following list separates the independent variables from the
quantities obtained by solving equations. It also records where to
find the formulas when they are used in the comparison arguments.
\begin{center}
\small
\begin{tabular}{@{}p{.235\linewidth}p{.54\linewidth}l@{}}
\hline
Variables & Meaning & Formula\\
\hline
$t,v$ & Time and a point of the cube boundary, the three independent parameters on a face & \eqref{eq:u}\\
$h_i,\beta$ & Prescribed functions of time once $e$ and the four parameters have been chosen & \eqref{eq:periodtable}\\
$m_l,n_l,c_l$ & Solutions of ordinary differential equations in $t$, $0\le l\le3$ & \eqref{eq:cubeevol}\\
$X,P$ & Four position and four gradient coordinates before division by $X_0$ & \eqref{eq-XP}\\
$x,y$ & Position in $\R^3$ and the proposed gradient $Du_0(x)$ & \eqref{eq:u}\\
$D(v),\mathcal P$ & Determinants at fixed time and on a moving face, with positive factors removed & \eqref{cubicjac}, \eqref{eq:facepolynomial}\\
$\mathcal H^0,\mathcal H$ & Derivatives of $y$ with respect to $x$ at fixed time and on a moving face & \eqref{eq:postnormal}\\
$z_i=\lambda_i v_i$ & Rescaled cube coordinates used to compare two points & \eqref{eq:arc-lambda}\\
$G_t,\mathcal K$ & The two slopes after a common linear change of the three position and gradient pairs & \eqref{eq:arcG}, \eqref{eq:arcDnegative}\\
\hline
\end{tabular}
\end{center}
In particular, the variable $v$ will sometimes vary in the full cube
at a fixed $t$. This gives a convenient auxiliary derivative
$\mathcal H^0$. The Hessian of $u_0$ is $\mathcal H$, obtained by
varying $t$ and only the two free coordinates on the face. The two
derivatives can differ even at the same parameter.

\subsection{A change of variables}
Let $\mathcal C=[-1,1]^3$ and put $p=v_1v_2v_3$, $w=Dp$.
Unless indicated otherwise, $(i,j,k)$ is a cyclic permutation of
$(1,2,3)$. Thus $w_i=v_jv_k$ and $v_iw_i=p$. We first describe
why we use four pairs of variables to construct a function of
three variables.

At $(1,v_1,v_2,v_3)$ the function $X_1X_2X_3/X_0$ has gradient
$(-p,w_1,w_2,w_3)$. For the position $X$ and gradient $P$ of
any function $g$ homogeneous of degree two, Euler's identity
$X\cdot P=2g(X)$ gives $X\cdot dP-P\cdot dX=0$ by differentiation.
In each pair $(X_l,P_l)$ the expression $X_l\,dP_l-P_l\,dX_l$
is a determinant, so it is unchanged by a fixed linear map of
determinant one in that pair. We want to let the maps vary with $t$.
This gives one more identity to check, in the direction of $t$.
It will hold precisely where we need it, on the boundary of the cube.

Let $h_1,h_2,h_3,\beta$ be smooth periodic functions of period $8$
with $h_i>0$. Set $H=h_1+h_2+h_3$, $L_0=H$, $L_i=H-2h_i$.
For $0\le l\le3$ consider
\begin{equation}\label{eq:cubeevol}
 \binom{m_l}{n_l}'=
 \begin{pmatrix}L_l&-\beta\\-\beta&-L_l\end{pmatrix}
 \binom{m_l}{n_l},\qquad
 c_i'=-\beta/m_i^2,\qquad c_0'=\beta/m_0^2.
\end{equation}
In this section we assume the following properties, which we
will arrange in Section~\ref{sec:controls}.
\begin{itemize}
\item $m_l>0$ for $0\le l\le3$, and $|n_0|<m_0$.
\item The pairs $(m_i,n_i)$, $1\le i\le3$, are periodic of period
$8$, and $(m_0,n_0)(t+8)=\exp(T)(m_0,n_0)(t)$ for some $T>0$.
\item With $c_i(0)=0$ we have $\diag(c_1(8),c_2(8),c_3(8))=J$.
\end{itemize}
We choose $c_0(t)=-\int_t^\infty\beta(s)/m_0(s)^2\,ds$. Indeed
the integrals of the absolute value on successive intervals of
length $8$ form a geometric sequence with ratio $\exp(-2T)<1$.
By a shift in the integral, and by periodicity of $c_i'$,
\[
 c_0(t+8)=\exp(-2T)c_0(t),\qquad c_i(t+8)=c_i(t)+J_{ii}.
\]
If $k_l=n_l/m_l$, the quotient rule in \eqref{eq:cubeevol} yields
\begin{equation}\label{eq-ratio}
 k_l'=-\beta(1-k_l^2)-2L_l k_l,\qquad m_l'/m_l=L_l-\beta k_l.
\end{equation}

For the moment allow $v$ to range over the whole cube and set
\begin{align}
 X_0&=m_0+n_0p,& X_i&=m_i v_i+n_i w_i,\notag\\
 P_0&=c_0 X_0-p/m_0,& P_i&=c_i X_i+w_i/m_i.\label{eq-XP}
\end{align}
Since $|p|\le1$, $X_0\ge m_0-|n_0|>0$. Write
\begin{equation}\label{eq:u}
       x_i=\frac{X_i}{X_0},\qquad y_i=\frac{P_i}{X_0},\qquad
       u_0(x)=\frac{X\cdot P}{2X_0^2}.
\end{equation}
The last equality is to be used only for $v\in\partial\mathcal C$.
Until Lemma~\ref{lem-cube} proves that $x$ determines $(t,v)$ there,
let $g_0(t,v)$ denote the right hand side.

Here is a useful way to differentiate the formulas. Set
$\epsilon_0=-1$, $\epsilon_i=1$ and
\[
 r_0=\binom{1}{p},\quad r_i=\binom{v_i}{w_i},\quad
 \mathcal G_l=\begin{pmatrix}
 m_l&n_l\\ c_lm_l&c_ln_l+\epsilon_l/m_l
 \end{pmatrix},\quad
 B_l=\begin{pmatrix}L_l&-\beta\\-\beta&-L_l\end{pmatrix}.
\]
Thus $(X_l,P_l)^T=\mathcal G_l r_l$ and
$\det\mathcal G_l=\epsilon_l$. The sign in pair zero accounts
for our use of $(1,p)$ in place of $(1,-p)$. We have
$\mathcal G_l'=\mathcal G_l B_l$. For the first row this follows by
symmetry of $B_l$. For the second row, suppress the index $l$ and
use $c'=-\epsilon\beta/m^2$ to get
\[
 \begin{split}
 (cm)'&=Lcm-\beta(cn+\epsilon/m),\\
 (cn+\epsilon/m)'&=-\epsilon\beta n/m^2+c(-\beta m-Ln)
                       -\epsilon(Lm-\beta n)/m^2\\
                  &=-\beta cm-L(cn+\epsilon/m).
 \end{split}
\]

For $Z=(X,P)$ and $W=(W_X,W_P)$ put
$\Omega(Z,W)=X\cdot W_P-P\cdot W_X$.
At fixed $t$ we have
\[
 \Omega(Z,dZ)=\sum_{l=0}^3\epsilon_l\det[r_l,dr_l]
       =-dp+\sum_i(v_i\,dw_i-w_i\,dv_i)=0.
\]
In fact $\sum w_i\,dv_i=dp$ and differentiating
$\sum v_iw_i=3p$ gives $\sum v_i\,dw_i=2dp$.
At fixed $v$ the determinant for the $l$th pair is now
$\epsilon_l\det[r_l,B_l r_l]$. For a column $(a,b)^T$ the latter
determinant before multiplication by $\epsilon_l$ equals
$-\beta(a^2-b^2)-2L_lab$. As $\sum_{i=1}^3 L_i=H$, this gives
\[
 \Omega(Z,Z_t)=\beta\Big(1-p^2-\sum_i(v_i^2-w_i^2)\Big)
                 =\beta\prod_{i=1}^3(1-v_i^2)
\]
by \eqref{eq-product}. This vanishes on every face, including when
the two free coordinates are extended past the edges of the face.

Dividing $Z$ by $X_0$ multiplies $\Omega(Z,dZ)$ by $X_0^{-2}$,
since $\Omega(Z,Z)=0$. Thus on each face
\[
 0=d(P_0/X_0)+x\cdot dy-y\cdot dx,\qquad
 2g_0=P_0/X_0+x\cdot y,\qquad dg_0=y\cdot dx .
\]
Finally, when $t$ increases by $8$, $X_0$ is multiplied by $\exp(T)$
and $P_0$ by $\exp(-T)$, while $X_i$ is fixed and $P_i$ is replaced
by $P_i+J_{ii}X_i$. Using the preceding formula for $2g_0$ we obtain
\begin{equation}\label{eq:scaling}
 (x,y,u_0)\ \longmapsto\
 \big(\exp(-T)x,\exp(-T)(y+Jx),\exp(-2T)(u_0+q_J(x))\big).
\end{equation}

\subsection{The projection onto the \texorpdfstring{$x$}{x} variables}
We need two determinants. At fixed $t$ we vary all three coordinates
of $v$. On a moving face $v_i=\pm1$ we vary $t,a,b$, where $a=v_j$,
$b=v_k$. Subscripts on a function of these variables indicate
partial derivatives. Unless specified otherwise all derivatives
with respect to $v$ are taken at fixed time.

Each component of $Z$ is affine in each variable $v_l$ separately.
Define $\widehat Z(v)=p(v)Z(1/v_1,1/v_2,1/v_3)$ for nonzero
coordinates and extend by polynomial expansion. This operation
interchanges $1,p$ and $v_i,w_i$. We claim
\begin{equation}\label{eq-Zt}
            Z_t=HZ-2\sum_i h_i v_i Z_{v_i}-\beta\widehat Z .
\end{equation}
Indeed $H-2\sum_i h_i v_i\partial_{v_i}$ multiplies $1,p,v_l,w_l$
for $l\in\{1,2,3\}$ by $H,-H,L_l,-L_l$ respectively.
Together with the interchange just described, the right hand side
in pair $l$ is exactly $\mathcal G_l B_l r_l$ for $0\le l\le3$.

On the face $v_i=\pm1$ we have
\begin{equation}\label{eq-hat}
 \widehat Z=v_i\big(abZ+(1-a^2)b Z_a+(1-b^2)a Z_b
                          +(1-a^2)(1-b^2)Z_{ab}\big).
\end{equation}
For $ab\ne0$ use the exact expansion
$Z(a+s,b+r)=Z+sZ_a+rZ_b+srZ_{ab}$ with $s=1/a-a$, $r=1/b-b$
and multiply by $v_i ab$. Both sides are polynomials, so the formula
also holds when $ab=0$.

We record the corresponding formula after division by $X_0$.
For $W=(x,y)$, or any constant linear image of this pair, we have
\begin{equation}\label{eq:face-time-reduced}
 W_t\equiv -v_i\big(2h_i W_{v_i}+
       \beta(1-a^2)(1-b^2)W_{ab}\big)
 \pmod{\operatorname{span}\{W_a,W_b\}}.
\end{equation}
Indeed the difference in \eqref{eq:face-time-reduced} is a linear
combination of $W_a,W_b$. To see this, first use \eqref{eq-Zt}
and \eqref{eq-hat} for $Z$. Write $Z=X_0\widetilde Z$.
When expanding $Z_{ab}$ the extra terms are
$(X_0)_a\widetilde Z_b+(X_0)_b\widetilde Z_a+(X_0)_{ab}\widetilde Z$.
Collecting terms, the coefficient of $\widetilde Z$ must vanish
because its zeroth position is $1$ and every derivative of this
position is zero. The other two extra terms are allowed in the
congruence. Divide by $X_0$ and retain the indicated components.

Write $\mathcal X=(1+k_0p,v_1+k_1w_1,v_2+k_2w_2,v_3+k_3w_3)^T$
and set
\[
 D(v)=\det[\mathcal X,\mathcal X_{v_1},\mathcal X_{v_2},\mathcal X_{v_3}].
\]
For any three parameters $r,s,u$ we have
\[
 \det[X,X_r,X_s,X_u]=X_0^4\det[x_r,x_s,x_u].
\]
This follows by subtracting $(X_0)_r X/X_0$ from the second column
and similarly for the last two columns, then factoring $X_0$ from
each column. In particular
\[
 X_0^4\det D_vx=(m_0m_1m_2m_3)D(v).
\]
On $v_i=\pm1$ we have
\begin{equation}\label{eq:orientation}
 \frac{-v_i\det[X,X_t,X_a,X_b]}{m_0m_1m_2m_3}
    =2h_i D(v)+\beta(1-a^2)(1-b^2)(k_i-k_0)(1-k_j k_k).
\end{equation}
In fact insert \eqref{eq-Zt}--\eqref{eq-hat} in the second column.
The columns proportional to $X,X_a,X_b$ contribute zero. The term
with $X_{v_i}$ gives $2h_iD(v)$ since $v_i^2=1$ and $(i,j,k)$
has positive sign. For the remaining determinant, write
$\mathcal X=A+aB+bC+abD_0$ at fixed time on this face. Then
\[
 \det[\mathcal X,\mathcal X_{ab},\mathcal X_a,\mathcal X_b]
       =\det[A,D_0,B,C]
       =\det\begin{pmatrix}1&k_0v_i\\v_i&k_i\end{pmatrix}
        \det\begin{pmatrix}1&k_jv_i\\k_kv_i&1\end{pmatrix}.
\]
Here we subtracted multiples of $D_0$ from the last two columns,
then reduced the first column to $A$, ordering rows as $0,i,j,k$.
This proves \eqref{eq:orientation}.

\subsection{Recovering the parameters from the position}

\begin{lemma}\label{lem-cube}
Suppose that for every $t$ we have $D(v)>0$ on $\mathcal C$ and
the right hand side of \eqref{eq:orientation} is positive on each face.
Then $(t,v)\mapsto x$ is a homeomorphism from $\R\times\partial\mathcal C$
onto $\R^3\setminus\{0\}$. The function in \eqref{eq:u} belongs to
$C^{2,1}_{\rm loc}(\R^3\setminus\{0\})$ with $Du_0=y$, and has smooth
extensions from the individual closed faces locally at every point.
\end{lemma}

\begin{proof}
Denote the map by $\Phi$. We will first show that near each parameter
the map has a continuous inverse. We include the argument at the
edges and vertices since the inverse function theorem on a single
face does not by itself give this conclusion.

\smallskip
\noindent\emph{Step 1. Nonvanishing and individual faces.}
At the center of face $v_i=\pm1$, putting $a=b=0$ in the columns
defining $D$ gives $D=1-k_jk_k>0$. If $x=0$ anywhere on this face,
we would have $a+k_jv_i b=b+k_kv_i a=0$. The determinant of these
two equations is $1-k_jk_k$, so $a=b=0$. But then $X_i=m_i v_i\ne0$.

At any point of the closed face, $x$ is a smooth function of $t,a,b$
on an open neighborhood in $\R^3$, since $X_0>0$ there after
shrinking the neighborhood. By \eqref{eq:orientation},
$\det[x_t,x_a,x_b]\ne0$. The inverse function theorem gives a smooth
local inverse of this extension. In particular $\Phi$ is a local
homeomorphism in the relative interior of each face times $\R$.

\smallskip
\noindent\emph{Step 2. A common coordinate at an edge or vertex.}
Fix $(t_*,v^*)$ and put $I=\{l:|v_l^*|=1\}$, where $|I|\ge2$.
There is a \emph{constant} vector $d\in\R^3$ such that at this point,
for $W=(x,y)$,
\begin{equation}\label{eq:cubedirection}
 W_t=D_v W\,d,\qquad d_l=-2h_l(t_*)v_l^*\quad(l\in I).
\end{equation}
At a vertex $\widehat Z=pZ$, so this follows by dividing
\eqref{eq-Zt} by $X_0$ as above. At an open edge $I=\{i,j\}$,
\eqref{eq-hat} reads
\[
 \widehat Z=pZ+v_i v_j(1-v_k^2)Z_{v_k}.
\]
Thus the same calculation gives the missing component
\[
 d_k=-2h_k(t_*)v_k^*-\beta(t_*)v_i^*v_j^*(1-(v_k^*)^2).
\]

Write $s=t-t_*$ and use the three coordinates
\[
 z=v+s d .
\]
To invert this formula near $z=v^*$, set
\[
 s_l(z)=\frac{1-v_l^*z_l}{2h_l(t_*)}\quad(l\in I),\qquad
 s(z)=\min_{l\in I}s_l(z),\qquad v(z)=z-s(z)d.
\]
Indeed near the given point the coordinates in $I$ retain their
signs and any coordinate outside $I$ has absolute value less than
one. Hence $v\in\partial\mathcal C$ means that
\[
 v_l^*v_l=v_l^*z_l+2h_l(t_*)s\le1\quad(l\in I)
\]
with equality for at least one $l$. Since all $h_l$ are positive
these conditions are equivalent to the minimum formula. Conversely
$s(z)\to0$ and $v(z)\to v^*$ as $z\to v^*$, so the signs and
strict inequalities used here hold on a sufficiently small ball.
This proves that the displayed formulas give a continuous inverse
there. In particular the branch with $s=s_l(z)$ corresponds to
the face $v_l=v_l^*$.

For each $l\in I$ let
\[
 F_l(z)=x(t_*+s_l(z),z-s_l(z)d).
\]
Each $F_l$ is smooth on a common ball about $v^*$, using the extension
of the face from Step 1. The function $F$ defined using $s(z)$ is
continuous and at each point equals one of the $F_l$. At $v^*$ all
these maps have the same derivative
\[
 D F_l(v^*)=D_v x+(x_t-D_vx\,d)\,D s_l=D_vx=:A
\]
by \eqref{eq:cubedirection}. The matrix $A$ is invertible since
$D(v^*)>0$.
Here the formula for $F_l$ makes sense even when $s_l$ does not
give the minimum. Indeed the $l$th component of $z-s_l(z)d$ is
$z_l+v_l^*(1-v_l^*z_l)=v_l^*$. The other two components are free
in the extended face. If several indices give the minimum, the
corresponding pairs $(t,v)$ coincide, so all the formulas agree
there, both for $x$ and for $y$.

\smallskip
\noindent\emph{Step 3. Local inversion of the joined faces.}
We use the following elementary observation twice. If $F$ is
continuous on a ball and at each point agrees with one of finitely
many functions with Lipschitz constant at most $L$, then $F$ has
Lipschitz constant at most $L$. In fact fix a point $q$. By continuity,
any function whose value at $q$ differs from $F(q)$ is excluded in
some neighborhood of $q$. There are only finitely many such
functions. Thus $|F(z)-F(q)|\le L|z-q|$ for all $z$ close enough
to $q$. For any segment in the ball, start at one endpoint and take
the supremum of the lengths up to which this estimate holds from
that endpoint for every point of the segment. By continuity the
estimate holds at the supremum. The local estimate there and the
triangle inequality extend it unless we have reached the other
endpoint.

For $w$ close to zero write
\[
 A^{-1}(F(v^*+w)-F(v^*))=w+R(w).
\]
The corresponding smooth remainders $R_l$ obtained from $F_l$
vanish together with their derivatives at zero. On a sufficiently
small closed ball $|w|\le r$ all $\norm{D R_l}$ are at most $1/2$.
By integrating along segments, each $R_l$ is Lipschitz on this ball
with constant $1/2$. The observation therefore gives
$|R(w)-R(w')|\le |w-w'|/2$ there.
Thus $w\mapsto w+R(w)$ separates two points by at least half
their distance. For $|u|<r/2$ the map $w\mapsto u-R(w)$ takes
the closed ball into its interior and is a contraction. Iterating
from $w=0$ gives a Cauchy sequence since successive distances are
bounded by $|u|,|u|/2,|u|/4,\ldots$. Its limit is a fixed point
by continuity. This point is unique and depends continuously on $u$ by
the distance bound. More explicitly, $w\mapsto w+R(w)$ maps the
open neighborhood $\{w\mid |w|<r,\ |w+R(w)|<r/2\}$ homeomorphically
onto $B_{r/2}$. This proves local invertibility also when $|I|\ge2$.

\smallskip
\noindent\emph{Step 4. Global inversion.}
On $[0,8]\times\partial\mathcal C$ the norm of $\Phi$ lies between
two constants $0<c\le C<\infty$ by Step 1 and compactness.
Writing $t=t_0+8m$, $0\le t_0\le8$, $m\in\mathbb Z$, we get
\[
       c\exp(-mT)\le |\Phi(t,v)|\le C\exp(-mT)
\]
by \eqref{eq:scaling}. Thus a compact subset of punctured space has
compact inverse image. Indeed its distances to the origin are bounded
above and away from zero, so only finitely many $m$ occur and
the inverse image is closed in a compact set.
Equivalently, $8\log|\Phi(t,v)|+Tt$ is continuous and periodic
in $t$ of period $8$, by \eqref{eq:scaling}. If its absolute value
is bounded by $M$, then $a\le |\Phi(t,v)|\le b$, with $0<a<b$,
implies
\[
 T|t|\le M+8\max\{|\log a|,|\log b|\}.
\]
The image of $\Phi$ is open by local inversion. It is relatively
closed in punctured space, since a convergent sequence together
with its nonzero limit is compact and the preimages of the sequence
have a convergent subsequence. Punctured space is connected, so
$\Phi$ is onto.

For completeness, we give the injectivity argument. Every nonzero
point $q$ has a ball $B$ about it whose inverse image is a disjoint
union of open sets, each mapped homeomorphically onto $B$. To see
this, $\Phi^{-1}(q)$ is compact, and each of its points is isolated
by local inversion. Thus there are only finitely many such points.
Choose pairwise disjoint open neighborhoods on which $\Phi$ is
invertible, and take a ball about $q$ in all their images. Some
smaller ball has no preimage outside these neighborhoods. Otherwise
there would be points outside them with images tending to $q$.
Compactness as above would give a limit outside the neighborhoods
over $q$, a contradiction. Restrict each neighborhood to the
inverse image of this smaller ball.

Suppose two parameters map to $q$. Join them by a continuous path,
which is possible since any two points of the cube boundary can be
joined along faces. Its image is a loop $\gamma$ in punctured space.
There is a continuous map $\Gamma:[0,1]^2\to\R^3\setminus\{0\}$
satisfying
\[
 \Gamma(s,0)=\gamma(s),\qquad
 \Gamma(0,r)=\Gamma(1,r),\qquad
 \Gamma(s,1)=b
\]
for some fixed $b\ne0$. Indeed, by uniform continuity interpolate
$\gamma$ linearly on a fine subdivision to obtain a closed polygon
at uniform distance less than $\tfrac12\min|\gamma|$ from $\gamma$.
Straight line interpolation deforms $\gamma$ into this polygon without
meeting zero. For each polygonal segment choose a plane through zero
containing its endpoints. Choose $b$ outside the union of these
finitely many planes. Such a $b$ exists since each chosen plane
contains only finitely many points of $(1,s,s^2)$, $s\in\R$.
Every line segment from a point of the polygon to $b$ misses zero.
Interpolating to $b$ gives the second part of the deformation.

We can lift $\Gamma$ to the parameter space with the original path
as its bottom side. Here lifting means finding a continuous function
whose composition with $\Phi$ equals $\Gamma$. To check this, two
lifts of a path agreeing at one point agree everywhere, since the
set of agreement is closed by continuity and open by local inversion.
Subdivide the square into a finite grid so fine that every small
closed square maps into one of the balls $B$ above. Such a grid
exists by compactness. Otherwise along finer and finer grids a point
of a bad square would converge along a subsequence, and eventually
the whole square would lie in the inverse image under $\Gamma$ of
a ball about the image of that limit. Proceed one row at a time
from the bottom. On each small square use the inverse branch over
its ball selected by the known lower left corner. It agrees with
the given bottom side by uniqueness along paths, and neighboring
lifts agree along their common vertical edge for the same reason.
The resulting lift is continuous by agreement on the finitely many
closed squares. Its top side is constant by uniqueness. The two
vertical sides lift the same path and agree at the top, so they
agree at the bottom. This proves that our two parameters coincide.
Being a bijective local homeomorphism, $\Phi$ is a homeomorphism.

There is also a direct proof of injectivity using just one axis.
If $x_2=x_3=0$, then
\[
 v_2+k_2v_1v_3=v_3+k_3v_1v_2=0.
\]
The determinant $1-k_2k_3v_1^2$ is a convex combination of $1$
and $1-k_2k_3$, both positive by Step 1. Thus $v_2=v_3=0$ and
$v_1=\pm1$. If $x_1>0$, we must have $v_1=1$ and $x_1=m_1/m_0$.
By \eqref{eq-ratio},
\[
 \left(\frac{m_1}{m_0}\right)'
 =-\frac{m_1}{m_0}\big(2h_1+\beta(k_1-k_0)\big)<0,
\]
since at $(1,0,0)$ the right hand side of \eqref{eq:orientation}
is $(1-k_2k_3)\big(2h_1+\beta(k_1-k_0)\big)>0$.
In particular $\Phi(0,(1,0,0))$ has just one preimage.

The set of points with just one preimage is open. Indeed if $U$
is an open neighborhood of the unique preimage on which $\Phi$
is injective, then $\Phi(U)\setminus\Phi(U^c)$ is an open
neighborhood of the point with the same property. Here $\Phi$
maps closed sets to relatively closed sets by the convergent
sequence argument above. Points with two or more preimages also
form an open set, by intersecting the images of disjoint open
neighborhoods of two preimages. Since $\Phi$ is onto, connectedness
now gives injectivity everywhere.

\smallskip
\noindent\emph{Step 5. Derivatives across the edges.}
The homeomorphism shows that $u_0,y$ are continuous functions of $x$.
By Step 1, near any point they have smooth extensions from each
incident face. Write $u^{(l)},y^{(l)}$ for these extensions.
By $dg_0=y\cdot dx$ we have $Du^{(l)}=y^{(l)}$ also on the open
set on which the face was extended. At an edge or vertex the
calculation of $D F_l(v^*)$ applies unchanged to $y$ by
\eqref{eq:cubedirection}. Since $y^{(l)}(F_l(z))$ is exactly the
corresponding branch in the $z$ coordinates, the chain rule gives
\[
 D y^{(l)}=D_v y(D_v x)^{-1}
\]
at the point, independently of the incident face $l$.
More explicitly, let $Y_l(z)=y(t_*+s_l(z),z-s_l(z)d)$. Then
$Y_l=y^{(l)}\circ F_l$ on a whole neighborhood of $v^*$, by the
extended inverse in Step 1. Thus
\[
 D y^{(l)}(x) A=D Y_l(v^*)=D_vy+(y_t-D_vy\,d)D s_l=D_vy.
\]
No derivative of the minimum $s(z)$ is used.

For clarity, at a fixed $x$ all points sufficiently close to $x$
come from faces incident at $x$, by continuity of $\Phi^{-1}$.
The first order expansions of the finitely many branches of $u_0$
at $x$ have the same constant and linear terms. Their remainders
are $o(|x'-x|)$ uniformly over this finite set. This proves
$Du_0(x)=y(x)$. Applying the same argument to $y$ shows that
$D^2u_0$ exists and equals the common derivative just computed
at points on edges or vertices. It is continuous there since
the smooth branches have the same value, and is smooth away from
the edges. On a small closed ball the derivatives of the Hessians
of the finitely many extensions are bounded, so Step 3 gives the
local Lipschitz continuity of $D^2u_0$.
\end{proof}

Two consequences will be useful in Section~\ref{sec:approx}.
On a compact annulus the derivatives of any fixed order from the
individual closed faces are uniformly bounded, by a finite covering
by the neighborhoods in Step 5. Also the images of the edges,
including vertices, have three-dimensional measure zero there.
Indeed by Step 4 only bounded times occur. The map on each moving
edge is smooth in time and the one free coordinate, hence Lipschitz
on a compact rectangle. Covering that rectangle by $O(\delta^{-2})$
squares of side $\delta$ covers its image by balls of total volume
$O(\delta^{-2}\delta^3)$, which tends to zero.

\subsection{Third derivatives on the faces}

At $x\ne0$ let $\mathcal T_i=D^3 u^{(i)}(x)$ when the parameter
of $x$ lies on the face $v_i=\pm1$. Only one of the two signs
can occur at that point. Each $\mathcal T_i$ is the limit of
the third derivative from the relative interior of that face,
so it is independent of the choice of smooth extension.
The next lemma gives two vectors that work simultaneously for all
the third derivatives at $x$. This is important when we average
the function in Section~\ref{sec:approx}.

\begin{lemma}\label{lem-cubic}
Under the assumptions of Lemma~\ref{lem-cube}, given $x\ne0$ and
$\xi\ne0$, there are unit vectors $p_+,p_-\in\R^3$ such that
\[
 \mathcal T_i(\xi,p_+,p_+)>0,\qquad
 \mathcal T_i(\xi,p_-,p_-)<0
\]
for every face $i$ containing the parameter of $x$. In particular, for any convex
combination $\mathcal T$ of the third derivatives from these faces
the quadratic form $\mathcal T(\xi,\cdot,\cdot)$ is indefinite.
\end{lemma}

\begin{proof}
\emph{Step 1. Three identities on a face.}
Fix a face $v_i=\pm1$ and put $a=v_j$, $b=v_k$. We claim
\begin{equation}\label{eq-cubic}
 \mathcal T_i(x_a,x_a,\cdot)=\mathcal T_i(x_b,x_b,\cdot)=0,\qquad
 \mathcal T_i(x_a,x_b,x_t)=-2h_i v_i/X_0^2 .
\end{equation}
These identities also hold at the boundary of the face.
For the first one, $X_0,X_0x,X_0y$ are affine in $a$ with $t,b$
fixed. Differentiating twice gives
\[
 x_{aa}=-2\frac{(X_0)_a}{X_0}x_a,\qquad
 y_{aa}=-2\frac{(X_0)_a}{X_0}y_a .
\]
Write $Q=D^2u^{(i)}(x)$. From $y=Du^{(i)}(x)$ along this face
we get $y_a=Qx_a$ and for any $w\in\R^3$
\[
 \mathcal T_i(x_a,x_a,w)=w\cdot(y_{aa}-Qx_{aa})=0.
\]
The same proof applies to $b$.

For the mixed entry, the chain rule and symmetry of $Q$ give
\[
 \mathcal T_i(x_a,x_b,x_t)
 =x_t\cdot(y_{ab}-Qx_{ab})=x_t\cdot y_{ab}-y_t\cdot x_{ab}.
\]
Recall $\widetilde Z=Z/X_0=(1,x,P_0/X_0,y)$.
Since its zeroth position is constant, this last expression
is $\Omega(\widetilde Z_t,\widetilde Z_{ab})$. We check carefully
the effect of division by $X_0$. For $r,s\in\{t,a,b\}$ we know
$\Omega(\widetilde Z,\widetilde Z_r)=0$. Differentiate in $s$,
then interchange $r,s$ to get
\[
 0=\Omega(\widetilde Z_s,\widetilde Z_r)
       +\Omega(\widetilde Z,\widetilde Z_{rs})
  =\Omega(\widetilde Z_r,\widetilde Z_s)
       +\Omega(\widetilde Z,\widetilde Z_{rs}).
\]
By skew symmetry the two terms in either sum separately vanish.
Thus in expanding $\Omega(Z_t,Z_{ab})$ with $Z=X_0\widetilde Z$,
all terms in which a derivative falls on $X_0$ vanish. We obtain
\[
 \Omega(\widetilde Z_t,\widetilde Z_{ab})
       =X_0^{-2}\Omega(Z_t,Z_{ab}),\qquad
 \Omega(Z_t,Z_{ab})=\sum_{l=0}^3\epsilon_l
              \det[B_l r_l,\partial_{ab}r_l].
\]
Only $r_0$ and $r_i$ have nonzero mixed derivatives, namely
$(0,v_i)^T$ and $(0,1)^T$. Hence the numerator is
\[
 -v_i(H-\beta p)+L_iv_i-\beta w_i
        =-2h_i v_i
\]
since $v_i p=w_i$ on this face. This proves \eqref{eq-cubic}.

\smallskip
\noindent\emph{Step 2. A single face.}
We use the elementary fact that a positive or negative semidefinite
symmetric bilinear form $Q_1$ with $Q_1(e,e)=0$ satisfies
$Q_1(e,w)=0$ for every $w$. Indeed
$Q_1(e+sw,e+sw)=2sQ_1(e,w)+s^2Q_1(w,w)$ cannot have a fixed
sign for small $s$ of both signs unless the linear term vanishes.

The vectors $x_a,x_b,x_t$ form a basis by \eqref{eq:orientation}.
Write $\xi=A x_a+B x_b+C x_t$ and
$c=\mathcal T_i(x_a,x_b,x_t)\ne0$.
Suppose $Q_1=\mathcal T_i(\xi,\cdot,\cdot)$ is semidefinite.
By \eqref{eq-cubic} its first two diagonal entries in this basis
are zero. Hence both corresponding rows vanish. In particular
$0=Q_1(x_a,x_b)=Cc$, giving $C=0$. Now
$0=Q_1(x_a,x_t)=Bc$ and $0=Q_1(x_b,x_t)=Ac$. This contradicts
$\xi\ne0$. It follows that $Q_1$ takes both signs, and vectors
giving these signs may be normalized. This proves the assertion
in the interior of the face.

\smallskip
\noindent\emph{Step 3. An open edge.}
Let $v_i,v_j$ be fixed at their signs and $|v_k|<1$. Use the basis
$E_l=x_{v_l}$ of the full fixed-time map, which is invertible by
$D>0$. Along the edge $D^2u^{(i)}=D^2u^{(j)}$ by Lemma~\ref{lem-cube}.
Differentiating this equality first along $v_k$ and then, separately,
along $t$, we obtain
\begin{equation}\label{eq:cube-edge-tensors}
 (\mathcal T_i-\mathcal T_j)(E_k,\cdot,\cdot)=0,\qquad
 (\mathcal T_i-\mathcal T_j)(x_t,\cdot,\cdot)=0.
\end{equation}
Indeed one may apply the two Hessians to any two fixed vectors
before differentiating. By continuity both identities extend to
the endpoints of the edge.
For example, fix two vectors $p,q$ in the $x$ coordinates and
set $G=(D^2u^{(i)}-D^2u^{(j)})[p,q]$ on the common neighborhood
of the two extensions. The function $G(x(t,v))$ vanishes identically
for fixed $v_i,v_j$ and $-1<v_k<1$. Its two partial derivatives
are $DG(x)E_k$ and $DG(x)x_t$. This also explains why no derivatives
of the basis vectors enter \eqref{eq:cube-edge-tensors}.

For either tensor $\mathcal T_l$, $l=i,j$, the entries with an
index $k$ in the basis $E_1,E_2,E_3$ are the same. All such entries
with a repeated index vanish. In fact the repeated vectors $E_j,E_k$
are covered by \eqref{eq-cubic} on face $i$, and $E_i,E_k$ on
face $j$. The remaining entries are permutations of
\begin{equation}\label{eq:cube-mixed}
             \mathcal T_l(E_i,E_j,E_k)=1/X_0^2 .
\end{equation}
To verify this use \eqref{eq:cubedirection} to write
$x_t=-2h_i v_i E_i+d_j E_j+d_k E_k$. In
$\mathcal T_i(x_t,E_j,E_k)=-2h_i v_i/X_0^2$ the terms with $d_j,d_k$
vanish, giving \eqref{eq:cube-mixed}.

Write $\xi=\sum_l A_l E_l$ and set $Q_l=\mathcal T_l(\xi,\cdot,\cdot)$
for $l=i,j$. If $\xi$ is parallel to $E_k$, the two forms coincide
by \eqref{eq:cube-edge-tensors}, so Step 2 suffices. Otherwise
\[
 Q_l(E_k,E_k)=0,\qquad
 Q_l(E_k,E_i)=A_j/X_0^2,\qquad Q_l(E_k,E_j)=A_i/X_0^2 .
\]
Choose $w$ equal to $E_i$ or $E_j$, changing its sign if necessary,
so that $c=Q_i(E_k,w)=Q_j(E_k,w)>0$. For
$0<s<c/(1+\max_{l=i,j}|Q_l(w,w)|)$,
\[
 Q_l(E_k\pm s w,E_k\pm s w)=\pm2s c+s^2Q_l(w,w)
\]
has the indicated sign for both $l$. Normalizing gives $p_+,p_-$.

\smallskip
\noindent\emph{Step 4. A vertex.}
Now all $v_l=\pm1$ and $x_t=\sum_l d_l E_l$ with
$d_l=-2h_l v_l\ne0$. We show that all three tensors are equal.
Let $E_l^*$ be the dual basis, so $E_l^*(E_r)$ is one for $r=l$
and zero otherwise. By \eqref{eq:cube-edge-tensors}, the symmetric
trilinear form $\mathcal T_i-\mathcal T_j$ vanishes whenever one
of its arguments belongs to $\operatorname{span}\{E_k,x_t\}$.
This plane is exactly the kernel of
$\ell_{ij}=d_jE_i^*-d_iE_j^*$. Choosing a vector $w$ with
$\ell_{ij}(w)=1$ and writing each argument $v$ as
$\ell_{ij}(v)w+(v-\ell_{ij}(v)w)$ gives
\[
   \mathcal T_i-\mathcal T_j=c_{ij}\ell_{ij}^{\otimes 3}
\]
for a scalar $c_{ij}$. Sum over $(i,j)=(1,2),(2,3),(3,1)$.
The left sides cancel. Testing the sum on $(E_i,E_i,E_j)$
annihilates both other terms and leaves $-c_{ij}d_j^2d_i=0$.
Thus each $c_{ij}=0$ as claimed. Step 2 now gives the desired
vectors at a vertex as well.

Finally, evaluation at the same $p_+$ or $p_-$ commutes with convex
combination and preserves the corresponding strict sign.
\end{proof}

We record that the same two vectors still work for the incident
extensions at all nearby points and directions. Indeed fix
$x,\xi,p_+,p_-$ as in the lemma, and let $2d$ be the least of
the finitely many positive numbers
$\mathcal T_i(\xi,p_+,p_+)$ and $-\mathcal T_i(\xi,p_-,p_-)$.
By continuity each of the corresponding expressions with
$D^3u^{(i)}(x')$ and $\xi'$ in place of $\mathcal T_i$ and $\xi$
is greater than $d$ on a common neighborhood of $(x,\xi)$.
By continuity of $\Phi^{-1}$ we may take this neighborhood so small
that no other face occurs there.

\section{Closing the period}\label{sec:controls}

We now choose the coefficients and the initial data in
\eqref{eq:cubeevol}. The three spatial columns $(m_i,n_i)^T$ must
come back to their initial values, whereas $(c_1,c_2,c_3)$ must
change by $(-1,1,-1)$. To see why these requirements are compatible,
recall that $c_i'=-\beta/m_i^2$. An interval with $\beta>0$
decreases all three $c_i$, but a much larger decrease occurs in
the coordinate in which $m_i$ is small. With $\beta<0$ we can
similarly increase one of the $c_i$ more than the others.

We shall decrease $c_1$ and increase $c_2$ in the first half period.
The effect of the second half period will be the same with $1,3$
interchanged. We first close the spatial columns, then check positivity
and finally multiply the columns by constants to give the exact
increments of the $c_i$. The zeroth column has a separate, simpler
construction.

\subsection{The motion}

Throughout Sections~\ref{sec:controls}--\ref{sec:early}, $e$ is a small
positive parameter. We write the exponential function as $\exp$,
so $e^{-2}$, for example, means $1/e^2$.
Fix
\[
 r=2,\qquad f=\log 2,\qquad E=\sqrt3,\qquad
 \eta=\tfrac12\log E,\qquad K=1/e,\qquad R=r/e,\qquad \nu=e^3 .
\]
We shall determine four parameters $a,c,d,\mathcal E>0$ with
$\mathcal E>1$. Until they are determined they range over a compact
neighborhood of $(\sqrt3,3\sqrt3/4,2\sqrt3,\sqrt3)$ in this open
set. Write $\eta_A=\tfrac12\log\mathcal E$.

Divide $[0,4]$ into the four unit intervals $A,B,C,D$ in this
order. Before smoothing the junctions use the following constant
coefficients.
\begin{equation}\label{eq:periodtable}
\begin{array}{c|cccc}
 &h_1&h_2&h_3&\beta\\\hline
 A&\tfrac12\log(a/e^2)&\eta_A&\eta_A&0\\
 B&de&de&de&de\\
 C&\eta&\tfrac12\log(c/e^2)&\eta&0\\
 D&(l_2-l_1)/2+\nu&\nu&(l_2+l_1)/2&-fe
\end{array}
\quad
\begin{aligned}
 l_1&=-\tfrac f2(1-e^2),\\
 l_2&=\tfrac f2(r-e^2/r).
\end{aligned}
\end{equation}
For small $e$ all the rates $h_i$ are positive. In particular
$l_2+l_1\to f(r-1)/2>0$. On $[4,8]$ interchange $h_1,h_3$
and repeat the table, leaving $h_2,\beta$ unchanged. Extend with
period $8$. We write $A_j,B_j,C_j,D_j$ for the intervals of the half
period starting at $4j$, $j\in\mathbb Z$. In particular $D_-=D_{-1}$
is the interval $[-1,0]$. Omitted indices mean $j=0$. A face $i$
means either of the faces $v_i=\pm1$ of $\mathcal C$. A coordinate
is called saturated if $|v_i|=1$.

We specify the smoothing, since the values of the coefficients during
a transition will enter the determinants in Section~\ref{sec:halfsheets}.
Let $\tau=\exp(-1/e^2)$ and take the smooth function
\[
 b_0(s)=\frac{f_0(s)}{f_0(s)+f_0(1-s)},\qquad
 f_0(s)=\begin{cases}\exp(-1/s)&s>0,\\ 0&s\le0.\end{cases}
\]
To interpolate from $F$ to $G$ on $[t_0,t_0+w]$ we use
$F+(G-F)b_0((t-t_0)/w)$. This is a convex combination and all
positive order derivatives vanish at both endpoints.
Keep $A,C$ unchanged. At the beginning and end of each $B,D$
make the transitions \emph{inside} that interval, each of width
$\tau$. On $B$ interpolate all four entries at once, first from
the row $A$ to the row $B$, then at the other end from $B$ to $C$.
On entering $D$ first interpolate the three rates while $\beta=0$,
then interpolate $\beta$ while the rates are those of $D$. Use
width $\tau/2$ in each step. On leaving $D$ first bring $\beta$
back to zero, then interpolate the rates to those of the next $A$,
with the prescribed interchange of axes. Repeat these instructions
with axes interchanged on the next half period.

The result is smooth. The support of $\beta$ within a $B_j$ or
$D_j$ will be called a pulse, and the final transition in $B_j$
its terminal part. On $B_j$ we have $0\le\beta\le h_i$ for every
$i$, since this holds at the ends of each interpolation. On the
pulse in $D_j$ we have $-fe\le\beta\le0$, $h_2=e^3$ and
$h_1,h_3$ bounded below by a positive constant independent of $e$.
In particular we know the relative sizes of a rate and $\beta$
even when both are small.

All $O(\cdot)$ and $o(\cdot)$ below are as $e\downarrow0$ and are
uniform in the indicated times, in points of the cube and, until
the parameters are chosen, in the indicated parameter neighborhood.
For nonnegative quantities $A\asymp B$ means $c_*B\le A\le CB$
for constants $C,c_*>0$ independent of $e$. We use $A\sim B$ when
$B$ is nonzero and $A/B\to1$, also for negative quantities.
Constants in bounds may vary from line to line.

\begin{lemma}\label{lem:period-data}
For every sufficiently small $e>0$ there are parameters
$a_e,c_e,d_e,E_e$ tending to $\sqrt3,3\sqrt3/4,2\sqrt3,\sqrt3$,
respectively, for which the smoothed coefficients just described
admit a solution of \eqref{eq:cubeevol} on $\R$ with all the
properties assumed in Section~\ref{sec:cube}. More explicitly,
$m_l>0$ for $0\le l\le3$, and $|n_0|<m_0$. Under $t\mapsto t+4$
the spatial columns $(m_i,n_i)^T$ are interchanged on axes $1,3$
and fixed on axis $2$, while $(m_0,n_0)^T$ is multiplied by
a constant $\rho_0>1$. With $c_i(0)=0$ for $1\le i\le3$,
\[
   (c_1,c_2,c_3)(4)=(-1-\delta,1/2,\delta),\qquad
   (c_1,c_2,c_3)(8)=(-1,1,-1),\qquad \delta=O(e^2).
\]
\end{lemma}

We prove Lemma~\ref{lem:period-data} in the next two subsections.
The first treats the parameters and the second the initial data.

\subsection{Two vector equations}

\noindent\emph{Step 1. The matching condition.}
Recall the $2\times2$ matrix $B_l(t)$ in \eqref{eq:cubeevol}.
The transfer from $t_1$ to $t_2$ maps the initial column at $t_1$
to the column at $t_2$. It is obtained by solving $F'=B_l F$ with
$F(t_1)=I$. The determinant is one, since differentiating the
two columns gives $(\det F)'=(\tr B_l)\det F=0$. Reversing the
endpoints gives the inverse transfer. Products act on columns,
with the earliest transfer on the right.

Let $S_i$ be the transfer from $0$ to $4$ in spatial pair $i$ and put
\[
                v_+=(1,K)^T,\qquad v_-=(1,-R)^T .
\]
We shall solve the two vector equations
\begin{equation}\label{cubefixed}
 S_1^{-1}v_+=S_3v_+,\qquad S_2v_-=v_- .
\end{equation}
Indeed, with initial columns $(S_3v_+,v_-,v_+)$ the columns at
time $4$ are $(v_+,v_-,S_3v_+)$. Since the coefficients at time
$t+4$ are obtained from those at $t$ by exchanging $1,3$, uniqueness
for the linear system gives the same exchange of the columns at
every $t$. Applying it twice gives period $8$. The exchange persists
if we scale the outer columns by the same positive constant and the
middle column by any positive constant.

More precisely, if $z_i$ denotes the $i$th column and $\pi$ interchanges
$1,3$, then $z_i(t+4)$ and $z_{\pi(i)}(t)$ both solve the equation
with coefficient $B_{\pi(i)}(t)$. Their values at zero agree by
\eqref{cubefixed}. The systems are linear with continuous bounded
coefficients for fixed $e$, so uniqueness applies on the whole real line.

\smallskip
\noindent\emph{Step 2. The effect of the interpolations.}
We call an error negligible if it is $o(e^N)$ for every fixed $N>0$.
We may calculate the transfers in \eqref{cubefixed} using the
constant table, up to negligible errors. For the implicit function
theorem we also need smooth dependence after removing powers of $e$.
Here are the details.

On one interpolation stage of width $w=\tau$ or $\tau/2$,
rescale time to $[0,1]$. The
matrix of the rescaled equation is
\[
      w\big((1-b_0(s))B_{\rm left}+b_0(s)B_{\rm right}\big).
\]
Every entry and every derivative in $e,a,c,d,\mathcal E$ is bounded
by $C\tau e^{-M}$ for some $C,M$ depending on the order. Indeed
derivatives of $\tau$ have this form, and all other factors contain
at worst logarithms and powers of $1/e$. For every $m>0$,
$\tau e^{-m}\to0$ by setting $x=1/e^2$ and comparing $\exp(x)$
with a sufficiently high power of $x$. Thus the rescaled matrix
extends smoothly by zero to $e\le0$, with every derivative zero
at $e=0$. The corresponding transfer minus $I$ has the same
property. For example, iterating the integral equation for the
transfer with rescaled generator $G(s)$ gives
\[
 F(s)=I+\sum_{j\ge1}\int_{0<s_1<\cdots<s_j<s}
           G(s_j)\cdots G(s_1)\,ds_1\cdots ds_j .
\]
For any fixed derivative of order $k$ the $j$th term is bounded by
$C_k(1+j)^k C_k^j/j!$, since the integration simplex has volume
$s^j/j!\le1/j!$ and all derivatives up to order $k$ are bounded.
Termwise
differentiation is therefore justified and every term with $j\ge1$
vanishes to all orders at zero. This argument also works for any
partial transition, uniformly in its rescaled endpoint.

To make the extension across zero explicit, each mixed derivative of
the rescaled generator is $O(e^N)$ for every integer $N\ge0$, uniformly
in $s$ and the four parameters. In a differentiated product of $j$
factors, use this bound on one factor and a constant bound on the
other $j-1$. There are at most $j^k$ choices of factors to receive
the $k$ differentiations. The same summable majorant as above, times
$e^N$ and a constant depending on $k,N$, therefore bounds the series
of derivatives of $F-I$. The extension by zero has these derivatives
also at $e=0$. Indeed, inductively, difference quotients in $e$ tend
to zero by the bound with $N=2$, and the derivatives in the other
parameters are zero on the hyperplane itself.

Shortening a constant interval by $w=2\tau$ introduces the
factor $\exp(-w B_l)$ and gives the same conclusion. The remaining
constant factors and their inverses grow at most as a power of
$1/e$, also after any fixed number of parameter derivatives. For
$A,C$ this follows from the explicit diagonal factors below. For
$B,D$ the generators are smooth and bounded up to $e=0$.
Consequently in products and inverses of these transfers all the
errors just described still extend smoothly by zero with all
derivatives zero. In particular the transfer to any partial time
can be computed from the unsmoothed table at that time with a
negligible error in value. This assertion concerns integrals and
transfers. When a formula uses $h_i$ or $\beta$ at an individual
time we always use the actual interpolated values.

For the product assertion, subtract the two products one factor at
a time. In each term a differentiated error of order $O(e^{N+M})$
absorbs a bound $O(e^{-M})$ for all the other factors together.
Inversion introduces no denominator since a two by two transfer of
determinant one has inverse equal to its adjugate.

One can also check uniformity in the physical endpoint directly.
Let $F(t,s)$ and $\bar F(t,s)$ be the smooth and constant-table
transfers, respectively, with generators $B$ and $\bar B$.
Differentiating $F(t,u)\bar F(u,s)$ on the intervals of continuity
and adding gives
\[
 F(t,s)-\bar F(t,s)=\int_s^t F(t,u)(B(u)-\bar B(u))\bar F(u,s)\,du.
\]
Within one period both transfers have norm at most
$\exp(C(1+|\log e|))$ by the integral series. The generators differ
only on a set of length $O(\tau)$ and there by at most
$C(1+|\log e|)$. This proves the assertion in either time direction,
even if an endpoint lies inside a transition.

\smallskip
\noindent\emph{Step 3. Transfers of the constant system.}
For the rest of this section let
\[
 D_t=\diag(t,t^{-1}),\qquad p_A=\sqrt a/e,\qquad q_C=\sqrt c/e .
\]
The two scalars $p_A,q_C$ describe the diagonal factors on $A,C$.
On $A$, $H=\log p_A+\log\mathcal E$ and
$(L_1,L_2,L_3)=(\log(\mathcal E/p_A),\log p_A,\log p_A)$.
On $C$, $H=\log q_C+\log E$ and
$(L_1,L_2,L_3)=(\log q_C,\log(E/q_C),\log q_C)$.
Since $\beta=0$, each spatial transfer over time $s$ is
$D_{\exp(sL_i)}$. Thus on $A$ each ratio $m_1/m_j$, $j\ne1$,
is multiplied by $\mathcal E/p_A^2$. On $C$ each ratio $m_2/m_j$,
$j\ne2$, is multiplied by $E/q_C^2$. Both factors are of order
$e^2$.

On $B$ the common spatial generator is
$de\left(\begin{smallmatrix}1&-1\\-1&-1\end{smallmatrix}\right)$.
The square of the matrix multiplying $de$ is $2I$. Separating
even and odd powers in the exponential gives the transfer and its
inverse
\[
 T_B=\begin{pmatrix}b_+&-b\\-b&b_-\end{pmatrix},\quad
 T_B^{-1}=\begin{pmatrix}b_-&b\\b&b_+\end{pmatrix},\quad
 b=\frac{\sinh(\sqrt2\,de)}{\sqrt2},\quad
 b_\pm=\cosh(\sqrt2\,de)\pm b .
\]
In particular $b=de+O(e^3)$, $b_\pm=1\pm de+O(e^2)$.
For the transfers through $A,B,C$ in succession we obtain
\[
 Q_1=D_{q_C} T_B D_{\mathcal E/p_A},\qquad
 Q_2=D_{E/q_C} T_B D_{p_A},\qquad Q_3=D_{q_C} T_B D_{p_A} .
\]

On $D$, $H=l_2+2\nu$ and $(L_1,L_2,L_3)=(l_1,l_2,-l_1+2\nu)$.
Write
\[
 M_i=\begin{pmatrix}L_i&fe\\ fe&-L_i\end{pmatrix},
 \qquad U_i=\exp M_i,\qquad t_i=\sqrt{L_i^2+f^2e^2}.
\]
Then $S_i=U_iQ_i$ up to negligible errors. The choices of $l_1,l_2$
give
\[
 M_1v_+=\tfrac f2(1+e^2)v_+,\qquad
 M_2v_-=-\tfrac f2(r+e^2/r)v_- .
\]
Indeed the first rows give $l_1+f$ and $l_2-fr$ respectively.
The second rows give $fe-l_1/e=f(1+e^2)/(2e)$ and
$fe+l_2 r/e=f(r^2+e^2)/(2e)$. Put
\[
              V=\exp\big(\tfrac f2(1+e^2)\big),\qquad
              W=\exp\big(\tfrac f2(r+e^2/r)\big).
\]
Thus the transfers on the two indicated vectors over any elapsed
time $s$ are multiplication by $V^s,W^{-s}$ respectively.
For later use, $M_i^2=t_i^2 I$ yields
\begin{equation}\label{eq:periodUi}
          U_i=\cosh t_i\,I+\frac{\sinh t_i}{t_i}M_i .
\end{equation}
In particular $t_3=f/2+O(e^2)$, $L_3=f/2+O(e^2)$, and hence
\[
 V(U_3)_{11}=2+O(e^2),\qquad
 V(U_3)_{21}=e+O(e^3).
\]
For the latter equality the coefficient of $e$ is
$2\exp(f/2)\sinh(f/2)=\exp(f)-1=1$.

\smallskip
\noindent\emph{Step 4. Removing the singular factors.}
Left multiply the first equation of \eqref{cubefixed} by $VP$
and the second by $NU_2^{-1}$, with
\[
 P=\diag(e^2,e),\qquad N=\diag(1,e),\qquad
 u=\sqrt{ac},\quad v=\sqrt{a/c}.
\]
Here $u,v$ are positive numbers used only in this calculation,
and $uv=a$. The multipliers are invertible for $e>0$.
We verify that all four sides of the resulting equations extend
smoothly to $e=0$. By Step 2 this can be checked on the constant
transfers. In the following displays the differences between the
actual and constant transfers, after the indicated operations,
are still negligible with all derivatives.

Since $U_1^{-1}v_+=V^{-1}v_+$, the constant expression for
$VP S_1^{-1}v_+$ is
\begin{align*}
 P Q_1^{-1}v_+
 &=P D_{p_A/\mathcal E}
     \begin{pmatrix}b_-&b\\b&b_+\end{pmatrix}
     \binom{1/q_C}{q_C/e}\\
 &=\binom{(e^2v b_-+u b/e)/\mathcal E}
               {\mathcal E(e^3 b/u+b_+/v)}
 \longrightarrow \binom{du/\mathcal E}{\mathcal E/v}.
\end{align*}
For the other side write
\[
 Q_3 v_+=D_{q_C} T_B\binom{p_A}{1/(ep_A)}
     =\binom{e^{-2}z}{e y},\quad
 z=b_+u-eb/v,\qquad y=-vb/e+b_-/u .
\]
The constant expression for $VP S_3v_+$ is therefore
\[
 \binom{V(U_3)_{11}z+e^3 V(U_3)_{12}y}
       {V(U_3)_{21}z/e+e^2 V(U_3)_{22}y}
 \longrightarrow\binom{2u}{u}.
\]
For the second equation the constant expressions are
\begin{align*}
 N Q_2 v_-&=N D_{E/q_C} T_B\binom{p_A}{-r/(ep_A)}
  =\binom{E(v b_++er b/u)}{-(u b/e+r b_-/v)/E}
       \longrightarrow\binom{Ev}{-(ud+r/v)/E},\\
 N U_2^{-1}v_-&=W\binom{1}{-r}\longrightarrow\binom{2}{-2r}.
\end{align*}
The only remaining quotients by a power of $e$ are $b/e$ and
$(U_3)_{21}/e$. Both are smooth at zero by the formula for $b$
and \eqref{eq:periodUi}. Thus the scaled equations, including
the interpolation errors, extend smoothly to an open neighborhood
of $e=0$ using the constant formulas also for negative $e$ and
extending the errors there by zero.

Indeed, with $S(z)=\int_0^1\cosh(sz)\,ds$ we have
$b/e=dS(\sqrt2\,de)$ and $(U_3)_{21}/e=fS(t_3)$.
Here $S$ is smooth, $S(0)=1$, and $t_3$ is smooth near zero since
$t_3(0)=f/2>0$.

\smallskip
\noindent\emph{Step 5. Solving the equations.}
Subtract the right hand sides from the left hand sides. At $e=0$
the first and second differences are
$u(d/\mathcal E-2)$ and $u(\mathcal E/a-1)$.
The third is $Ev-2$. Multiplying the fourth by $-Ev$ gives
$ad+r-2rEv$. Adding $2r$ times the third gives $ad-3r$.
Thus at $e=0$ the four equations are equivalent to
\begin{equation}\label{eq:periodlimit}
            d/\mathcal E=2,\qquad \mathcal E/a=1,\qquad
            E\sqrt{a/c}=2,\qquad ad=6 .
\end{equation}
The first two give $d=2a$ and $\mathcal E=a$, the last gives
$a=\sqrt3$ and the third then gives $c=3\sqrt3/4$.

Write $g_1,\ldots,g_4$ for the four scaled differences, in the
order just used. Take $z=(u,v,d,\mathcal E)$ as the unknown,
so $a=uv$, $c=u/v$. Set
\[
 G(e,z)=\big(\mathcal E g_1,\,v g_2,\,g_3,\,
             -Ev g_4+4g_3+dv g_2\big).
\]
This change of the four equations is invertible near the solution.
As $r=2$, we have
\[
 G(0,z)=\big(u(d-2\mathcal E),\,\mathcal E-uv,\,
             Ev-2,\,\mathcal E d-6\big).
\]
Its zero is $z_*=(3/2,2/E,2E,E)$. To check the differential
there, let $(U,V_*,D,F)$ belong to its kernel. The third component
gives $V_*=0$, the first gives $D=2F$, and the last gives
$ED+2EF=0$. Thus $D=F=0$ and the second gives $U=0$.

We give the existence argument using only one derivative of $G$.
Put $A=(D_zG(0,z_*))^{-1}$ and $\Phi_e(z)=z-AG(e,z)$.
Then $D_z\Phi_0(z_*)=0$. By continuity, on a fixed small closed
ball of radius $b$ about $z_*$, $\|D_z\Phi_e\|\le1/2$ for all
sufficiently small $|e|$. Also $|\Phi_e(z_*)-z_*|\le C|e|$ by
the mean value theorem. For $C|e|\le b/2$ the ball maps into
itself. At a minimizer $z$ of $|z-\Phi_e(z)|$ there, comparison
with $\Phi_e(z)$ bounds the minimum by half itself. Thus $G(e,z)=0$.
Two such zeros would have distance at most half their distance.
Finally $|z-z_*|\le |z-z_*|/2+C|e|$. Returning to the original
parameters, we have solved the exact equations \eqref{cubefixed}
for every sufficiently small $e>0$, with
\begin{equation}\label{eq:periodconstants}
 (a_e,c_e,d_e,E_e)=(a,c,d,E)+O(e),\qquad
 (a,c,d,E)=\left(\sqrt3,\frac{3\sqrt3}{4},2\sqrt3,\sqrt3\right).
\end{equation}
Henceforth \eqref{eq:periodtable} uses $a_e,c_e,d_e,E_e$ in
place of $a,c,d,\mathcal E$. In particular the transverse rates
on $A$ use $E_e$, whereas those on $C$ use the fixed $E$.
In estimates involving exact diagonal factors we use
$p_A=\sqrt{a_e}/e$, $q_C=\sqrt{c_e}/e$.

\subsection{Positivity and the two signs of the drift}

\noindent\emph{Step 1. Positivity of the spatial amplitudes.}
Temporarily use the unscaled initial columns
$(S_3v_+,v_-,v_+)$. Write $k_l=n_l/m_l$ whenever $m_l>0$.
From the formula $Q_3v_+=(e^{-2}z,ey)^T$ in Step 4 above,
$z\to\sqrt{ac}>0$, $y=O(1)$ and the ratio of the second component
to the first is $O(e^3)$. Applying $U_3$ gives
\[
 (S_3 v_+)_1\sim\sqrt{2ac}\,e^{-2},\qquad
 k_1(0)=\frac{V(U_3)_{21}+O(e^3)}
              {V(U_3)_{11}+O(e^3)}
       =e/2+O(e^3).
\]
Here and below negligible errors from the interpolations can be
included in the stated errors. We also have $k_2(0)=-r/e$ and
$k_3(0)=1/e$ exactly. All three first components are positive
on $A$, since they start positive and change by positive factors.

For pairs $2,3$ the ratios at the beginning of $B$ are respectively
$-r/(e p_A^2)$ and $1/(e p_A^2)$, both $O(e)$. A partial transfer on
$B$ is $I+O(e)$, by the exponential formula and Step 2. For initial
ratio $k=O(e)$ the first component is therefore multiplied by
$1+O(e)+O(e)k=1+O(e)>0$. This proves positivity on $B$ and hence
on $C$ for these two pairs. At the beginning of $D$, pair $3$
has positive first component asymptotic to $\sqrt{ac}\,e^{-2}$
and ratio $O(e^3)$ by the formula for $Q_3v_+$. Throughout $D$
the partial transfer is $\exp(s M_3)$ up to negligible errors,
$0\le s\le1$. Its off-diagonal entries are $O(e)$ and its first
diagonal entry tends uniformly to $\exp(fs/2)$. Thus $m_3$ is
positive and $k_3=O(e)$ there.

For pairs $1,2$ use the matched data at time $4$ and go backwards
through $D$. By the exact eigenvector formulas of Step 3, at
time $3+s$ their columns are
\[
                  V^{s-1}v_+,\qquad W^{1-s}v_-
\]
up to negligible errors uniformly for $0\le s\le1$.
In particular $m_1,m_2>0$ on $D$, the two ratios there are $K,-R$
up to negligible errors, and both entries of pair $1$ are positive.
Moving this first pair backwards through $C$ preserves both signs.
On $B$ the generator in reversed time has nonnegative off-diagonal
entries, so both entries stay positive. For this last assertion,
remove the diagonal terms from each equation by positive integrating
factors. The resulting generator has zero diagonal and nonnegative
entries, and its integral series is $I$ plus a matrix of nonnegative
entries. This proves the assertion including the transitions.
These arguments cover the whole half period, hence by the exchange
all times. They also prove $n_1>0$ on $[0,4]$, since on $A$ its
initial value is positive.

In the integrating factor argument, write the two equations in the
direction of integration as $u'=au+bv$, $v'=cu+dv$ with $b,c\ge0$.
With $A,D$ the primitives of $a,d$ vanishing at the starting time,
the new unknowns $\exp(-A)u,\exp(-D)v$ have off-diagonal coefficients
$b\exp(D-A),c\exp(A-D)$. Thus the change preserves the signs both of
the unknowns and of the off-diagonal coefficients.
There is also a way to check $m_i>0$ from the values at $0,3,4$
alone. For any one spatial column $(m,n)^T$ we have
\[
                  (mn)'=-\beta(m^2+n^2).
\]
Thus $mn$ is monotone on each of $[0,3]$ and $[3,4]$. Consider
either interval, with $m$ positive at its two endpoints. The column
never vanishes, by uniqueness. Replacing $n$ by $-n$ if necessary,
suppose $mn$ is nondecreasing. If $m(t)=0$ and $n(t)<0$, then
$mn\ge0$ from $t$ to the right endpoint. There $m+n$ cannot
vanish since that would force $m=n=0$. Yet $m+n$ is negative
at $t$ and positive at the right endpoint. If $n(t)>0$, use
$mn\le0$ from the left endpoint to $t$ and apply the same argument
to $m-n$. This proves the assertion in both cases.

\smallskip
\noindent\emph{Step 2. The zeroth pair.}
In the coordinates $w_+=m_0+n_0$ and $w_-=m_0-n_0$ the generator is
\[
                \begin{pmatrix}-\beta&H\\H&\beta\end{pmatrix}.
\]
It has period $4$. Since $H>0$, the same integrating factor argument
shows that a transfer over positive time has strictly positive
entries. Indeed the first integral after $I$ is strictly positive
off the diagonal. Write the transfer over $[0,4]$ as
$\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$
in these coordinates. Its determinant is $1$, so $AD=1+BC>1$
and $A+D>2$. Its larger eigenvalue is
\[
          \rho_0=\tfrac12\big(A+D+\sqrt{(A-D)^2+4BC}\big)>1 .
\]
Since $\rho_0>A$, the eigenvector $(B,\rho_0-A)^T$ is positive.
Scale it to have $m_0(0)=1$ and solve the equation. Then
$w_\pm>0$ on $[0,4]$ and the column at time $t+4$ equals $\rho_0$
times that at $t$ by uniqueness. Thus $m_0>0$, $|k_0|<1$
everywhere and $k_0$ has period $4$. The full period multiplier
is $\exp(T)$ with $T=2\log\rho_0>0$ as required in \eqref{eq:scaling}.

To obtain a smaller bound on $k_0$, apply the integrating factor
for $k_0'+2Hk_0=-\beta(1-k_0^2)$ on $[t-4,t]$. Since
$|1-k_0^2|\le1$, $H>0$ and $k_0(t-4)=k_0(t)$, we get
\[
 \left(1-\exp\left(-2\int_{t-4}^t H\right)\right)|k_0(t)|
       \le\int_{t-4}^t|\beta|\le Ce .
\]
The integral of $H$ contains, by periodicity, the full contribution
$\log p_A+\log E_e$ from $A$, which tends to infinity. Hence the
factor on the left is at least $1/2$ for small $e$ and $k_0=O(e)$.

\smallskip
\noindent\emph{Step 3. Preliminary normalization.}
Set $g=3/4$. Choose the three initial columns to be
\[
       \sqrt e\, S_3v_+,\qquad \sqrt{ge}\,v_-,\qquad
       \sqrt e\, v_+
\]
and define the spatial $c_i$ by $c_i(0)=0$, $c_i'=-\beta/m_i^2$.
These constant multiplications preserve positivity, ratios and the
exchange. We record the sizes on the only two intervals where the
$c_i$ change.

At the end of $A$, $n_1(1)$ is obtained by multiplying $n_1(0)$
by $p_A/E_e$. In particular
\[
 n_1(1)\sim
 \sqrt e\,\sqrt{2ac}\,e^{-2}\frac e2\frac{\sqrt a}{e E}
          =\sqrt{c/2}\,e^{-3/2},
 \qquad
 m_2(1)=\sqrt{ge}\,p_A,\qquad m_3(1)=\sqrt e\,p_A .
\]
We used $a=E$ in the first equivalent. The ratios
$m_1/n_1,n_2/m_2,n_3/m_3$ at time $1$ are all $O(e)$.
For the first this follows from
$k_1(1)=k_1(0)p_A^2/E_e^2$, and the others were computed in Step 1.
Using the partial transfer $I+O(e)$ on $B$, each of
$n_1,m_2,m_3$ is multiplied by $1+O(e)$ relative to time $1$.
On $D$ we have, at time $3+s$,
\begin{equation}\label{eq:periodDdata}
 \begin{aligned}
     m_1&=\sqrt e\, V^{s-1},&
     n_1&=e^{-1/2} V^{s-1},&
     m_2&=\sqrt{ge}\, W^{1-s}
 \end{aligned}
\end{equation}
up to negligible errors, by Step 1. Also
$m_3(3+s)\sim\sqrt{ac}\, e^{-3/2}\exp(fs/2)$ by the forward
calculation for pair $3$ there. In summary the entries in the
table below indicate two-sided bounds up to constant factors.
\[
\begin{array}{c|ccc}
 & n_1 & m_2 & m_3 \\\hline
 B & e^{-3/2} & e^{-1/2} & e^{-1/2}\\
 D & e^{-1/2} & e^{1/2} & e^{-3/2}
\end{array}
\]

\smallskip
\noindent\emph{Step 4. The increments.}
The following identities avoid integrating the large derivative
of $c_1$ when $m_1$ is small.
\begin{equation}\label{eq:driftidentities}
 c_i'=-\beta/m_i^2,\qquad
 \left(c_1+\frac1{m_1n_1}\right)'=\beta/n_1^2 .
\end{equation}
Indeed $n_1$ is positive on $[0,4]$ and
$(m_1n_1)'=-\beta(m_1^2+n_1^2)$ by cancellation of the $L_1$
terms. Differentiating the reciprocal and adding $c_1'$ gives
the second formula.

On $B$ we have $|c_2'|+|c_3'|\le Ce^2$ by the table and
$|\beta|\le Ce$. For pair $1$, $m_1(0)n_1(0)\sim ac\,e^{-2}$,
so $c_1+1/(m_1n_1)$ starts at $O(e^2)$. Its derivative is
$O(e^4)$ on $B$, $O(e^2)$ on $D$ and zero elsewhere. These
bounds will be used on subintervals as well.

To compute all three increments and retain the leading term of
the small one, we use a second solution in each pair. If
$(m,n)^T$ and $(p,q)^T$ solve the same spatial system, then
$D_*=mq-np$ is constant and
\[
                 (p/m)'=-D_*\beta/m^2.
\]
Indeed the diagonal terms cancel in $p'm-pm'$. Let $I_i$ be the
integral of $-\beta/m^2$ over $[0,4]$ for the \emph{unscaled}
column of pair $i$ used in Step 1. Then
\[
             c_1(4)=I_1/e,\qquad c_2(4)=I_2/(ge),\qquad
             c_3(4)=I_3/e
\]
in the preliminary normalization. Write $e_1=(1,0)^T$,
$e_2=(0,1)^T$ and $P_*=(S_3v_+)_1$. Take the second solution
equal to $e_1$ at time $4$ in pair $1$, and equal to $e_2$ at
time $0$ in pairs $2,3$. The three values of $D_*$ are
$-1/e,1,1$, respectively. Evaluating $p/m$ at the two endpoints
gives the exact identities
\[
 I_1=e\left(\frac{(S_1^{-1}e_1)_1}{P_*}-1\right),\qquad
 I_2=(S_2e_2)_1,\qquad I_3=\frac{(S_3e_2)_1}{P_*}.
\]

By Step 1 and \eqref{eq:periodconstants},
$P_*=(3/\sqrt2+O(e))e^{-2}$. In $Q_1^{-1}U_1^{-1}e_1$ the
column after $U_1^{-1}$ is $(O(1),O(e))^T$. The next factor
$D_{1/q_C}$ gives $(O(e),O(1))^T$, and $T_B^{-1}$ preserves
these bounds. The factor $D_{p_A/E_e}$ gives a bounded first
entry. Thus $(S_1^{-1}e_1)_1=O(1)$ and $I_1=-e+O(e^3)$.
For the third pair,
\[
 Q_3e_2=\binom{-q_C b/p_A}{b_-/(p_A q_C)}.
\]
Since $(U_3)_{11}=\sqrt2+O(e^2)$, $(U_3)_{12}=O(e)$,
$q_C/p_A=\sqrt3/2+O(e)$ and $b=2\sqrt3\,e+O(e^2)$, we get
$(S_3e_2)_1=-3\sqrt2\,e+O(e^2)$. In particular
$I_3=-2e^3+O(e^4)$.

For the middle pair write $S_2e_2=(m,n)^T$. The determinant
with the fixed column $v_-$ gives $n+2m/e=1$. Put
$\sigma=fe\sinh(t_2)/t_2$ and $\lambda=(U_2^{-1})_{11}$.
The first row of $U_2^{-1}$ is $(\lambda,-\sigma)$, and
$U_2^{-1}v_-=Wv_-$ gives $\lambda+2\sigma/e=W$. Consequently
\[
  Wm-\sigma=\lambda m-\sigma n
    =(U_2^{-1}S_2e_2)_1
    =-\frac{E b}{p_Aq_C}+O(e^4)=O(e^3).
\]
Here the first entry of $Q_2e_2$ gives the displayed fraction.
All the interpolation errors are negligible. Since
$t_2=f(1+e^2/4)$ and $W=\exp(t_2)$, we obtain
\[
  \frac{I_2}{e}=\frac{f(1-\exp(-2t_2))}{2t_2}+O(e^2)
               =\frac38+O(e^2).
\]
Upon dividing by the squares of the preliminary multipliers, we
have proved
\[
 c_1(4)=-1+O(e^2),\qquad c_2(4)=\tfrac12+O(e^2),\qquad
 c_3(4)=-2e^2+O(e^3).
\]

\smallskip
\noindent\emph{Step 5. Exact normalization and the half period.}
Let $\Delta_i=c_i(8)$ for the preliminary normalization.
By the exchange, $c_1'(t+4)=c_3'(t)$, $c_2'(t+4)=c_2'(t)$
and $c_3'(t+4)=c_1'(t)$. Consequently
\[
 \Delta_1=\Delta_3=c_1(4)+c_3(4)=-1+O(e^2),\qquad
 \Delta_2=2c_2(4)=1+O(e^2).
\]
For all sufficiently small $e$ these entries have the signs of
the corresponding diagonal entries of $J$. Multiply each spatial
column by $\sqrt{|\Delta_i|}$ and divide the corresponding $c_i$
by $|\Delta_i|$. This gives exactly the equation for the new $c_i$
in \eqref{eq:cubeevol} with zero initial value. The new full
increments are $(-1,1,-1)$, and the exchange persists since the
multipliers for $1,3$ agree. These multipliers are $1+O(e^2)$.
All equivalents and orders of magnitude for the columns obtained
above remain valid. Equalities such as \eqref{eq:periodDdata}
were for the preliminary normalization. From now on the columns
and $c_i$ are always the final ones.

Since $|\Delta_3|=1+O(e^2)$, the final value is
$\delta=c_3(4)=-2e^2+O(e^3)$. In particular $|\delta|\le3e^2$
for small $e$. Now use $R$ for the permutation matrix
interchanging axes $1,3$. With
$C(t)=\diag(c_1(t),c_2(t),c_3(t))$, the identities for $c_i'$
$C(t)=\diag(c_1(t),c_2(t),c_3(t))$, the identities for $c_i'$
give
\[
 C(t+4)=R C(t)R^T+C(4),\qquad
             C(4)=\diag(-1-\delta,1/2,\delta).
\]

Indeed, differentiation gives zero for
$C(t+4)-RC(t)R^T$, so its value is the one at $t=0$.
The first diagonal entry of $C(4)$ plus the third is $-1$, and
twice the second is $1$, by the normalized full increments.
To check the effect on the Hessian, write
$\mathcal H(t,v)=D^2u_0(x)$ at \eqref{eq:u} wherever the
position projection is regular. Under $(t,v)\mapsto(t+4,Rv)$
the cubic $p(v)$ is unchanged, $w(v)$ goes to $Rw(v)$ and
$X_0$ is multiplied by $\rho_0$. Using \eqref{eq-XP} on the
spatial components gives
\[
    x_{\rm new}=\rho_0^{-1}Rx,\qquad
    y_{\rm new}=\rho_0^{-1}Ry+C(4)x_{\rm new}.
\]
Differentiating in $x_{\rm new}$ yields
\begin{equation}\label{eq:halfperiod}
 \mathcal H(t+4,Rv)=R\mathcal H(t,v)R^{\mathsf T}
                     +\operatorname{diag}(-1-\delta,1/2,\delta).
\end{equation}
The change in position is invertible, so regularity at one point
of this identity implies regularity at the other. Applying it
twice gives the addition of $J$. Finally choose $c_0$ by the
convergent integral of Section~\ref{sec:cube} with $T=2\log\rho_0$.
This completes the proof of Lemma~\ref{lem:period-data}. \hfill$\square$

\subsection{Estimates for the ratios}

We give the remaining estimates used in Sections~\ref{sec:halfsheets}--\ref{sec:early}.
The elapsed time in each unit interval is denoted by $s\in[0,1]$.
A useful rule on any interval with $\beta=0$ and constant $L_l$
is
\begin{equation}\label{eq:perioddiag}
 m_l(t+s)=m_l(t)\exp(L_l s),\qquad
 k_l(t+s)=k_l(t)\exp(-2L_l s).
\end{equation}
This follows either from \eqref{eq-ratio} or by taking the ratio
of the two diagonal transfer factors. It includes the case $l=0$
with $L_0=H$. We use $p_A,q_C$ as defined after \eqref{eq:periodconstants}.

\smallskip
\noindent\emph{Interval $A$.}
Put $\theta=1/2$, $z=e^{-1}\exp(-2h_1s)=e^{-1}p_A^{-2s}$
and $\gamma=\theta E^{-2s}$. Since
$k_1(0)=\theta e+O(e^3)$ and $k_0(0)=O(e)$, we obtain
\begin{align*}
 k_1&=(\theta e+O(e^3))p_A^{2s} E_e^{-2s}
              =(\gamma+o(1))/z,\\
 k_2&=-rz,\qquad k_3=z,\qquad
 k_0=k_0(0)p_A^{-2s} E_e^{-2s}=O(e^2 z).
\end{align*}
The first error is uniform since $E_e\to E>0$ and $0\le s\le1$.
Notice $z$ decreases from $1/e$ to $e/a_e$, so in particular
$k_0(1)=O(e^3)$.

\smallskip
\noindent\emph{Interval $D$.}
We estimate $D$ before $B$ because we will use the ratios at the
beginning of $D$ as terminal data on $C$. We have already proved
that $k_1=1/e$ and $k_2=-r/e$ up to negligible errors throughout
$D$, that $k_3(3)=O(e^3)$ and that $k_3=O(e)$ there.
Also $k_0(3)=k_0(2)q_C^{-2}E^{-2}=O(e^3)$ by \eqref{eq:perioddiag}
on $C$. Set $y_l(s)=k_l(3+s)/e$ for $l=0,3$. On the constant
part of $D$ we have $2L_3=f+O(e^2)$ and $2H=rf+O(e^2)$.
The equation \eqref{eq-ratio} then reads
\[
 y_3'=f(1-e^2 y_3^2)-2L_3y_3=f-fy_3+O(e^2),\qquad
 y_0'=f-rf y_0+O(e^2),
\]
using the boundedness of both $y_l$. On the transitions the
difference from the same linear equations is at most
$C(1+|\log e|)$, since $|\beta|/e\le C$ there. Its integral
over both transitions is negligible. For $y'+\alpha y=f+R_0$
with $\alpha>0$ we have
\[
 y(s)=\exp(-\alpha s)y(0)
 +\frac{f}{\alpha}(1-\exp(-\alpha s))
 +\int_0^s\exp(-\alpha(s-u))R_0(u)\,du .
\]
The integral is bounded by $\int_0^1|R_0(u)|\,du$. Thus, including
the transitions,
\begin{equation}\label{eq:periodDrat}
 \frac{k_3(3+s)}{e}=1-\exp(-fs)+O(e^2),\qquad
 \frac{k_0(3+s)}{e}=\frac{1-\exp(-rfs)}r+O(e^2).
\end{equation}
In particular $k_0\ge-Ce^3$ on $D$, and by the half period
$k_0(0)/e=(1-2^{-r})/r+O(e^2)>0$. Hence $k_0(1)>0$ as well.
The estimates on $D_-$ are those of $D$ with $1,3$ interchanged.
Thus the formulas for the ratios on $A$ also apply on $D_-$ with
$z=1/e$ and $\gamma=1-\exp(-fs)$, allowing negligible errors in
$k_2,k_3$.

\smallskip
\noindent\emph{Interval $B$.}
Write $F(s)$ for the forward transfer from time $1$ to $1+s$
and $G(s)$ for the backward transfer from $2$ to $1+s$ for
each spatial pair. They can depend on the pair during interpolation.
Uniformly in $s$ and in the pair, with
$M=\left(\begin{smallmatrix}1&-1\\-1&-1\end{smallmatrix}\right)$,
\[
 F(s)=I+d_e e s M+O(e^2),\qquad
 G(s)=I-d_e e(1-s)M+O(e^2).
\]
Indeed, for the constant part this is the exponential series
with error at most $C e^2$, and the transfer errors from
interpolating are negligible. The entries of $G(s)$ are
nonnegative by the reversed equation used in the positivity proof.

For the first ratio use the reciprocal, which remains small even
at the end of $B$. By \eqref{eq:perioddiag} on $C$,
$k_1(2)=q_C^2 k_1(3)\sim c/e^3$. Put $w=m_1(2)/n_1(2)\sim e^3/c$,
and let $L_B=e k_1(1+s)$. The backward transfer gives exactly
\[
 \frac1{L_B}
  =\frac{G_{11}w+G_{12}}{e(G_{21}w+G_{22})}.
\]
The denominator is $e(1+O(e))$ and the numerator is
$d_e e(1-s)+O(e^2)$. Moreover the numerator is at least
$G_{11}w\ge w/2$. Using both conclusions we have
\begin{equation}\label{eq:periodBrecip}
       1/L_B=d(1-s)+O(e),\qquad 1/L_B\ge c_* e^2 .
\end{equation}
The second estimate is needed near $s=1$, where the first alone
does not control the sign or size of $L_B$.

The initial ratios $k_2(1)=-re/a_e$, $k_3(1)=e/a_e$ are $O(e)$.
For either initial value $k$, the final ratio after $F(s)$ is
\[
       \frac{F_{21}+F_{22}k}{F_{11}+F_{12}k}
          =k-d_e e s+O(e^2),
\]
since the numerator is $k-d_e es+O(e^2)$ and the denominator
is $1+O(e)$. For the zeroth ratio start at $k_0(1)=O(e^3)$.
On the constant part $H=3d_e e$ and $k_0=O(e)$, so
$k_0'=-d_e e+O(e^2)$ by \eqref{eq-ratio}. The integral over the
transitions is bounded by $C\tau e(1+|\log e|)$, which is
negligible. We have proved, throughout $B$,
\[
 \frac{k_2}{e}=-\frac ra-ds+O(e),\qquad
 \frac{k_3}{e}=\frac1a-ds+O(e),\qquad
 \frac{k_0}{e}=-ds+O(e).
\]

\smallskip
\noindent\emph{Interval $C$.}
Set $\zeta=\exp(-2h_2 s)=q_C^{-2s}$ and
$H_*=d-1/a=5/\sqrt3$. For $k_1,k_2$ apply \eqref{eq:perioddiag}
backwards from time $3$. For $k_3,k_0$ apply it forwards from
time $2$. We obtain
\begin{align*}
 k_1&=k_1(3) q_C^{2(1-s)}\sim c\zeta/e^3,&
 k_2&=k_2(3)(E/q_C)^{2(1-s)}
                \sim-r E^{2(1-s)}e/(c\zeta),\\
 k_3&=k_3(2)\zeta\sim-H_* e\zeta,&
 k_0&=k_0(2)E^{-2s}\zeta\sim-d E^{-2s}e\zeta .
\end{align*}
All these equivalents are relative, even near $s=1$. For example,
the quotient of $k_1$ by $c\zeta/e^3$ is exactly
$e k_1(3)c_e/c$, independent of $s$.

We record explicitly how small transition errors may be used in
the following sections. For every subinterval of one period,
$\int\|B_l(t)\|\,dt\le C(1+|\log e|)$ by the table. The integral
series of the transfer, or the differential inequality for the
length of a solution column, bounds both the transfer and its
inverse by $\exp(\int\|B_l(t)\|\,dt)\le C e^{-M}$ for some $M$.
Each initial column has length bounded above and below by powers
of $e$ up to fixed constants. For the zeroth column this follows
from $m_0(0)=1$, $|k_0(0)|<1$. The direct and inverse bounds give
the same assertion for the lengths at every time in the period.
Since
\[
             m_l=\frac{|(m_l,n_l)|}{\sqrt{1+k_l^2}}
\]
and the ratios just estimated are all bounded by powers of $1/e$,
both $m_l$ and $1/m_l$ have at most polynomial growth in $1/e$.
The differential equations therefore bound the first time
derivatives of $m_l,n_l,k_l,c_i$ by powers of $1/e$ as well.
Over a transition of width at most $\tau$, replacing any of these
quantities by its value at either endpoint introduces only a
negligible error. Multiplication by any fixed powers of $1/e$
still leaves this error negligible.

\subsection{Column estimates used in the Hessians}

We collect the amplitude and drift estimates in the normalization
that gives \eqref{eq:halfperiod}. In a formula with several
components the notation $\sim$ will be understood componentwise.

\smallskip
\noindent\emph{Intervals $A,D_-$.}
Use
\[
 \begin{array}{c|ccc}
      &z&P&E_A\\ \hline
 A    & e^{-1}p_A^{-2s}&1&E^s\\
 D_-  & 1/e&\exp(f(1-s))&1
 \end{array}
 \qquad U_*=\frac1{rg}.
\]
Then
\begin{equation}\label{eq:periodADcols}
\begin{aligned}
 (m_1,m_2,m_3)&\sim
 \left(\frac{\sqrt{2ac}\, E_A\sqrt z}{e\sqrt P},
        \frac{\sqrt g\, P^{r/2}}{\sqrt z},
        \frac1{\sqrt{Pz}}\right),\\
 c_1&=O(e^4),\qquad
 (c_2,c_3)=\big(-U_*(1-P^{-r}),1-P\big)+o(1).
\end{aligned}
\end{equation}
On $A$ use the initial values
$m_1(0)\sim\sqrt{2ac}\, e^{-3/2}$,
$m_2(0)\sim\sqrt{ge}$ and $m_3(0)\sim\sqrt e$.
The respective factors are $(E_e/p_A)^s,p_A^s,p_A^s$ and
$p_A^{-s}=\sqrt{ez}$. The $c_i$ vanish throughout $A$.
On $D_-$ the three amplitudes are those on $D$ in reverse
index order. The required estimates follow from
\eqref{eq:periodDdata} and the formula for $m_3(3+s)$, since
$V^{s-1}\sim P^{-1/2}$, $W^{1-s}\sim P^{r/2}$,
$\exp(fs/2)=\sqrt{2/P}$, and the final normalization factors
tend to one. For $c_i$ integrate backwards from zero over the
part of $D_-$ from elapsed time $s$ to $1$. There $c_1'=O(e^4)$,
and except for negligible contributions on the transitions we have
\[
 \begin{aligned}
 c_2(s-1)&=-\frac fg\int_s^1\exp(-rf(1-u))\,du+o(1)
              =-\frac{1-P^{-r}}{rg}+o(1),\\
 c_3(s-1)&=-f\int_s^1\exp(f(1-u))\,du+o(1)=1-P+o(1).
 \end{aligned}
\]
Indeed $c_i'=fe/m_i^2$ on the constant part. The uniform relative
errors in the amplitudes give uniform additive $o(1)$ errors in
these two bounded integrands.

\smallskip
\noindent\emph{Intervals $B,C$.}
Take $(\zeta,E_s)=(1,1)$ on $B$ and
$(\zeta,E_s)=(q_C^{-2s},E^s)$ on $C$. Then
\begin{equation}\label{eq:periodBCcols}
\begin{aligned}
 (n_1,m_2,m_3)&\sim
 \left(\sqrt{c/2}\,e^{-3/2}\sqrt\zeta,\,
       \sqrt{ag/e}\, E_s\sqrt\zeta,\,
       \frac{\sqrt{a/e}}{\sqrt\zeta}\right),\\
 \left|c_1+\frac1{m_1 n_1}\right|+|c_2|+|c_3|&=O(e^2).
\end{aligned}
\end{equation}
We have proved the first line on $B$ in Step 3 of the normalization
argument. On $C$ the factors for $n_1,m_2,m_3$ are
$q_C^{-s},(E/q_C)^s,q_C^s$ respectively. For the second line,
\eqref{eq:driftidentities} gave the estimates on $[0,4]$ for
$c_1+1/(m_1n_1)$, and on $[0,3]$ for $c_2,c_3$.
The normalization divides each of these quantities by the
corresponding $|\Delta_i|=1+O(e^2)$, which preserves the estimates.

\section{Estimates for the Hessians}\label{sec:halfsheets}

There are two tasks in this section. We have to show that the
projection onto the position variables is regular, in order to
apply Lemma~\ref{lem-cube}. We also need bounds for the Hessians
as $e\downarrow0$. The estimates must hold even at points which
approach an edge of the cube at a rate depending on $e$.
We will obtain both results from the same polynomial.
Its value tests regularity and its partial derivatives give the
principal minors of a matrix closely related to the Hessian.

\subsection{The projection determinant}
Let $p=v_1v_2v_3$, $w=Dp$, $\cB(v)=D_vw$, and put
\[
 K=\diag(k_1,k_2,k_3),\qquad M=\diag(m_1,m_2,m_3),\qquad
 C_*=\diag(c_1,c_2,c_3).
\]
Here $K$ denotes a diagonal matrix, distinct from the scalar
used for the initial data in Section~\ref{sec:controls}. The
matrix $\cB$ has zero diagonal and $\cB_{ij}=v_k$ for distinct
$i,j,k$. We have $\cB v=2w$ and $w^Tv=3p$. In particular, with
$P=k_1k_2k_3$, we claim
\begin{equation}\label{cubicjac}
 D(v)=1-\sum k_i k_j v_k^2+2(P-k_0)p
              +k_0\sum k_i v_j^2v_k^2-k_0Pp^2 ,
\end{equation}
where each sum is over the three cyclic arrangements of $1,2,3$.

To verify this, put $W=I+K\cB$. In the determinant defining $D(v)$
in Section~\ref{sec:cube}, subtract from the first column the sum
of the three derivative columns with coefficients $v_1,v_2,v_3$.
This gives
\[
 D(v)=
 \det\begin{pmatrix}1-2k_0p& k_0w^T\\ -Kw&W\end{pmatrix}
 =(1-2k_0p)\det W+k_0w^T(\operatorname{adj}W)Kw.
\]
The last equality is expansion by cofactors, so it applies even
when $W$ is singular. To compute its terms, write
\[
 W=\begin{pmatrix}
  1&k_1v_3&k_1v_2\\
  k_2v_3&1&k_2v_1\\
  k_3v_2&k_3v_1&1
 \end{pmatrix}.
\]
Expanding the determinant and the two by two cofactors gives
\begin{align*}
 \det W&=1-\sum k_i k_jv_k^2+2Pp,\\
 (\operatorname{adj}W)_{ii}&=1-k_jk_kv_i^2,\qquad
 (\operatorname{adj}W)_{ij}=k_i(k_kv_iv_j-v_k)\quad(i\ne j).
\end{align*}
In the expression $w^T(\operatorname{adj}W)Kw$ the diagonal
terms sum to $\sum k_iw_i^2-3Pp^2$. Since $w_iw_j=pv_k$ for
$i\ne j$, the six remaining terms sum to
$6Pp^2-2p\sum k_ik_jv_k^2$. Substituting proves \eqref{cubicjac}.

For a point on face $i$, put $\omega_i=(1-v_j^2)(1-v_k^2)$ and
\begin{equation}\label{eq:facepolynomial}
 \mathcal P=D(v)+\frac{\beta\omega_i}{2h_i}(k_i-k_0)(1-k_jk_k).
\end{equation}
Thus $2h_i\mathcal P$ is the right hand side of
\eqref{eq:orientation}. At any point of the whole cube we also
use $\mathcal P=D(v)$ when all three $v$ variables vary with time
fixed. We refer to these two choices as the moving face and the
fixed-time case, respectively. If two faces meet, the extra term
vanishes for both choices of face.

We consider the four consecutive intervals $D_-,A,B,C$ and set
$U_*:=1/(rg)=2/3$. Write $M_{[ij]}$ for the principal block of
a matrix $M$ on coordinates $i,j$, in this order.
A limit on a collection of intervals means the limit along any
sequence $e\downarrow0$ with the times on these intervals and
the points anywhere on the cube boundary, provided the limit exists.
All constants in this section are uniform in time on the indicated
intervals and in the allowed points. In an interpolation the columns
of the transfer may be evaluated at the adjacent endpoint up to
negligible errors. The coefficients $\beta,h_i$ in
\eqref{eq:facepolynomial} always have their actual values.

\begin{lemma}\label{lem:limitingsheets}
For all sufficiently small $e>0$, the projection determinants in
\eqref{cubicjac} on the whole cube and \eqref{eq:orientation} on
each moving face are positive for every time.
The Hessians $\mathcal H(t,v)$ on $D_-,A,B,C$ are uniformly bounded.
Every limit $H$ on $D_-,A$ satisfies
\begin{equation}\label{eq:AA}
 H_{1j}=0\quad(1\le j\le3),\qquad -U_*\le H_{22}\le0,\qquad H_{33}\le1,
 \qquad H_{23}^2\ge(H_{22}+U_*)H_{33}.
\end{equation}
The limits on $B,C$ are nonpositive of rank at most one, with
$H_{22}\ge-4/21$. On $B$ outside the terminal interpolation
we have $\mathcal H_{11}\to0$.
\end{lemma}

\subsection{Proof of Lemma~\ref{lem:limitingsheets}. Slopes before the change in the spatial pairs}

First we obtain formulas valid wherever the projection determinants
are positive. Their positivity will follow separately by estimating
\eqref{cubicjac} and \eqref{eq:facepolynomial} directly. Thus we do
not need to know in advance that the parametrization is one-to-one.

At fixed time the slope of the parametrized graph $(x,y)$ is
$\mathcal H^0=D_vy(D_vx)^{-1}$. On the moving face, use the three
variables $t,v_j,v_k$ in place of $v_1,v_2,v_3$ to define its
slope $\mathcal H$. By $du_0=y\cdot dx$, this is the Hessian in
the local $x$ coordinates. Put $q=k_0/(1-2k_0p)$ and denote by
$e_i$ the $i$th coordinate vector. We will show that
\begin{gather}
\begin{aligned}
 T&=\cB(v)+qww^T, & N_i&=e_i+qv_iw,\\
 T_i&=T+\mu_iN_iN_i^T, &
 \mu_i&=\frac{\beta\omega_i}{2h_i-\beta q\omega_i},
\end{aligned}\label{eq:prenormal}\\
 \mathcal H=C_*+M^{-1}T_i(I+KT_i)^{-1}M^{-1}.
 \label{eq:postnormal}
\end{gather}
Here $T$ is a matrix, used only in the slope calculation.
For $\mathcal H^0$ the same formula holds with $T_i$ replaced by $T$.
We will also obtain
\[
 \mathcal H\ge\mathcal H^0\quad\text{if }\beta\ge0,
 \qquad
 \mathcal H\le\mathcal H^0\quad\text{if }\beta\le0.
\]

\smallskip
\noindent\emph{Step 1. The fixed-time derivative.}
Fix a time and use the linear change of variables
\[
      y'=m_0M(y-C_*x),\qquad x'=m_0M^{-1}x-Ky'.
\]
All matrices and $m_0$ in the change are frozen at the chosen time,
including when we later take time derivatives. At this time
\eqref{eq-XP} and \eqref{eq:u} give
\[
             x'=v/R,\qquad y'=w/R,\qquad R=1+k_0p .
\]
Since $|p|\le1$ and $k_0=O(e)$, both $R$ and $1-2k_0p$ are at
least $1/2$ for small $e$. Direct differentiation gives
\[
 RD_vx'=I-\frac{k_0}{R}vw^T,\qquad
 RD_vy'=\cB-\frac{k_0}{R}ww^T .
\]
The inverse of $RD_vx'$ is $I+qvw^T$, as one verifies by multiplying
and using $w^Tv=3p$ and $1+3pq=R/(1-2k_0p)$. Thus
\[
 R N_i^T D_vx'=e_i^T,\qquad
 D_vy'(D_vx')^{-1}
 =\cB+\left(2q-\frac{k_0}{R}(1+3pq)\right)ww^T=T .
\]

\smallskip
\noindent\emph{Step 2. The time derivative on face $i$.}
We write $\partial_j=\partial_{v_j}$. The two angular columns
$\partial_j(x',y'),\partial_k(x',y')$ already satisfy the slope
relation with $T$. Because the change to $(x',y')$ is frozen,
\eqref{eq:face-time-reduced} applies to $W'=(x',y')$ and gives
\begin{equation}\label{eq:normalizedvelocity}
 \partial_t W'
       \equiv-v_i\big(2h_i\partial_i+\beta\omega_i\partial_j\partial_k\big)W'
       \pmod{\operatorname{span}\{\partial_jW',\partial_kW'\}}.
\end{equation}
We apply the two linear maps
$(\xi,\pi)\mapsto N_i^T\xi$ and $(\xi,\pi)\mapsto\pi-T\xi$.
Both vanish on the indicated span by Step 1. Thus after either
application the congruence becomes an equality.

Keep $T$ and $N_i$ fixed at the point of differentiation.
From $Rx'=v$, $Ry'=w$, and $\partial_j\partial_k R=k_0v_i$,
\begin{align*}
 R N_i^T\partial_j\partial_k x'
    &=-k_0v_i N_i^Tx'=-k_0v_i^2(1+3pq)/R=-q,\\
 R\partial_j\partial_k(y'-Tx')
    &=e_i-k_0v_i(y'-Tx')=e_i+qv_iw=N_i .
\end{align*}
In the first line $N_i^T\partial_j x'=N_i^T\partial_k x'=0$
and $v_i^2=1$. In the second, all first derivatives of $y'-Tx'$
vanish and $y'-Tx'=-(1+3pq)w/R$. It follows that
\[
 R N_i^T\partial_t x'=-v_i(2h_i-\beta q\omega_i),\qquad
 R(\partial_t y'-T\partial_t x')=-v_i\beta\omega_iN_i .
\]
The factor $2h_i-\beta q\omega_i$ is positive. In fact on $B$
we have $0\le\beta\le h_i$ and $|q|=O(e)$. On $D_-$ and $D$
we have $\beta\le0$, $|\beta|\le fe$, $q\ge-Ce^3$ and
$h_i\ge e^3$, so the factor is at least $2e^3-Ce^4$. Elsewhere
$\beta=0$ or we have a translate of these cases. Thus the time
column is independent of the angular columns. Dividing the two
identities shows that $T_i$ in \eqref{eq:prenormal} sends
$\partial_t x'$ to $\partial_t y'$. It sends the other two position
columns to the corresponding gradient columns because $N_i$ is
orthogonal to them. This proves the moving slope formula before
undoing the linear change.

\smallskip
\noindent\emph{Step 3. Returning to $x,y$.}
For a slope $S=T_i$ or $T$ the inverse change reads
\[
   x=m_0^{-1}M(x'+Ky'),\qquad
   y=C_*x+m_0^{-1}M^{-1}y' .
\]
The first differential is $m_0^{-1}M(I+KS)\,dx'$.
As a result the ratio of the position determinant with $K$
to that with zero in its place is $\det(I+KS)$. To relate this
fact to \eqref{eq:facepolynomial}, we are varying only the
\emph{frozen linear change} on the tangent columns. More precisely,
for arbitrary spatial ratios $k_l'$ we replace $X_l$ in the
projection columns at the point by
\[
  X_l+(k_l'-k_l)m_l^2(P_l-c_lX_l),\qquad 1\le l\le3.
\]
The coefficients in this operation are constant. On the whole
cube at the chosen time it replaces $m_l(v_l+k_lw_l)$ by
$m_l(v_l+k_l'w_l)$. Formula \eqref{eq-Zt} for the time column
uses only the position, its cube derivatives and the linear
operation $Z\mapsto\widehat Z$. It is therefore preserved under
this constant change. In particular \eqref{eq:orientation} with
the new ratios computes the new determinant, with the same
$h_l,\beta,m_l$ and $k_0$. The factor from division by $X_0$ in
each projection determinant is $X_0^{-4}$, independent of the
three spatial ratios. Consequently, denoting the value with all
three spatial ratios zero by $\mathcal P(0)$, we have
\begin{equation}\label{eq:detfactor}
 \mathcal P=\mathcal P(0)\det(I+KS),\qquad
 \mathcal P(0)=
 \begin{cases}
  1-2k_0p, & S=T\ \text{at fixed time},\\
  (1-2k_0p)(1-\beta q\omega_i/(2h_i)), & S=T_i\ \text{on face }i .
 \end{cases}
\end{equation}
Both factors $\mathcal P(0)$ are positive by Steps 1 and 2.
This argument also shows that \eqref{eq:detfactor} is a polynomial
identity for arbitrary spatial ratios, without an invertibility
assumption on $I+KS$.

When $\mathcal P>0$, the inverse exists. Solving for $dx'$ and
substituting into $dy$ gives \eqref{eq:postnormal}. The matrix
$S(I+KS)^{-1}$ is symmetric since
$(I+SK)S=S(I+KS)$. To check the claimed order, put
$A=I+KT$, $A_i=I+KT_i$. Subtracting gives
\begin{align*}
  T_i A_i^{-1}-TA^{-1}
   &=(I+TK)^{-1}(T_i-T)A_i^{-1}\\
   &=\mu_i(A^{-T}N_i)(N_i^TA_i^{-1}).
\end{align*}
For the first equality multiply on the left by $I+TK$ and on
the right by $A_i$. Now $A_i=A+\mu_i K N_iN_i^T$, whence
\[
  N_i^TA^{-1}A_i=(1+\mu_i N_i^TA^{-1}K N_i)N_i^T
           =\frac{\det A_i}{\det A}N_i^T.
\]
Here $\det(I+ab^T)=1+b^Ta$ follows by multilinearity of
the determinant since any two columns of $ab^T$ are dependent.
The difference of the two slopes in the original variables is thus
\[
 \mathcal H-\mathcal H^0=
 \mu_i\frac{\det A}{\det A_i}
     (M^{-1}A^{-T}N_i)(M^{-1}A^{-T}N_i)^T .
\]
Both determinants are positive when both projections are positive,
and $\mu_i$ has the sign of $\beta$ or is zero. This proves the order.

\subsection{How to obtain the principal minors}

The magnitudes of the $m_i$ and $k_i$ vary considerably.
Before differentiating the determinant we can rescale the three
spatial ratios separately. Let $L$ be any positive diagonal matrix
and set
\begin{equation}\label{eq:LKQ}
 \diag(\kappa_i)=LKL,\qquad R_*=M^{-1}L,\qquad
 Q=L^{-1}S(I+KS)^{-1}L^{-1}.
\end{equation}
Thus $\mathcal H=C_*+R_*Q R_*$ for the moving slope, and the
same formula applies to $\mathcal H^0$ with $S=T$. In all the
following polynomial calculations, we vary the three $\kappa_i$
independently, keeping the other quantities, including $L$, fixed.
We write $\mathcal P(\kappa)$ for the result of substituting
$k_i=\kappa_i/L_{ii}^2$ into $\mathcal P$.
For $\xi\in\R^3$ and a nonempty subset $I$ of $\{1,2,3\}$ we have
\begin{equation}\label{eq:allminors}
 \frac{\mathcal P(\kappa+\xi)}{\mathcal P(\kappa)}
   =\det(I_3+\diag(\xi)Q),
 \qquad \det Q_{[I]}=\frac{\partial_I\mathcal P}{\mathcal P} .
\end{equation}
Here $I_3$ is the identity, $[I]$ selects the principal block
on $I$, and $\partial_I$ differentiates once in each variable in
$I$. Indeed, by \eqref{eq:detfactor} the ratio is
\[
 \det\big(I_3+L^{-1}\diag(\xi)L^{-1}S(I_3+KS)^{-1}\big).
\]
Conjugate the matrix by $L$ on the left and $L^{-1}$ on the right.
Expanding the resulting determinant in its rows, the coefficient
of $\prod_{i\in I}\xi_i$ is the determinant with rows in $I$
taken from $Q$ and the other rows from $I_3$, namely $\det Q_{[I]}$.
The coefficient on the left is the displayed partial derivative
divided by $\mathcal P$. In particular,
\begin{equation}\label{eq:squaredmixed}
 Q_{ii}=\frac{\partial_i\mathcal P}{\mathcal P},\qquad
 Q_{ij}^2=Q_{ii}Q_{jj}-\frac{\partial_i\partial_j\mathcal P}{\mathcal P}
                       \quad(i\ne j),
\end{equation}
using the symmetry of $Q$. This recovers the size of the mixed
entries without computing any eigenvectors.

For later use we make explicit how errors in the coefficients are
estimated. A polynomial affine in each of three variables separately
has the form $G(\kappa)=\sum_J a_J\prod_{j\in J}\kappa_j$, with $J$
running over the subsets of $\{1,2,3\}$. We have
\[
 \partial_I G(\kappa)=\sum_{J\supseteq I}a_J\prod_{j\in J\setminus I}\kappa_j,
\]
where the sum includes $J=I$. If $|\kappa|,|\widetilde\kappa|\le M$,
$M\ge1$, changing one factor at a time changes each product by at
most $3M^2|\kappa-\widetilde\kappa|$. Consequently, if
$|a_J|\le KW$ and $|a_J-\widetilde a_J|\le\delta W$, then
\[
 |\partial_I G(\kappa)-\partial_I\widetilde G(\widetilde\kappa)|
 \le 8W\big(3KM^2|\kappa-\widetilde\kappa|+M^3\delta\big).
\]
Here $W$ is held fixed in the differentiation. In particular, it
need not be bounded as $e$ tends to zero.

We will use positive numbers $\sigma_i$ and write
\[
   \sigma=\sigma_1\sigma_2\sigma_3,\qquad
   V_i=\sigma_i v_i,\qquad L_{ii}=\sigma_i/\sqrt{\sigma}.
\]
Then $\kappa_i=k_i\sigma_i^2/\sigma$. The polynomial
\eqref{cubicjac} is unchanged under
\[
               (v,k_i,k_0)\longmapsto (V,\kappa_i,k_0/\sigma).
\]
For instance $\kappa_i\kappa_j V_k^2=k_ik_jv_k^2$,
$\prod V_i=\sigma p$, $\prod\kappa_i=P/\sigma$, and
$(k_0/\sigma)\kappa_i V_j^2V_k^2=k_0k_i v_j^2v_k^2$.
The moving term in \eqref{eq:facepolynomial} will be transformed
separately, with $\omega_i$ always evaluated at the original $v$.

\subsection{The intervals \texorpdfstring{$A,D_-$}{A and D-}}

\smallskip
\noindent\emph{Step 1. Choice of scales.}
With $s\in[0,1]$ denoting elapsed time in the interval, put
\[
\begin{array}{c|ccc}
 &z&P&\gamma\\ \hline
 A&e^{-1}\exp(-2h_1s)&1&\theta E^{-2s}\\
 D_-&1/e&\exp(f(1-s))&1-P/2 .
\end{array}
\]
The letter $P$ here and in the rest of this subsection denotes the
quantity in this table. In particular $1\le P\le2$ and
$0\le\gamma\le\theta=1/2$. Use $(\sigma_1,\sigma_2,\sigma_3)=(z,1,1)$,
so
\[
 V=(X,y_2,y_3)=(zv_1,v_2,v_3),\qquad
 L=\diag(\sqrt z,1/\sqrt z,1/\sqrt z).
\]
The ratios of Section~\ref{sec:controls} give
\[
 \kappa=(zk_1,k_2/z,k_3/z)=(\gamma,-r,1)+o(1),
                  \qquad k_0/z=O(e^2).
\]
The amplitude and drift estimates in \eqref{eq:periodADcols} give
\begin{equation}\label{eq:ADnormal}
\begin{aligned}
 (R_*)_{11}&=O(e),&
 ((R_*)_{22},(R_*)_{33})
   &=\big(P^{-r/2}/\sqrt g,\sqrt P\big)+o(1),\\
 c_1&=O(e^4),&
 (c_2,c_3)&=\big(-U_*(1-P^{-r}),1-P\big)+o(1).
\end{aligned}
\end{equation}
In fact $m_1\asymp\sqrt z/e$, $m_2\sim\sqrt{g/z}\,P^{r/2}$
and $m_3\sim1/\sqrt{zP}$. Dividing the entries of $L$ by these
amplitudes gives the first line. Here $P$ on $D_-$ accounts
for transferring backwards from time zero, with axes $1,3$
exchanged relative to $D$.

\smallskip
\noindent\emph{Step 2. The polynomial after rescaling.}
For $i=2,3$ set
\[
 \ell_i=\frac{|\beta|\omega_i}{2eh_i}\quad\text{on moving face }i
\]
and $\ell_i=0$ otherwise. In particular both vanish at fixed time,
on $A$, and at all points which belong to two faces. On $D_-$
the value of $\ell_2$ can be large, but it is nonnegative.
When $\beta\ne0$ on $D_-$, $h_3=(l_2-l_1)/2+\nu$
by the exchange of axes, and $|\beta|\le fe$. Hence
\[
 0\le\ell_3\le \left(\frac{2}{r+1}+o(1)\right)(1-y_2^2).
\]
In this inequality we used $2h_3\to f(r+1)/2$ during the
nonzero part of the pulse. Define
\[
 \mathfrak b=\kappa_1 y_3^2+\ell_2,\quad
 \mathfrak c=\kappa_1 y_2^2+\ell_3,\quad
 \mathfrak t=X-\kappa_1 y_2y_3,\qquad
 W_A=1+X^2+\ell_2 .
\]
Then, as an identity up to an error in each coefficient of the
polynomial in $\kappa$,
\begin{equation}\label{eq:Dpoly}
 \mathcal P=(1-\kappa_2\mathfrak b)(1-\kappa_3\mathfrak c)
            -\kappa_2\kappa_3\mathfrak t^2
            +O(e^2 W_A).
\end{equation}
To check this, first omit all moving terms and the terms containing
$k_0/z$. What remains is
\begin{align*}
 &1-\kappa_1\kappa_2 y_3^2-\kappa_1\kappa_3 y_2^2
   -\kappa_2\kappa_3 X^2+2\kappa_1\kappa_2\kappa_3 Xy_2y_3\\
 &\qquad=(1-\kappa_1\kappa_2 y_3^2)(1-\kappa_1\kappa_3 y_2^2)
                 -\kappa_2\kappa_3(X-\kappa_1y_2y_3)^2 .
\end{align*}
Every omitted term containing $k_0/z$ is bounded coefficient by
coefficient by $Ce^2(1+X^2)$, since $|y_2|,|y_3|\le1$.
On face $2$ of $D_-$ the extra term is exactly
\[
        -\ell_2(\kappa_2-e k_0)(1-\kappa_1\kappa_3).
\]
Its first part introduces $\ell_2$ in $\mathfrak b$, since $y_2^2=1$,
and the rest has coefficients $O(e^2\ell_2)$. On face $3$ the
term is $-\ell_3(\kappa_3-e k_0)(1-\kappa_1\kappa_2)$, which
introduces $\ell_3$ in $\mathfrak c$ since $y_3^2=1$, with the
same type of error. On face $1$ it is
\[
 \frac{\beta\omega_1}{2h_1}(e\kappa_1-k_0)
                     (1-\kappa_2\kappa_3/e^2).
\]
If $\beta\ne0$, then $h_1$ is bounded below on $D_-$ since
$h_1=(l_2+l_1)/2\to f(r-1)/4>0$. Thus its coefficients are
$O(1)$, which suffices because $X^2=e^{-2}$ on this face of $D_-$.
This proves \eqref{eq:Dpoly}, including both interpolations.

\smallskip
\noindent\emph{Step 3. A lower bound uniform in the scales.}
In the leading polynomial in \eqref{eq:Dpoly} evaluate at
$(\gamma,-r,1)$, taking derivatives before evaluation when
required. In the rest of this subsection $\mathfrak b,\mathfrak c,
\mathfrak t$ stand for the values at $\kappa_1=\gamma$. We get
\[
 \mathfrak d=(1+r\mathfrak b)(1-\mathfrak c)+r\mathfrak t^2.
\]
We claim $\mathfrak d\asymp W_A$. Indeed $\ell_2\le\mathfrak b
\le\ell_2+1/2$ and
\[
 0\le\mathfrak c\le
    \tfrac12 y_2^2+\big(2/(r+1)+o(1)\big)(1-y_2^2)
    \le \tfrac34
\]
for sufficiently small $e$. Also $|\mathfrak t-X|\le1/2$,
so $X^2\le2\mathfrak t^2+1/2$ and
$\mathfrak t^2\le2X^2+1/2$. These inequalities prove the claim.
Every coefficient of the leading polynomial is $O(W_A)$
by Step 2. Since $\kappa$ stays in a fixed bounded set,
its replacement by $(\gamma,-r,1)$ changes the polynomial
and each of its partial derivatives by $o(W_A)$, by the mean
value theorem. In particular
\[
        \mathcal P=\mathfrak d+o(W_A)>0 .
\]
For small $e$ the error has absolute value at most
$\mathfrak d/2$, uniformly. Dividing any of the differentiated
expressions by $\mathcal P$ therefore gives the corresponding
derivative of the leading polynomial divided by $\mathfrak d$,
up to $o(1)$. Indeed, the error in the numerator divided by
$\mathcal P$ is $o(1)$, and replacing $1/\mathcal P$ by
$1/\mathfrak d$ costs $o(1/W_A)$ times a numerator of size $O(W_A)$.
All principal minors in \eqref{eq:allminors} are consequently
bounded, and \eqref{eq:squaredmixed} bounds every entry of $Q$.

For example, since $r=2$, the preceding estimates give
\[
 \tfrac18 W_A\le \tfrac14(1+2\ell_2)+2\mathfrak t^2
 \le \mathfrak d\le 2+2\ell_2+2\mathfrak t^2\le 4W_A.
\]
Let $N,N_0$ be the two numerators just compared, with
$|N_0|\le KW_A$. If both $|N-N_0|$ and
$|\mathcal P-\mathfrak d|$ are at most $\delta W_A$,
$\delta\le1/16$, then $\mathcal P\ge W_A/16$ and
\[
 \left|\frac{N}{\mathcal P}-\frac{N_0}{\mathfrak d}\right|
 \le \frac{|N-N_0|}{\mathcal P}
   +\frac{|N_0|}{\mathfrak d}\frac{|\mathcal P-\mathfrak d|}{\mathcal P}
 \le16(1+8K)\delta .
\]
Thus even if $\ell_2$ tends to infinity no convergence of $\ell_2$
is needed to pass to the inequalities below.

\smallskip
\noindent\emph{Step 4. The limiting restrictions.}
We give the calculation for the $2,3$ block. With $\kappa_1=\gamma$
the leading polynomial is
\[
        1-\kappa_2\mathfrak b-\kappa_3\mathfrak c
                    +\kappa_2\kappa_3 L_*,\qquad
        L_*=\mathfrak b\mathfrak c-\mathfrak t^2 .
\]
At $\kappa_2=-r$, $\kappa_3=1$ the two first derivatives and
the mixed derivative are $-\mathfrak b+L_*$, $-\mathfrak c-rL_*$
and $L_*$. Their relation
\[
 (-\mathfrak b+L_*)(-\mathfrak c-rL_*)-L_*\mathfrak d
                  =\mathfrak b\mathfrak c-L_*=\mathfrak t^2
\]
gives the square of the mixed entry. In full, \eqref{eq:squaredmixed}
yields
\begin{equation}\label{eq:Qs}
 \begin{aligned}
 Q_{22}+1/r&=\frac{1-\mathfrak c}{r\mathfrak d}+o(1),&
 Q_{33}&=1-\frac{1+r\mathfrak b}{\mathfrak d}+o(1),\\
 Q_{23}^2&=\mathfrak t^2/\mathfrak d^2+o(1),&
 Q_{23}^2-(Q_{22}+1/r)Q_{33}&=\frac{\mathfrak c}{r\mathfrak d}+o(1).
 \end{aligned}
\end{equation}
For the last identity, multiply the leading terms of the difference
by $r\mathfrak d^2$. The result is
$r\mathfrak t^2-(1-\mathfrak c)(\mathfrak d-1-r\mathfrak b)
=\mathfrak c\mathfrak d$.
Since $\mathfrak d\ge1-\mathfrak c>0$, these formulas imply
$0\le Q_{22}+1/r\le 1/r$ and $Q_{33}\le1$, up to $o(1)$.

By \eqref{eq:ADnormal} the whole Hessian is bounded and its first
row tends uniformly to zero. The remaining entries satisfy
\begin{align*}
 \mathcal H_{22}+U_*&=\frac{P^{-r}}{g}(Q_{22}+1/r)+o(1),\\
 \mathcal H_{33}&=1-P+P Q_{33}+o(1),\qquad
 \mathcal H_{23}^2=\frac{P^{1-r}}{g}Q_{23}^2+o(1).
\end{align*}
As $P\ge1$, the limiting bounds on the diagonal follow. Moreover,
\begin{align*}
 &\mathcal H_{23}^2-(\mathcal H_{22}+U_*)\mathcal H_{33}\\
 &\qquad=
 \frac{P^{1-r}}g\big[Q_{23}^2-(Q_{22}+1/r)Q_{33}\big]
 +\frac{P^{-r}}g(P-1)(Q_{22}+1/r)+o(1).
\end{align*}
Both displayed terms on the right have nonnegative lower limits.
This proves \eqref{eq:AA}.

\subsection{The intervals \texorpdfstring{$B,C$}{B and C}. Inverting one ratio}

The preceding choice of scales kept all three $\kappa_i$ bounded.
On $B,C$ it is convenient to keep $1/\kappa_1,\kappa_2,\kappa_3$
bounded instead. Use
\[
 (\sigma_1,\sigma_2,\sigma_3)=(e,\zeta,1),\qquad
 V=(X,Y,Z)=(ev_1,\zeta v_2,v_3),
\]
with $(\zeta,E_s)=(1,1)$ on $B$ and
$(\zeta,E_s)=(\exp(-2h_2s),E^s)$ on $C$, where $s$ is the
elapsed time. We then have
\[
 \kappa_1=\frac{e k_1}{\zeta},\quad
 \kappa_2=\frac{\zeta k_2}e,\quad
 \kappa_3=\frac{k_3}{e\zeta},\quad q_*=\frac{k_0}{e\zeta}.
\]
Since $k_1>0$ here, define
\[
          \chi=-1/\kappa_1,\qquad
          \mathcal D=\mathcal P/\kappa_1 .
\]
As $\mathcal P$ is affine in each $\kappa_i$ separately,
$\mathcal D$ is a polynomial affine in each of
$\chi,\kappa_2,\kappa_3$ separately.

We first verify how the minors change. For $\mathcal D$ in
the three new variables, \eqref{eq:allminors} holds with
\[
   Q'=D_1(Q-e_1e_1^T/\kappa_1)D_1,\qquad
   D_1=\diag(\kappa_1,1,1)
\]
in place of $Q$. In fact, replacing $\chi$ by $\chi+\xi_1$
changes $\kappa_1$ into $\kappa_1/(1-\kappa_1\xi_1)$. Thus
the ratio for $\mathcal D$ equals
\[
 (1-\kappa_1\xi_1)\det\!\left[
 I_3+\diag\left(\frac{\kappa_1^2\xi_1}{1-\kappa_1\xi_1},
                        \xi_2,\xi_3\right)Q\right].
\]
Move the prefactor into the first row, which becomes
\[
 (1-\kappa_1\xi_1+\kappa_1^2\xi_1Q_{11},
      \ \kappa_1^2\xi_1Q_{12},\ \kappa_1^2\xi_1Q_{13}).
\]
Multiplication on the left by $D_1^{-1}$ and on the right by $D_1$
now gives $I_3+\diag(\xi)Q'$. It suffices to make this calculation
near $\xi=0$ since we are comparing polynomial coefficients.
In particular, with $\partial_1=\partial_\chi$ and
$\partial_j=\partial_{\kappa_j}$ for $j=2,3$, we get
\begin{equation}\label{eq:invminors}
                    \det Q'_{[I]}=\partial_I\mathcal D/\mathcal D .
\end{equation}

Next $Q=D_1^{-1}Q'D_1^{-1}+e_1e_1^T/\kappa_1$.
Since $\kappa_1=L_{11}^2 n_1/m_1$, the last term contributes
$1/(m_1n_1)$ in coordinate $1$ after multiplication by $R_*$
on both sides. Set $p_1=c_1+1/(m_1n_1)$. We obtain
\begin{equation}\label{eq:BCscales}
\begin{aligned}
 \mathcal H&=\diag(p_1,c_2,c_3)+R' Q' R',\\
 R'&=R_*D_1^{-1}
   =\diag\left(\frac1{L_{11} n_1},\frac{L_{22}}{m_2},\frac{L_{33}}{m_3}\right)\\
 &\sim\diag\left(e\sqrt{2/c},\frac1{E_s\sqrt{ag}},\frac1{\sqrt a}\right).
\end{aligned}
\end{equation}
The equivalences are entrywise, uniformly on $B,C$. Indeed
$L_{11}=\sqrt{e/\zeta}$, $L_{22}=\sqrt{\zeta/e}$,
$L_{33}=1/\sqrt{e\zeta}$, and \eqref{eq:periodBCcols} gives
\[
 n_1\sim\sqrt{c/2}\,e^{-3/2}\sqrt\zeta,\qquad
 m_2\sim\sqrt{ag/e}\,E_s\sqrt\zeta,\qquad
 m_3\sim\sqrt{a/e}/\sqrt\zeta .
\]
Also $p_1,c_2,c_3=O(e^2)$ by \eqref{eq:driftidentities}
and the estimates in Section~\ref{sec:controls}. In particular the
use of $p_1$ has included the term $1/(m_1n_1)$ in the diagonal
before passing to any limit.

\subsection{Lower bounds on \texorpdfstring{$B,C$}{B and C} and derivatives of the determinant}

\smallskip
\noindent\emph{Step 1. Exact expansion.}
Let $\lambda=\beta\omega_1/(2eh_1)$ on moving face $1$ of $B$,
and set $\lambda=0$ in every other case. As $0\le\beta\le h_1$
on $B$, we have $0\le\lambda\le1/(2e)$. Then
\begin{equation}\label{eq:BCexpansion}
 \mathcal D=-\chi-\kappa_2 Z^2-\kappa_3 Y^2
                  +q_*Y^2Z^2+\lambda+\mathcal R.
\end{equation}
For use in differentiating, write $\mathcal R=\mathcal R_0+
\mathcal R_{\rm face}$.
The remainder $\mathcal R_0$ from \eqref{cubicjac} is
\begin{align*}
 \mathcal R_0={}&
 \chi\big[\kappa_2\kappa_3X^2+2q_* XYZ
           -q_*X^2(\kappa_2 Z^2+\kappa_3 Y^2)\big]\\
 &+\kappa_2\kappa_3(2XYZ-q_*X^2Y^2Z^2).
\end{align*}
For example, the term $2(\kappa_1\kappa_2\kappa_3-q_*)XYZ$
of the original polynomial becomes
$2\kappa_2\kappa_3 XYZ+2q_*\chi XYZ$ upon division by $\kappa_1$.
For the moving terms on $B$, where $\zeta=1$, use
$k_1=\kappa_1/e$, $k_2=e\kappa_2$, $k_3=e\kappa_3$, and $k_0=e q_*$.
Then
\[
 \mathcal R_{\rm face}=
 \begin{cases}
  \lambda[(1+e^2 q_*\chi)(1-e^2\kappa_2\kappa_3)-1],
              &\text{on face }1\text{ of }B,\\[2pt]
  \displaystyle-\frac{e\beta\omega_i}{2h_i}
                   (\kappa_i-q_*)(\chi+\kappa_l),
              &\text{on face }i=2,3\text{ of }B,\\
  0,          &\text{otherwise},
 \end{cases}
\]
where $l$ is the other index in $\{2,3\}$. These are the terms of
\eqref{eq:facepolynomial} divided by $\kappa_1$, with $\lambda$
already taken out on face $1$. At fixed time both $\lambda$ and
$\mathcal R_{\rm face}$ are zero.

\smallskip
\noindent\emph{Step 2. Error estimates at the correct scale.}
For clarity we list the ratio estimates after the rescaling. They
follow by substituting the estimates at the end of Section~\ref{sec:controls}
into the definitions of $\chi,\kappa_2,\kappa_3,q_*$. Each
entry in the table is valid up to $o(1)$, and for $-\chi$ on $C$
we have the stronger equivalence $-\chi\sim e^2/c$.
\[
\begin{array}{c|cccc}
 &-\chi&\kappa_2&\kappa_3&q_*\\ \hline
 B&d(1-s)&-r/a-ds&1/a-ds&-ds\\
 C&e^2/c&-rE^2/(c E_s^2)&-H_*&-d/E_s^2 .
\end{array}
\]
Here $H_*=d-1/a=5/\sqrt3$. Also $-\chi\ge c_*e^2$ on $B$
by the backward transfer estimate for $1/L_B=1/(ek_1)$.
In particular all four quantities are uniformly bounded and
\[
 D_*:=-\chi+Y^2+Z^2+\lambda\ge c_*e^2.
\]
This can be small near the end of $B$, so an absolute $O(e)$
bound on $\mathcal R$ would be insufficient.

We record the estimates needed in \eqref{eq:invminors}, allowing
$I=\varnothing$ to mean no differentiation. With the other data
fixed, including $q_*,\lambda$, we have
\begin{equation}\label{eq:BCerrors}
 \begin{aligned}
  |\partial_I\mathcal R|&\le CeD_* &&(I\subset\{2,3\}),\\
  |\partial_I\mathcal R|&\le Ce &&(I\subset\{1,2,3\}).
 \end{aligned}
\end{equation}
Indeed $|X|\le e$, $|Y|,|Z|\le1$, and
$2|XYZ|\le e(Y^2+Z^2)$. As a polynomial in $\kappa_2,\kappa_3$
the bracket multiplying $\chi$ in $\mathcal R_0$ has coefficients
bounded by $C[e^2+e(Y^2+Z^2)]\le Ce$. Thus that part, with
any of the differentiations in $\kappa_2,\kappa_3$, is bounded
by $Ce|\chi|$, and after a $\chi$ derivative by $Ce$. The
remaining term of $\mathcal R_0$ is bounded with its derivatives
by $Ce(Y^2+Z^2)$. On face $1$ the subtracted $1$ in
$\mathcal R_{\rm face}$ leaves a factor $e^2$ in each monomial.
The bound there is $Ce^2\lambda$, which is at most $Ce$ and also
at most $CeD_*$. On faces $2,3$ the prefactor is bounded by
$e/2$, and either $Y^2=1$ or $Z^2=1$ since $\zeta=1$ on $B$.
Thus $D_*\ge1$ there. These estimates give both lines of
\eqref{eq:BCerrors}. In particular $\mathcal R=O(eD_*)$.

\smallskip
\noindent\emph{Step 3. Positivity.}
We show that $\mathcal D\asymp D_*$. In \eqref{eq:BCexpansion}
keep $-\chi$ exact and replace only $\kappa_2,\kappa_3,q_*$
by the table entries. Their errors are multiplied by $Z^2,Y^2$
or $Y^2Z^2$, giving an error $o(D_*)$. On $B$ put
$P=-\chi+ds=d+o(1)$. The leading expression on $B$ becomes
\[
  -\chi+(r/a+ds)Z^2+(ds-1/a)Y^2-dsY^2 Z^2+\lambda.
\]
Collecting terms with $ds=P+\chi$ gives the first line below.
The second follows by direct substitution on $C$.
\begin{equation}\label{eq:BCden}
\begin{aligned}
 B:\quad \mathcal D&=-\chi(1-Y^2)(1-Z^2)+(P-1/a)Y^2\\
           &\qquad+[r/a+P(1-Y^2)]Z^2+\lambda+o(D_*),\\
 C:\quad \mathcal D&=-\chi+H_*Y^2+
      [rE^2/c-dY^2]Z^2/E_s^2+o(D_*).
\end{aligned}
\end{equation}
Let $F_B,F_C$ denote the displayed expressions without the errors.
On $B$ we have $P-1/a\ge H_*/2>0$ for small $e$.
If $(1-Y^2)(1-Z^2)\ge1/2$, then
\[
 F_B\ge(-\chi)/2+(H_*/2)Y^2+(r/a)Z^2+\lambda .
\]
Otherwise $Y^2+Z^2>1/2$ since
$(1-Y^2)(1-Z^2)\ge1-Y^2-Z^2$. As $-\chi$ is bounded this
implies $D_*\le C(Y^2+Z^2+\lambda)$, and the last three
terms of the lower bound still apply. On $C$ use
$rE^2/c=r/a+d$ and $1\le E_s\le E$ to get
\[
             F_C\ge -\chi+H_*Y^2+\frac{r}{aE^2}Z^2.
\]
Here $\lambda=0$. Thus in each case the main term is at least
$c_*D_*$ and at most $CD_*$. Reducing $e$ so that the relative
error has magnitude at most $c_*/2$ proves $\mathcal D\asymp D_*$.
Since $\kappa_1>0$, this proves $\mathcal P>0$ as well.

One may take a common lower bound $D_*/10$ for $\mathcal D$.
Indeed, on $B$ put $u=-\chi$, $y=Y^2$ and $z=Z^2$.
For small $e$ we have $u\le4$, $P-1/a\ge1$ and $r/a\ge1$.
Hence $F_B\ge u(1-y)(1-z)+y+z+\lambda$. Since
\[
 u-u(1-y)(1-z)=u(y+z-yz)\le4(y+z),
\]
we get $D_*\le5F_B$. On $C$ we have $H_*>1$ and
$r/(aE^2)>1/3$, whence $D_*\le3F_C$. It therefore suffices to
make the error in either line of \eqref{eq:BCden} at most $D_*/10$.

We will need the coefficient of $Z^2$ more precisely. The
inequality $Y^2\ge Y^2Z^2$ yields on $B$
\[
  F_B\ge\big[r/a+P(1-Y^2)+(P-1/a)Y^2\big]Z^2
       \ge (r/a+H_*+o(1))Z^2 .
\]
Likewise on $C$,
\[
 E_s^2F_C\ge \big[r/a+d+(H_*-d)Y^2\big]Z^2
             \ge (r/a+H_*)Z^2 .
\]
In the last inequality we used $H_*-d=-1/a$. Since $D_*$ is
bounded by a constant times the respective main term, the
$o(D_*)$ errors in \eqref{eq:BCden} change it only by a factor
$1+o(1)$. Using $r/a+H_*=7/a$ gives on both intervals
\begin{equation}\label{eq:lowerZ}
                   E_s^2\mathcal D\ge (7/a-o(1))Z^2.
\end{equation}

\subsection{The limiting Hessians on \texorpdfstring{$B,C$}{B and C}}

\smallskip
\noindent\emph{Step 1. The diagonal entries.}
From \eqref{eq:BCexpansion} and \eqref{eq:BCerrors},
\[
 \partial_\chi\mathcal D=-1+O(e),\quad
 \partial_{\kappa_2}\mathcal D=-Z^2+O(eD_*),\quad
 \partial_{\kappa_3}\mathcal D=-Y^2+O(eD_*).
\]
We apply \eqref{eq:invminors} and \eqref{eq:BCscales}. The
terms $Y^2/\mathcal D$, $Z^2/\mathcal D$ and $e^2/\mathcal D$
are uniformly bounded by $\mathcal D\asymp D_*\ge c_*e^2$ and
the definition of $D_*$. In particular, the relative $o(1)$
errors in the diagonal factors of \eqref{eq:BCscales} contribute
$o(1)$ in the last two entries. For the first, keep its factor
$(R'_{11})^2$ until after multiplication by $\mathcal D/e^2$.
This gives
\begin{align}
 \mathcal H_{22}&=-\frac{Z^2}{E_s^2 a g\mathcal D}+o(1),\qquad
 \mathcal H_{33}=-\frac{Y^2}{a\mathcal D}+o(1),\label{eq:BCvector}\\
 \mathcal D\,\frac{p_1-\mathcal H_{11}}{e^2}
      &=-\frac{(R'_{11})^2}{e^2}\partial_\chi\mathcal D
       =2/c+o(1).\label{eq:BCexact}
\end{align}
Thus the diagonal entries are bounded and nonpositive in the
limit since $p_1=O(e^2)$. By \eqref{eq:lowerZ},
$\mathcal H_{22}\ge-1/(7g)+o(1)=-4/21+o(1)$.

\smallskip
\noindent\emph{Step 2. Rank of the limit.}
Put $A'=\mathcal H-\diag(p_1,c_2,c_3)$. For any $I$ of size
two or three, \eqref{eq:BCscales} and \eqref{eq:invminors} give
\[
            \det A'_{[I]}=
        \left(\prod_{i\in I}(R'_{ii})^2\right)
                 \frac{\partial_I\mathcal D}{\mathcal D}.
\]
The terms preceding $\mathcal R$ in \eqref{eq:BCexpansion}
are affine in $(\chi,\kappa_2,\kappa_3)$ jointly. Hence
$\partial_I\mathcal D=\partial_I\mathcal R$ for these $I$.
If $1\in I$ the product of the squared factors is $O(e^2)$,
so \eqref{eq:BCerrors} gives $O(e^3/\mathcal D)=O(e)$.
If $I=\{2,3\}$, the bound is $O(eD_*/\mathcal D)=O(e)$.
In particular all mixed entries are bounded, since
$(A'_{ij})^2=A'_{ii}A'_{jj}-\det A'_{[ij]}$ for $i\ne j$.

As $A'-\mathcal H\to0$, every limit $H$ of $\mathcal H$ has
vanishing principal minors of orders two and three by continuity.
If all three diagonal entries vanish, the vanishing of the principal
minors of order two gives $H_{ij}^2=H_{ii}H_{jj}=0$ for $i\ne j$.
Otherwise some $H_{ii}<0$. After permuting the coordinates write
\[
 H=\begin{pmatrix} a & b^T\\ b & C\end{pmatrix},\qquad a<0.
\]
Subtracting multiples of the first row gives
$0=\det H=a\det(C-bb^T/a)$. Both diagonal entries of
$C-bb^T/a$ vanish by the two principal minors containing the first
coordinate. A symmetric two by two matrix with zero diagonal and
zero determinant is zero. Hence
\[
 H=-vv^T,\qquad v=\frac1{\sqrt{-a}}\binom{a}{b}.
\]
This proves $H\le0$ and $\operatorname{rank}H\le1$ in all cases.

\smallskip
\noindent\emph{Step 3. When the first entry does not tend to zero.}
Suppose along a sequence on $B,C$ that $|\mathcal H_{11}|\ge b$
for a fixed $b>0$. Then $|p_1-\mathcal H_{11}|\ge b/2$
for small $e$, so \eqref{eq:BCexact} gives $\mathcal D=O(e^2)$.
Since $D_*\le C\mathcal D$ is a sum of nonnegative terms, we get
\[
             Y,Z=O(e),\qquad -\chi=O(e^2),\qquad
             \lambda=O(e^2).
\]
If in addition $\mathcal H_{33}\to0$, then \eqref{eq:BCvector}
gives $Y^2=o(\mathcal D)$ and hence $Y=o(e)$. We will use this
observation when comparing different half periods.

On $B$ we have $Y=v_2$, $Z=v_3$, so the point must belong to
face $1$ for small $e$. Also $s\to1$ since $-\chi=d(1-s)+o(1)$.
This excludes the initial interpolation. On the constant part of
$B$ we would have $\beta=h_1$, giving
\[
       \lambda=\frac{(1-Y^2)(1-Z^2)}{2e}\sim\frac1{2e},
\]
contrary to $\lambda=O(e^2)$. Thus the only possibilities on $B$
are in its terminal interpolation. This proves the stated uniform
convergence of $\mathcal H_{11}$ to zero outside that interpolation,
since failure of uniform convergence would give just such a sequence
there.

In fact $\mathcal H_{11}=O(e^2)$ on this part of $B$. In the
initial interpolation $-\chi\ge d/2$ for small $e$. On the
constant part either $Y^2+Z^2\ge1/2$ or the point is on face $1$
and $(1-Y^2)(1-Z^2)>1/2$. In the latter case
$\lambda>1/(4e)$. Thus $D_*$ is bounded below by a positive
constant throughout, and the assertion follows from
\eqref{eq:BCexact} and $p_1=O(e^2)$.

We record how to take limits when the times and points are allowed
to vary. Given any sequence with $e\to0$, first pass to a subsequence
in one of $D_-,A,B,C$, distinguishing also the terminal interpolation
of $B$ from the rest of $B$. By the bounds just proved, a further
subsequence gives convergence of all six entries of $\mathcal H$.
On $B,C$, for example, writing $b_1=p_1$, $b_3=c_3$, we have
\[
 \mathcal H_{11}\mathcal H_{33}-\mathcal H_{13}^2
 =\det A'_{[13]}+b_1 A'_{33}+b_3 A'_{11}+b_1 b_3=O(e).
\]
Thus the limiting $1,3$ block has determinant zero even when
$\mathcal D$ tends to zero. The same subsequence gives all the
stated inequalities, since the errors in them tend to zero uniformly.

Finally the lower bounds on $\mathcal P$ were proved on the whole
cube at fixed time and on each moving face. In particular the
fixed-time calculations do not use saturation of any coordinate.
The fact that all $h_i$ are positive gives both strict inequalities
of Lemma~\ref{lem-cube} for $D_-,A,B,C$. These four intervals
cover a half period. Translation by four interchanges the spatial
ratios and coefficients on axes $1,3$, leaves $k_0$ unchanged and
interchanges the corresponding faces. Both determinant formulas
are invariant under this simultaneous permutation. The inequalities
therefore hold at every time. This completes the proof of
Lemma~\ref{lem:limitingsheets}. \hfill$\square$

\section{Comparisons of Hessians}\label{sec:arc}

For $x\ne0$ let $(t_x,v^x)$ be its parameters in \eqref{eq:u}, and
write $\mathcal H_x=\mathcal H(t_x,v^x)=D^2u_0(x)$. We say that $x$
lies on an interval if $t_x$ belongs to that interval. Our goal in
this and the next section is to rule out $\mathcal H_x\ge\mathcal H_y$
for $x\ne y$. Here and below $Q\ge0$ means $\xi^T Q\xi\ge0$ for all
$\xi$. Two matrices are called incomparable if neither order holds.
Since we can interchange the points, excluding this one inequality for
all ordered pairs gives incomparability.

The estimates of Lemma~\ref{lem:limitingsheets} alone do not settle the
question. Even for different intervals the limiting Hessians can
agree. We will use the structure of $p$ before passing to the limit.
Write
\[
 \cB(z)=Dw(z)=
 \begin{pmatrix}0&z_3&z_2\\z_3&0&z_1\\z_2&z_1&0\end{pmatrix},
 \qquad S=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
On a level $z_i=s$ we have $(w_j,w_k)^T=sS(z_j,z_k)^T$.
In particular the difference of the $j,k$ blocks for two
levels $s,s'$ has determinant $-(s-s')^2$. Adding any number to
one of its diagonal entries leaves this determinant unchanged.
We will recover this test, with controlled errors, on pieces of
the moving family. Because the levels may be arbitrarily close, an
absolute error of order $e$ would not suffice.

All comparisons are for sufficiently small $e>0$, uniformly in
the two points in the indicated sets. Each asserted exclusion has the form
\[
 \exists e_0>0\quad \forall e\in(0,e_0)\quad
 \forall\,(x,y)\ \text{in the specified case},\qquad
                \mathcal H_x\not\ge\mathcal H_y .
\]
If one fails for arbitrarily small $e$, choose a sequence $e\downarrow0$ and an ordered pair for
each $e$. We can pass to subsequences to fix choices from a finite
list of intervals, faces and orderings in time. When a coordinate
is not bounded we pass to a subsequence on which its absolute value
tends to infinity. Constants in estimates on bounded sets may
depend on a fixed bound for those sets. The assembly of the
comparisons is given in Proposition~\ref{prop-global}.

\subsection{Order under changes of position and gradient}
For a graph in position and gradient coordinates $(x,y)$ we call
$D_x y$ its slope. The graph $y=Du_0(x)$ has slope $\mathcal H_x$.
In this discussion $y$ denotes a gradient coordinate. We will also
compare points denoted by $x,y$ when no gradient coordinate is in use.

Consider a linear change in the three pairs
\[
 \bar x=A x+B y,\qquad \bar y=C x+D y,
\]
where $A,B,C,D$ are diagonal and $AD-BC=I_3$. The same discussion
applies in two pairs. At a slope $U$ we have $dy=U\,dx$. We say
the new projection is regular there if $A+BU$ is invertible.
In that case the transformed slope is
\[
                 \Phi(U)=(C+DU)(A+BU)^{-1}.
\]
It is symmetric when $U$ is symmetric. Indeed
$(A+BU)^T(C+DU)=AC+UBDU+ADU+UBC$, and the last two
terms are $U+BCU+UBC$. Multiplication of all pairs by the same
nonzero scalar does not affect the slope.

We will use the following order implication. If the projection
is regular along a continuous path of symmetric matrices from
$U_0$ to $U_1$, then
\begin{equation}\label{eq:arc-order}
                  U_0\le U_1\quad\Longrightarrow\quad
                  \Phi(U_0)\le\Phi(U_1).
\end{equation}
The path itself need not be ordered. Let $\Pi$ be the orthogonal
projection onto $\ker B$ and put
\[
       M(U)=(A+BU)B+\Pi=AB+BUB+\Pi .
\]
This symmetric matrix is nonsingular along the path. Indeed
$(A+BU)B$ takes values in $\operatorname{ran}B=(\ker B)^\perp$
since $A$ and $B$ commute. Thus $M(U)v=0$ implies $\Pi v=0$
and $(A+BU)Bv=0$. Regularity gives $Bv=0$, hence $v=0$.

Write $M_i=M(U_i)$. These matrices have the same number of
positive eigenvalues. At any point of the path take the spans
of the eigenvectors with positive and negative eigenvalues,
respectively. These subspaces remain strictly positive
and strictly negative for all nearby forms, by compactness of
their unit spheres. Their dimensions add up to the full dimension,
so the positive index is locally constant. Also $M_0\le M_1$
since $M_1-M_0=B(U_1-U_0)B$. Consequently the positive subspace
just described for $M_0$ and the negative one for $M_1$ intersect
only in zero, and their dimensions add up to the full dimension.

Fix a transformed position $\xi$. Choose $x,y$ with
$(A+BU_0)x=(A+BU_1)y=\xi$ and put
$w=(\Phi(U_1)-\Phi(U_0))\xi$. The inverse change has first row
of blocks $(D,-B)$, so $x-y=Bw$. Split $(I_3-\Pi)w=p+q$
in the two spaces just found, in that order. Put
$z=x-Bp=y+Bq$. Then
\[
 \xi^T w=x^TU_1y-y^TU_0x
     =z^T(U_1-U_0)z+p^TM_0p-q^TM_1q\ge0 .
\]
The first equality follows by substituting the two expressions
for $\xi$ in the two terms and using $AD-BC=I_3$. For the
second, substitute $x=z+Bp$, $y=z-Bq$. In addition to the first
term in $z$ this gives
\[
 p^TBU_0Bp-q^TBU_1Bq+(p-q)^TB(U_1y-U_0x).
\]
Here $B(U_1y-U_0x)=A(x-y)=AB(p+q)$, and $\Pi p=-\Pi q$, so
the two projection terms cancel. This proves \eqref{eq:arc-order}.

For the change $\bar x=x-Py$, $\bar y=y$ with $P$ diagonal,
write $F_P(U)=U(I_3-PU)^{-1}$ for the transformed slope.

In particular, subtracting $\theta y_i$ from $x_i$ with all other
coordinates unchanged gives, for $1-\theta U_{ii}\ne0$,
\begin{equation}\label{eq:arc-shear}
 F_{\theta e_i e_i^T}(U)=
 U+\frac{\theta}{1-\theta U_{ii}}\,(Ue_i)(Ue_i)^T .
\end{equation}
Indeed the inverse of $I_3-\theta e_i e_i^T U$ is
$I_3+\theta e_i e_i^T U/(1-\theta U_{ii})$, as is checked by
multiplication. Here $e_i$ denotes a coordinate unit vector.
If $1-\theta U_{ii}>0$ at two endpoints, the same holds along their
straight segment, so \eqref{eq:arc-order} applies.

\subsection{Coordinates on two arcs}
We first consider the triples of consecutive intervals
$A_0,B_0,C_0$ and $C_0,D_0,A_1$, called the first and second arcs.
Write $b=-\beta$ and let $I$ be its support within the arc.
We have $b\le0$ on the first arc and $b\ge0$ on the second. The
stages of interpolation at $D_0$ where only the rates change are
outside the interior of $I$.

We describe the same fixed linear change of variables for all
points of an arc. Let $t_*=\min I$ for now, and set
\[
 \mathcal G_i(t)=
 \begin{pmatrix}m_i&n_i\\ c_i m_i&c_i n_i+1/m_i\end{pmatrix}(t),
 \qquad i=1,2,3.
\]
Apply $m_0(t_*)\mathcal G_i(t_*)^{-1}$ to the pair $(x_i,y_i)^T$.
At time $t_*$ the resulting pairs are $(v_i,w_i)^T/(1+q p)$,
$q=k_0(t_*)$. We call these the intrinsic coordinates at the base
$t_*$. Optionally subtract the new gradient coordinate from the new
position in one pair $a$. Write $R=e_a e_a^T$ for this shear and
$R=0$ otherwise. We write the resulting position and gradient as
$X_t,Y_t$ at time $t$.

To specify the direction of a change of base, let
$\mathcal U_i(t_2,t_1)$ take the column $(m_i,n_i)^T$ from time
$t_1$ to time $t_2$ by \eqref{eq:cubeevol}. The transposes of both
rows of $\mathcal G_i$ satisfy the same system by \eqref{eq:cubeevol}.
Thus
\begin{equation}\label{eq:arc-transfer}
 \mathcal G_i(t_2)=\mathcal G_i(t_1)\mathcal U_i(t_2,t_1)^T,
 \qquad
 \mathcal G_i(t_2)^{-1}\mathcal G_i(t_1)=\mathcal U_i(t_2,t_1)^{-T}.
\end{equation}
Apart from the common scalar $m_0(t_2)/m_0(t_1)$, the second
matrix takes unsheared coordinates based at $t_1$ to those based
at $t_2$. Over a constant interval the transfer is symmetric,
so this is the usual inverse there.

In particular, if $b=0$ between the bases, put
$P=\diag(\exp(-2\int_{t_1}^{t_2} h_i))$. With bars denoting the
second base, positions, gradients, and any slope $G$ satisfy
\begin{equation}\label{eq:arc-rescale}
       \bar X=P^{-1}X,\qquad \bar Y=P Y/\det P,\qquad
       \bar G=PGP/\det P .
\end{equation}
Indeed the pair factors are $\exp(\int(H-L_i))$ and
$\exp(\int(H+L_i))$, since $m_0(t_2)/m_0(t_1)=\exp(\int H)$.
The slope formula follows by differentiation.

With integrals now from $t_*$ to $t$, set
\[
 \lambda_i=\exp(-2\int h_i),\quad z_i=\lambda_i v_i,\quad
 \Lambda_l=\int L_l,\quad \alpha_l=\exp(2\Lambda_l)
       \quad(1\le i\le3,\ 0\le l\le3).
\]
Recall $L_0=H$. Direct substitution gives
\begin{equation}\label{eq:arc-lambda}
 \lambda_1\lambda_2\lambda_3=\alpha_0^{-1},\qquad
 \alpha_i=\alpha_0\lambda_i^2=\frac{\lambda_i}{\lambda_j\lambda_k},
 \qquad \alpha_j\alpha_k=\lambda_i^{-2}.
\end{equation}
The point $z$ is on the boundary of the box of half lengths
$\lambda_i(t)$. The boxes are strictly nested since
$\lambda_i'=-2h_i\lambda_i<0$. Thus $z$ uniquely determines $t$
on the arc and then $v$. At two different points of the arc we
always have different $z$'s.

On $I$ the $\lambda_i,\alpha_l$ are bounded above and away from
zero, and $\int_I |b|\le Ce$. Indeed the rates are bounded on the
constant parts and the portions where they may be $O(1+|\log e|)$
have negligible length. On the first pulse all $\alpha_l=1+O(e)$
and $h_i\ge |b|$. On the second pulse $h_1,h_3\ge c_*>0$ and
$h_2=e^3$. These statements follow from the interpolation rules in
Section~\ref{sec:controls}. In either case $q=O(e^3)$ by the
ratio estimates there. Before $I$ only one coordinate of $z$ may
be large. It is $z_1$ for the first arc and $z_2$ for the second.
Its absolute value is at most $Ce^{-2}$, since exponentiating twice
the integral of the large rate over $A_0$ or $C_0$ gives $a_e/e^2$
or $c_e/e^2$, respectively, and the short additional interpolation
changes this by a bounded factor. The other two coordinates remain
bounded. On and after $I$ we have $|z_i|\le1$.

We now express the changes of variables in terms of $z$. For
$i>0$ and then for $l=0$ put
\begin{align*}
 N_i(t)&=\begin{pmatrix}1&-R_{ii}\\0&1\end{pmatrix}
 \mathcal G_i(t_*)^{-1}\mathcal G_i(t)
           \diag(\alpha_i^{-1/2},\alpha_i^{1/2}),\\
 N_0(t)&=\frac{(m_0(t),n_0(t))}{m_0(t_*)}
           \diag(\alpha_0^{-1/2},\alpha_0^{1/2}).
\end{align*}
Each $N_i$, $i>0$, has determinant one and $N_0$ is a row.
We have
\begin{align}
 \binom{X_{t,i}}{Y_{t,i}}&=
 \frac{N_i(t)\binom{z_i}{w_i(z)}}{N_0(t)\binom{1}{p(z)}},\notag\\
 N_l'&=b N_l\begin{pmatrix}0&\alpha_l\\\alpha_l^{-1}&0\end{pmatrix},
        \qquad 0\le l\le3,\label{eq:arcDflow}\\
 N_i(t_*)&=\begin{pmatrix}1&-R_{ii}\\0&1\end{pmatrix}\ (i>0),
 \qquad N_0(t_*)=(1,q).\notag
\end{align}
For the first equality observe from \eqref{eq:arc-lambda} that
\[
 \diag(\alpha_i^{-1/2},\alpha_i^{1/2})\binom{z_i}{w_i(z)}
      =\alpha_0^{-1/2}\binom{v_i}{w_i(v)},\qquad
 \alpha_0 p(z)=p(v).
\]
The common factor $\alpha_0^{-1/2}$ cancels in the quotient.
For the differential equation, the derivative of a row of
$\mathcal G_i$ is that row times
$\left(\begin{smallmatrix}L_i&b\\ b&-L_i\end{smallmatrix}\right)$.
Right multiplication by $\diag(\exp(-\Lambda_i),\exp(\Lambda_i))$
cancels the two diagonal terms on differentiation and gives the
stated off-diagonal factors. The same computation applies to
$(m_0,n_0)$. In particular $N_l$ is constant wherever $b=0$.

\subsection{The fixed-time slope}
We distinguish two derivatives. For fixed $t$ vary $z$ freely
in three variables in \eqref{eq:arcDflow}. The resulting slope is
$G_t=D_zY_t(D_zX_t)^{-1}$. On a face only two of these variables
are free and the third parameter is $t$. The resulting moving
slope $\mathcal K$ is the transform of $\mathcal H$.
We first study $G_t$. The notation $\partial_t$ below means
differentiation at fixed $z$.

For $|z|\le M_*$ with $M_*$ any fixed constant, we have
\begin{equation}\label{eq:arcG}
 X_t=z-Rw+O(e),\quad Y_t=w+O(e),\quad
 G_t=\cB+\cB R\cB+O(e).
\end{equation}
Here $w=w(z)$ and $\cB=\cB(z)$. These estimates hold with
any fixed number of $z$ derivatives. The partial time derivatives
of the three quantities are $O(|b|)$ with the same convention.
To verify this, integrate \eqref{eq:arcDflow}. The coefficient
has norm at most $C|b|$ on $I$ and vanishes elsewhere. For example,
on the interval from $t_*$ to any $t$ the supremum of
$\norm{N_l}$ is bounded by $\norm{N_l(t_*)}$ plus $Ce$ times
that supremum. For small $e$ this gives a uniform bound and then
$N_l(t)=N_l(t_*)+O(e)$. Also $N_l'=O(|b|)$. The denominator
in \eqref{eq:arcDflow} is $1+O(e)$ on the bounded set. Quotient
differentiation therefore gives the first two estimates. Since
$\cB_{aa}=0$, $R\cB R=0$ for each allowed $R$. Thus
\[
 (I_3-R\cB)^{-1}=I_3+R\cB,\qquad
 (D_zX_t)^{-1}=I_3+R\cB+O(e).
\]
The second equality follows by factoring out $I_3-R\cB$ and
inverting a matrix $I_3+O(e)$, whose inverse is bounded and
differs from $I_3$ by $O(e)$. This proves regularity at fixed
time. The derivative estimates follow by differentiating the
inverse via $d(U^{-1})=-U^{-1}(dU)U^{-1}$. Multiplying by
$D_zY_t$ gives the formula for $G_t$.

For use on levels that may extend beyond the actual box at a
given time, we note that $G_t$ is symmetric throughout these
bounded sets. For each $t$ the identity
$(D_zX_t)^TD_zY_t=(D_zY_t)^TD_zX_t$ holds on the interior of
the box by the fixed-time differential identity of
Section~\ref{sec:cube} and the pair changes of determinant one.
Clearing the common denominators gives a polynomial identity
in $z$, so it holds wherever the quotient is defined.

If $R=0$ and $N_l(t)=N_l(t_*)$ for all $l$, we have the exact
formulas
\begin{equation}\label{eq:arc-raw}
 X_t=\frac{z}{1+qp},\qquad Y_t=\frac{w}{1+qp},\qquad
 G_t=\cB+\frac{qww^T}{1-2qp}.
\end{equation}
In this formula $q=k_0(t_*)$ and $p=p(z)$. Indeed with
$d=1+qp$ we have $D_z X_t=(I_3-qzw^T/d)/d$. As $w^Tz=3p$,
its inverse is $d(I_3+qzw^T/(1-2qp))$. Multiplying on the left by
$(\cB-qww^T/d)/d$ and using $\cB z=2w$ proves the slope formula.
This calculation requires only $d\ne0$ and $1-2qp\ne0$.

When $R=0$ we need a more precise time derivative. We will also
use it with base at the end of a pulse, integrating backwards.
All the preceding estimates on bounded $z$ still hold if
$q=O(e)$ and the $\alpha_l$ are uniformly bounded above and
away from zero on the pulse. Indeed these are the only bounds
used in the integral argument. Set
$U=\diag(\alpha_1,\alpha_2,\alpha_3)$. On the pulse
\eqref{eq:arcDflow} gives
\[
 \partial_t X_t=b(Uw-\alpha_0 pz)+O(e|b|),\qquad
 \partial_t Y_t=b(U^{-1}z-\alpha_0 pw)+O(e|b|).
\]
For instance the differentiated denominator is
$b\alpha_0p+O(e|b|)$, and the differentiated numerators
are $bUw+O(e|b|)$ and $bU^{-1}z+O(e|b|)$. The errors obey the
same bounds with $z$ derivatives. Using
\[
 \partial_t G_t=(D_z\partial_t Y_t-G_t D_z\partial_t X_t)
                      (D_zX_t)^{-1},
\]
we obtain
\begin{align*}
 \partial_tG_t
 &=b\big[U^{-1}-\alpha_0(ww^T+p\cB)
       -\cB\{U\cB-\alpha_0(zw^T+pI_3)\}+O(e)\big]\\
 &=b\big[U^{-1}-\cB U\cB+\alpha_0 ww^T+O(e)\big].
\end{align*}
For distinct $i,j,k$ the $jj$ entry in brackets equals
\[
 \alpha_j^{-1}-\alpha_i z_k^2-\alpha_k z_i^2
              +\alpha_0 z_i^2z_k^2+O(e).
\]
Since $\alpha_j^{-1}=\alpha_0\lambda_i^2\lambda_k^2$ by
\eqref{eq:arc-lambda}, this yields
\begin{equation}\label{eq:arcF}
 (\partial_t G_t)_{jj}
   =b\big[\alpha_0(\lambda_i^2-z_i^2)(\lambda_k^2-z_k^2)+O(e)\big].
\end{equation}
The fact that $b$ multiplies the error is useful near an end
of a pulse.

\subsection{The moving slope on a face}
On face $l$ let
\[
 P_l=\prod_{j\ne l}(1-v_j^2),\qquad n_l=(D_zX_t)^{-T}e_l.
\]
Thus $P_l$ is the quantity $\omega_l$ of
Section~\ref{sec:halfsheets}. In the slope calculations
$n_l$ denotes this normal vector,
whereas inside $\mathcal G_l$ it denotes the scalar in
\eqref{eq:cubeevol}. We have $n_l^T D_zX_t e_m=\delta_{lm}$, so
$n_l$ is perpendicular to the two position columns for $m\ne l$.
On bounded $z$,
\begin{equation}\label{eq:arc-normal}
           n_l=e_l+\cB R e_l+O(e),\qquad (n_l)_l=1+O(e),
           \qquad \partial_t n_l=O(|b|),
\end{equation}
also with one $z$ derivative. In particular all these normals
are bounded above and away from zero. We claim that
\begin{align}
 \mathcal K&=G_t-r_l n_l n_l^T,\qquad
 r_l=\frac{b P_l(\alpha_l^{-1}+O(e))}
 {2h_l+b P_l(R_{ll}\alpha_l^{-1}+O(e))},\label{eq:arcDnegative}\\
 -C P_l&\le r_l\le0\ \text{on the first arc},\qquad
 0\le r_l\le CeP_l\ (l\ne2)\ \text{on the second}.\label{eq:arcrank}
\end{align}
On the second arc for $l=2$ in $I$ we use the formula only
with $a=2$, and then $0\le r_2\le C$. Outside $I$ every
correction is zero. We derive the formulas and check regularity
together.

Use a dot for the derivative at fixed $v$ along the moving face,
and put $W=(X_t,Y_t)$. We may add linear combinations of the two
face columns to $\dot W$ without changing the tangent space.
Writing $\equiv$ for equality modulo their span, we have for
$\{j,k\}=\{1,2,3\}\setminus\{l\}$
\begin{equation}\label{eq:arc-velocity}
 \dot W\equiv-2h_lz_l\,\partial_{z_l} W
       +\frac{b z_l P_l}{\alpha_l}\,\partial_{z_jz_k}W .
\end{equation}
Indeed \eqref{eq:face-time-reduced} applies to this fixed linear
image of $(x,y)$. At fixed $t$, $\partial_{v_m}=\lambda_m
\partial_{z_m}$, and $v_l\lambda_j\lambda_k=z_l/\alpha_l$.
This gives both coefficients including the sign $b=-\beta$.
To relate the two time derivatives explicitly, fixing $v$
gives $z_m'=-2h_m z_m$, so
$\dot W=\partial_t W-2\sum_m h_m z_m\partial_{z_m}W$.
In particular when $b=0$ the formula \eqref{eq:arcDflow}
gives $\partial_t W=0$, but $\dot W$ still has a position
component normal to the face.

The mixed derivative in \eqref{eq:arc-velocity} is
$(-Re_l,e_l)+O(e)$ by \eqref{eq:arcG}. Define the two scalars
\[
 \chi_l=-\frac{n_l^T\partial_{z_jz_k}X_t}{\alpha_l},\qquad
 \psi_l=\frac{\big(\partial_{z_jz_k}Y_t-
               G_t\partial_{z_jz_k}X_t\big)_l}{\alpha_l(n_l)_l}.
\]
These involve no division by $b$ or by $P_l$, which may vanish.
Since $n_l^T R e_l=R_{ll}+O(e)$ and $\alpha_l$ is bounded
away from zero on $I$, there $\chi_l=R_{ll}\alpha_l^{-1}+O(e)$.
Taking the scalar product of the position part of
\eqref{eq:arc-velocity} with $n_l$ kills the two omitted columns.
It gives exactly
\begin{equation}\label{eq:arc-speed}
 n_l^T\dot X=-z_l D_l,\qquad D_l=2h_l+bP_l\chi_l .
\end{equation}
We check $D_l>0$.
On the first pulse $h_l\ge|b|$ and $\alpha_l^{-1}=1+O(e)$, so
$D_l\ge(1-Ce)h_l$. On the second pulse for $l\ne2$,
$D_l\ge2h_l-Ce\ge c_*>0$ for small $e$. For $l=2$, $R_{22}=1$
and $\alpha_2^{-1}$ has a positive lower bound, giving
$D_2\ge2e^3+c_*bP_2$. Off the pulse $D_l=2h_l>0$. Since
$|z_l|=\lambda_l>0$, \eqref{eq:arc-speed} proves independence
of the three position columns.

Consequently $\mathcal K$ is defined and symmetric. The difference
$\mathcal K-G_t$ vanishes on the span of the two face columns in
position space, because the two graphs agree along the face.
A symmetric matrix $B$ vanishing on $n_l^\perp$ has the form
of a scalar times $n_l n_l^T$. Indeed $B n_l$ is orthogonal
to $n_l^\perp$ by symmetry, hence $B n_l=\gamma n_l$.
Writing $\xi=(\xi\cdot n_l)n_l/|n_l|^2+\xi^\perp$
then gives $B\xi=\gamma n_l n_l^T\xi/|n_l|^2$.
To determine the scalar here, apply the difference
to $\dot X$. The first term of \eqref{eq:arc-velocity} cancels
in $\dot Y-G_t\dot X$ by the definition of $G_t$. In the mixed
derivative the residual has $l$th component
\[
  \big(e_l+G_t R e_l\big)_l+O(e)=1+O(e),
\]
since $R e_l=0$ or $R=e_l e_l^T$ and in the latter case
$(\cB+\cB R\cB)_{ll}=0$. Thus $\psi_l=\alpha_l^{-1}+O(e)$ on $I$.
The residual of the full time column is parallel to $n_l$,
so its $l$th component determines it. Substitution of $\psi_l$
and division by $n_l^T\dot X$ give
\[
  \dot Y-G_t\dot X=bz_lP_l\psi_l n_l,\qquad
                 r_l=\frac{bP_l\psi_l}{2h_l+bP_l\chi_l}.
\]
This proves \eqref{eq:arcDnegative} with the two errors
specified, and applies also when $bP_l=0$.
The sign of $r_l$ is that of $b$ when $P_l>0$ on the interior
of $I$. The lower bounds on $D_l$ above give
\eqref{eq:arcrank} and $r_2\le C$ in the remaining case. In
particular if an edge belongs to two faces both corrections vanish.

\subsection{Reduction to bounded coordinates}
We initially take $R=0$ on the first arc and $R=e_2 e_2^T$
on the second. On and after $I$ we have proved regularity in
these coordinates. Before $I$ we have \eqref{eq:arc-raw} without
the optional shear, since $N_l$ stays constant. The bound
$|qp|=O(e)$ follows from $q=O(e^3)$, one coordinate bounded by
$Ce^{-2}$, and the other two bounded by a fixed constant. Thus
the unsheared position projection is regular. There is no moving
correction because $b=0$ and $-2h_lz_l\ne0$ on each face $l$.

Let $a$ be the index of the possibly large coordinate. Since
$w_a$ is bounded, the $aa$ entry in \eqref{eq:arc-raw} is
$O(e^3)$. The other two entries in column $a$ are bounded, as
the corresponding entries of $\cB$ involve the two bounded
coordinates and $|qw_aw_j|\le Ce$ for $j\ne a$. Hence by
\eqref{eq:arc-shear} the shear in this index, if used, is regular
and adds a bounded matrix. This proves regularity at every point
of either arc in the initially chosen coordinates. The parameter
space of an arc is an interval times $\partial\mathcal C$, hence
path connected. The original Hessian is continuous there by
Lemma~\ref{lem-cube}. Thus \eqref{eq:arc-order} shows that any
order of two original Hessians persists in these coordinates.

We dispose of pairs that have a point with large $z$. First let
both points precede $I$, so we may work without the shear on that
whole portion. Put $T_0=\max(1,|z_a^x|,|z_a^y|)$ and let $L$ be
diagonal with $L_{aa}=T_0$ and the other entries one. For
$\zeta=L^{-1}z$ we have
\[
 p(z)=T_0p(\zeta),\quad Lw(z)=T_0w(\zeta),\quad
 L\cB(z)L=T_0\cB(\zeta).
\]
Thus $LG_tL/T_0$ equals
\[
 \cB(\zeta)+
 \frac{T_0q\,w(\zeta)w(\zeta)^T}{1-2T_0q\,p(\zeta)}.
\]
The same $L,T_0$ are used at the two points. The second term and
its first derivatives are $O(e)$ on a fixed box containing both
$\zeta$'s, because $|T_0 q|\le Ce$. Its difference is therefore
bounded by $Ce|\zeta^x-\zeta^y|$. For every $d\in\R^3$ there is
an off-diagonal entry of $\cB(d)$ of magnitude at least $|d|/\sqrt3$.
On the associated coordinate plane its two eigenvalues are the
positive and negative of this magnitude. Testing the difference
on these two unit eigenvectors with $d=\zeta^x-\zeta^y\ne0$
gives both signs for small $e$. This contradicts any order, which
would be preserved by congruence and division by $T_0>0$.

If just one point precedes $I$ and $|z_a|\to\infty$ there,
divide the two slopes in the initially chosen coordinates by
$|z_a|$. In \eqref{eq:arc-raw} the difference from $\cB(z)$,
divided by $|z_a|$, is bounded by $Ce^3|z_a|\le Ce$
for $|z_a|\ge1$. Indeed $|w|\le C|z_a|$ there and
$|1-2qp|\ge1/2$. The bounded
shear correction divided by $|z_a|$ tends to zero as well. On
a subsequence the first normalized slope tends to $\cB(e_a)$
or $-\cB(e_a)$ and the other tends to zero by
\eqref{eq:arcG}--\eqref{eq:arcrank}. These limits cannot be
ordered, since $\cB(e_a)$ has eigenvalues $1,-1,0$ and a limit
of nonnegative matrices is nonnegative. It suffices from now on
to consider sequences with both $z$'s bounded.
In both arguments we may use just two tests in a coordinate
plane. Indeed, denote the normalized difference on that plane by
$\left(\begin{smallmatrix}a&b\\ b&c\end{smallmatrix}\right)$,
and the leading mixed entry by $s\ne0$. We have
\[
             |a|,\,|b-s|,\,|c|\le |s|/4
\]
for small $e$. In the first argument $|s|\ge|d|/\sqrt3$ and
the error is at most $Ce|d|$. In the second $|s|=1$ and the
error tends to zero. The two values $a+c\pm2b$ have opposite
signs, since $|a+c|\le|s|/2$ and $2|b|\ge3|s|/2$.

\subsection{Affine relations on a level}\label{sec:arcD}
Fix an index $i$ and use the shear $R=e_i e_i^T$. Write, locally in
this calculation,
\[
 N_l=\begin{pmatrix}a_l&b_l\\c_l&d_l\end{pmatrix},\quad
 N_0=(a_0,b_0),\quad q_t=b_0/a_0,\quad h=(j,k).
\]
Here $c_l$ is the entry of $N_l$, and $b_l$ is an entry, distinct
from the scalar $b=-\beta$. Use $a,b_*,c,d$ for the diagonal
matrices of these entries on $h$. We have $a_l d_l-b_l c_l=1$
for $l>0$ and $a_0=1+O(e)$. In the formulas for $A$ below,
$s$ may be any number with $|s|\le M_*$.

On $z_i=s$ put $r=z_jz_k$ and $d_0^*=a_0+b_0 s r$. Then
\[
 X_{t,i}=\frac{a_i s+b_i r}{d_0^*},\quad
 Y_{t,i}=\frac{c_i s+d_i r}{d_0^*},\quad
 X_{t,h}=\frac{(a+b_*sS)z_h}{d_0^*},\quad
 Y_{t,h}=\frac{(c+dsS)z_h}{d_0^*}.
\]
The last two equalities give $Y_{t,h}=A_h X_{t,h}$.
In the first two choose $A_{ii}$ so that the numerator of
$Y_{t,i}-A_{ii}X_{t,i}$ is proportional to $d_0^*$.
Equating the linear coefficients gives
$d_i-A_{ii}b_i=q_t s^2(c_i-A_{ii}a_i)$.
Thus on this level $Y_t$ is affine in $X_t$ with a block diagonal
slope $A=A(t,s)$, where
\begin{equation}\label{eq:arcDlevel}
 A_{ii}=\frac{d_i-q_t c_i s^2}{b_i-q_t a_i s^2},\qquad
 A_h=(c+d s S)(a+b_*sS)^{-1}.
\end{equation}
In fact $Y_{t,i}-A_{ii}X_{t,i}=(c_i-A_{ii}a_i)s/a_0$.
Here $b_i=-1+O(e)$, $q_t=O(e)$, and
$a+b_* sS=I_2+O(e)$, so both denominators are regular.
The second formula is unaffected by any change of pair $i$.
It gives a symmetric matrix by the slope transformation applied
to $sS$. Differentiating in $s$ and using the uniform bounds on
the denominators gives
\[
       A_{ii}=-1+O(e),\qquad A_h=sS+O(e),\qquad
       \partial_s A=\cB(e_i)+O(e).
\]
Indeed each expression is smooth in $s$ and the entries of
$N_l$, which differ by $O(e)$ from their values for $b=q=0$.

The main reason for keeping the affine relation is that its
time derivative has the following vanishing factor.
\begin{equation}\label{eq:arcDspecial}
                   \norm{\partial_t A}\le C |b|\,|\lambda_i^2-s^2|.
\end{equation}
We give the exact identities. By \eqref{eq:arcDflow},
\[
  a_l'=b b_l/\alpha_l,\quad b_l'=b a_l\alpha_l,\quad
  c_l'=b d_l/\alpha_l,\quad d_l'=b c_l\alpha_l,\quad
  q_t'=b(\alpha_0-q_t^2/\alpha_0).
\]
For the scalar fraction write $F=d_i-q_t c_i s^2$,
$G=b_i-q_t a_i s^2$. Then
\begin{align*}
 F'&=b c_i\alpha_i-q_t'c_i s^2-bq_t d_i s^2/\alpha_i,\\
 G'&=b a_i\alpha_i-q_t'a_i s^2-bq_t b_i s^2/\alpha_i .
\end{align*}
In $F'G-FG'$ the first two terms on each line contribute
$(c_iG-a_iF)(b\alpha_i-q_t's^2)$. The last terms contribute
$-(d_iG-b_iF)bq_t s^2/\alpha_i$. Here
$c_iG-a_iF=b_i c_i-a_i d_i$ and
$d_iG-b_iF=q_t s^2(b_i c_i-a_i d_i)$. Hence
\begin{align*}
 (b_i-q_t a_i s^2)^2\partial_t A_{ii}
 &= (a_i d_i-b_i c_i)
       \left(-b\alpha_i+q_t's^2+\frac{bq_t^2s^4}{\alpha_i}\right)\\
 &= b(s^2-\lambda_i^2)(\alpha_0+q_t^2s^2/\alpha_i).
\end{align*}
For the second equality use $\alpha_i=\lambda_i^2\alpha_0$.
For the block set $V=a+b_*sS$, $W=c+dsS$,
$L=\diag(\alpha_j,\alpha_k)$. Symmetry of $A_h=WV^{-1}$
gives $V^T A_h=W^T$. At fixed $s$ we have
\[
  V'=b(b_*L^{-1}+aLsS),\qquad W'=b(dL^{-1}+cLsS).
\]
Consequently
\begin{align}
 V^T(\partial_t A_h)V
 &=V^T W'-W^T V'\notag\\
 &=b\{(ad-cb_*)L^{-1}+s^2 S(b_*c-da)L S\}\notag\\
 &=b(L^{-1}-s^2 S L S)
   =b(\lambda_i^2-s^2)S L S .\label{eq:arc-block-derivative}
\end{align}
Here the terms linear in $s$ cancel because the diagonal factors
commute, and $L^{-1}=\lambda_i^2 S L S$ by \eqref{eq:arc-lambda}.
This proves \eqref{eq:arcDspecial} and gives the sign of the
block derivative even when $s$ is outside the actual box.

At $s=z_i$ differentiation of the affine relation in the two
free coordinates shows $(G_t-A)D_zX_t e_m=0$ for $m\ne i$.
Symmetry then gives
\begin{equation}\label{eq:arc-fixed-level}
                    G_t=A+R_0 n_i n_i^T,\qquad R_0=1+O(e).
\end{equation}
Indeed the $ii$ entries of $G_t$ and $A$ are $O(e)$ and
$-1+O(e)$ respectively, and $(n_i)_i=1+O(e)$.

On a moving face $i$ we have a second positive square,
\begin{equation}\label{eq:arcDplus}
 \mathcal K=A+R_1 n_i n_i^T,\qquad
 R_1=R_0\frac{2h_i}{2h_i+b P_i(\alpha_i^{-1}+O(e))}>0.
\end{equation}
For its proof, $\mathcal K-A$ vanishes on the same two columns.
The mixed derivative in \eqref{eq:arc-velocity} also satisfies
$\partial_{z_jz_k} Y_t=A\partial_{z_jz_k} X_t$, by twice
differentiating the affine identity at fixed $t,s$. Thus
\[
 \dot Y-A\dot X
  =-2h_i z_i(G_t-A)D_z X_t e_i
  =-2h_i z_i R_0 n_i.
\]
Use \eqref{eq:arc-speed} and $R_{ii}=1$ to divide by
$n_i^T\dot X=-z_iD_i$. The factors $-z_i$ cancel,
giving $R_1=2h_iR_0/D_i$ with $D_i>0$. When $h_i$ is very small
we cannot deduce its positivity simply by subtracting the
correction in \eqref{eq:arcDnegative} from $R_0$, using estimates
on the two terms separately. The exact formula retains the
positive numerator. In particular, on the second pulse
we have $R_1\ge c_*e^2$.
For $i\ne2$ this follows from $h_i\ge c_*>0$ and $|b|\le Ce$.
For $i=2$ the numerator is bounded below by $c_*e^3$ while the
denominator is at most $2e^3+Ce\le C'e$.

\begin{lemma}\label{lem-arc}
For all sufficiently small $e>0$, on either arc any two distinct
points have incomparable Hessians.
\end{lemma}
\begin{proof}
Suppose $\mathcal H_x\ge\mathcal H_y$ along a sequence $e\downarrow0$.
We have reduced to bounded $z^x,z^y$. Set $\Delta=z^x-z^y$,
which is nonzero by strict nesting and the parametrization.
At equal times call $x$ the earlier point. In choosing $i$ below,
the earlier point can otherwise be either $x$ or $y$.

\smallskip
\noindent\emph{Step 1. Which slopes can be compared.}
Choose a saturated index $i$ at the earlier point. On the second
arc choose $i=2$ if possible. We wish to compare the two levels
of $z_i$, using the shear $R=e_i e_i^T$ to apply
\eqref{eq:arcDlevel}. Changing the shear is permitted only after
checking regularity for the two slopes and on a joining path.

On the first arc the moving slopes are ordered in the coordinates
without a shear. In those coordinates each diagonal entry of $G_t$
is $O(e)$ by \eqref{eq:arcG}, and
$n_l=e_l+O(e)$. Moreover on the pulse
\[
 0\le-r_l\le
 \frac{|b|P_l(1+Ce)}{2h_l-Ce|b|P_l}\le\tfrac12+Ce
\]
by $h_l\ge|b|$ and $\alpha_l=1+O(e)$. Thus both $ii$ entries
of the moving slopes are at most $1/2+O(e)$. This also holds
off the pulse where $r_l=0$. Since this bound persists on the
straight segment, \eqref{eq:arc-order} and \eqref{eq:arc-shear}
give the order of the moving slopes in the desired coordinates.

On the second arc we start with the shear in coordinate $2$.
There $\mathcal K(x)\le G_{t_x}(z^x)$ by
\eqref{eq:arcDnegative}. Hence the assumed order implies
\begin{equation}\label{eq:arc-weaken}
               G_{t_x}(z^x)\ge\mathcal K(y).
\end{equation}
If $i=2$ we already have the desired coordinates. If $i\ne2$,
we postpone to Step 3 just the case in which
\[
      y\text{ is later},\quad t_y\in I,\quad |v_2^y|=1 .
\]
In every other case with $i\ne2$ the right hand side of
\eqref{eq:arc-weaken} differs from $G_{t_y}(z^y)$ by $O(e)$.
Indeed, if $y$ is earlier it cannot be on face $2$ by the
preference in choosing $i$. If $y$ is later it either lies
outside $I$ or is on a face $l\ne2$. Thus use \eqref{eq:arcrank}.
The $22$ entries of both sides of \eqref{eq:arc-weaken} are then
$O(e)$, since $(\cB+\cB e_2 e_2^T\cB)_{22}=0$.
The reverse shear has denominator $1+U_{22}>0$ throughout the
segment. After undoing it, the slopes are $\cB(z^x)+O(e)$ and
$\cB(z^y)+O(e)$ by \eqref{eq:arcG}--\eqref{eq:arcrank}.
In particular their $ii$ entries are $O(e)$ and we can perform
the shear in coordinate $i$ along the segment. Thus in this
case \eqref{eq:arc-weaken} holds in the desired coordinates too.

\smallskip
\noindent\emph{Step 2. The ordinary case.}
We work in the shear $R=e_i e_i^T$ just justified. Denote the
two ordered matrices by $Q_x\ge Q_y$. On the first arc these
are both moving slopes. On the second they are the fixed-time
slope at $x$ and moving slope at $y$. For $p'=x,y$ put
$A_{p'}=A(t_{p'},z_i^{p'})$ and abbreviate $n_i(p')$ similarly.
We write
\[
 Q_{p'}=A_{p'}+c_{p'} n_i(p')n_i(p')^T+E_{p'},\qquad c_{p'}>0.
\]
For clarity, the exact choices of the two terms are
\[
 \begin{array}{c|cc}
 Q_{p'} & c_{p'}& E_{p'}\\ \hline
 \text{fixed-time slope} & R_0 & 0\\
 \text{moving slope on face } i & R_1 & 0\\
 \text{moving slope on face } l\ne i,\ |v_i|<1
    & R_0 & -r_l n_l(p')n_l(p')^T .
 \end{array}
\]
The first two rows follow from \eqref{eq:arc-fixed-level} and
\eqref{eq:arcDplus}. For the third row use \eqref{eq:arc-fixed-level}
first and then \eqref{eq:arcDnegative}. Only the later point can
have a nonzero $E_{p'}$, since the earlier one lies on face $i$.

Let $V$ be the $3\times2$ matrix with columns
$D_zX_{t_x}(z^x)e_m$ for the two indices $m\ne i$. For any
symmetric $Q\ge0$ we have $V^T Q V\ge0$ by testing on vectors
$V\xi$. Also $V^T n_i(x)=0$. Hence
\begin{align*}
 0&\le V^T(Q_x-Q_y)V\\
  &=V^T(A_x-A_y+E_x-E_y)V
                  -c_y(V^T n_i(y))(V^T n_i(y))^T\\
  &\le V^T(A_x-A_y+E_x-E_y)V .
\end{align*}
We estimate this last matrix with errors relative to $|\Delta_i|$.

Let $s_{\rm early},s_{\rm late}$ be the $i$th levels in time
order. Throughout the intervening time interval,
\[
 |s_{\rm early}|=\lambda_i(t_{\rm early})
       \ge\lambda_i(t)\ge\lambda_i(t_{\rm late})\ge|s_{\rm late}|.
\]
In particular
$|\lambda_i(t)^2-s_{\rm early}^2|
  \le 2M_*\big||s_{\rm early}|-|s_{\rm late}|\big|
  \le 2M_*|\Delta_i|$.
To use this bound even if the points are extremely close,
decompose the difference into two integrals,
\begin{align*}
 A_{\rm late}-A_{\rm early}
 &=\int_{t_{\rm early}}^{t_{\rm late}}
                \partial_t A(t,s_{\rm early})\,dt\\
 &\quad+\int_{s_{\rm early}}^{s_{\rm late}}
                \partial_s A(t_{\rm late},s)\,ds .
\end{align*}
In the first integral we hold the earlier level fixed, allowing
it to extend past the later box. By \eqref{eq:arcDspecial} the
norm of this integral is at most $C|\Delta_i|\int_I |b|
\le Ce|\Delta_i|$. In the second integral use
$\partial_s A=\cB(e_i)+O(e)$. Thus the main term is precisely
$(s_{\rm late}-s_{\rm early})\cB(e_i)$. In the order $x$ minus
$y$ the result is
\[
 A_x-A_y=\Delta_i\cB(e_i)+O(e|\Delta_i|).
\]
The two rows of $V$ complementary to $i$ form $I_2+O(e)$ by
\eqref{eq:arcG}. The only nonzero block of $\cB(e_i)$ is $S$
on these rows and columns. It follows that
\[
         V^T(A_x-A_y)V=\Delta_i S+O(e|\Delta_i|).
\]

For the possible correction on another face $l$ we may suppose
the later time is in $I$, since otherwise the correction vanishes.
There $\lambda_i$ is bounded below, and
\[
 1-(v_i^{\rm late})^2
 \le \frac{2(\lambda_i(t_{\rm late})-|s_{\rm late}|)}
           {\lambda_i(t_{\rm late})}
 \le C|\Delta_i|.
\]
This factor occurs in $P_l$. In the present case either we are on
the first arc, or $l\ne2$ on the second whenever this correction
is retained. Thus $|r_l|\le C|\Delta_i|$ by \eqref{eq:arcrank}.
Since $l\ne i$, $n_l=e_l+O(e)$ by \eqref{eq:arc-normal}.
Order the two columns of $V$ with index $l$ first when needed.
Then $V^T n_l=(1,0)^T+O(e)$. Combining the estimates gives
\[
  0\le V^T(A_x-A_y+E_x-E_y)V
     =\begin{pmatrix}d&\Delta_i\\ \Delta_i&0\end{pmatrix}
        +O(e|\Delta_i|),\qquad |d|\le C|\Delta_i|.
\]
To see explicitly how the error in the mixed entry is controlled,
put $\delta=\Delta_i$. Before adding the correction the three
entries differ from $0,\delta,0$ by at most $\eta|\delta|$,
where $\eta=Ce\le1$. Write the correction as
$\nu(p,q)^T(p,q)$, with either sign allowed for $\nu$.
The preceding estimates give
$|\nu|\le K|\delta|$, $|p|\le2$, $|q|\le\eta$ for a fixed $K$,
enlarging $C$ if necessary. Take $\nu=p=q=0$ if there is no
correction. For the resulting entries $a,b,c$ in that order,
\[
 |a|\le(1+4K)|\delta|,\qquad
 |b-\delta|,\,|c|\le(1+2K)\eta|\delta|.
\]
Indeed the additional terms are $\nu p^2,\nu pq,\nu q^2$.
Thus the estimate remains valid without any lower bound on
$|\delta|$.
Its determinant is $-\Delta_i^2+O(e\Delta_i^2)$, since multiplying
the two diagonal entries costs at most $Ce\Delta_i^2$.
A nonnegative symmetric matrix has nonnegative determinant.
For small $e$ this forces $\Delta_i=0$.

It follows from strict decrease of $\lambda_i$ that the times
coincide. Both points are on the same face $i$ with the same
sign and $A_x=A_y$. Thus both $E$'s vanish. The two normals
are not proportional. Indeed by \eqref{eq:arc-normal},
\[
 \frac{n_i}{(n_i)_i}=e_i+\cB(z)e_i+O(e)
\]
in $C^1$ on a bounded box containing their common level segment.
The complementary entries of $\cB(z)e_i$ are $z_k,z_j$.
Since $\Delta_i=0$, the norm of the difference of these normalized
normals is at least $(1-Ce)|\Delta|>0$, by integrating the
derivative of the error along the segment. Take a vector orthogonal
to $n_i(x)$ but not to $n_i(y)$, for instance the projection of
$n_i(y)$ onto $n_i(x)^\perp$. On this vector $Q_x-Q_y$ is strictly
negative because $c_y>0$. This is a contradiction.
We record also the corresponding estimate directly on the
two columns used above. At equal times and levels, put
$d=V^Tn_i(y)$ and let $j,k$ index the columns of $V$.
Since $V^Tn_i(x)=0$, we can subtract $n_i(x)$ before multiplying.
The leading difference has entries $-\Delta_k,-\Delta_j$ on
these rows and zero in row $i$. The $C^1$ error integrated on
the segment is $O(e|\Delta|)$ and $V$ is bounded. Consequently
\[
 |d+(\Delta_k,\Delta_j)^T|\le Ce|\Delta|.
\]
In particular $d\ne0$, whereas the projected order gives
$0\ge c_ydd^T$. This argument uses only $c_y>0$ even when
$c_y$ tends to zero.

\smallskip
\noindent\emph{Step 3. The exceptional case.}
We are on the second arc, $x$ is earlier on face $i\ne2$, and
$y$ is on face $2$ in $I$. We keep the shear in coordinate $2$
and use \eqref{eq:arc-weaken}. Write $L$ for the length of
$[t_x,t_y]\cap I$. By saturation at $x$ and nesting,
\[
 |\Delta_i|\ge\lambda_i(t_x)-\lambda_i(t_y)
       =\int_{t_x}^{t_y} 2h_i\lambda_i\,dt\ge c_* L ,
\]
because $h_i,\lambda_i$ have positive lower bounds on $I$.
Now $s_y=z_2^y$ satisfies $|s_y|=\lambda_2(t_y)$. Since
$h_2=e^3$ on $I$ and $(\lambda_2^2)'=-4h_2\lambda_2^2$, we have
\[
 |\lambda_2(t)^2-s_y^2|\le Ce^3L \qquad(t\in[t_x,t_y]\cap I).
\]
Vary time at this \emph{later} level, using
$\int_{t_x}^{t_y}|b|\le CeL$ in \eqref{eq:arcDspecial}. Then
vary the level at the earlier time. With $A_x,A_y$ now referring
to index $2$ and $V$ formed at $x$ with indices $1,3$, we get
\[
 V^T(A_x-A_y)V=\Delta_2 S+O(e|\Delta_2|+e^4L^2).
\]
By \eqref{eq:arc-fixed-level} at $x$ and \eqref{eq:arcDplus}
at $y$ this matrix dominates $R_1 dd^T$, where
$d=V^Tn_2(y)$ and $R_1\ge c_*e^2$. In particular it is
nonnegative. Test it on a unit eigenvector of $\Delta_2 S$ for
the eigenvalue $-|\Delta_2|$. We find
\[
 (1-Ce)|\Delta_2|\le Ce^4L^2,\qquad
 \norm{V^T(A_x-A_y)V}\le C'e^4L^2 .
\]
On the other hand $d=V^T(n_2(y)-n_2(x))$. Varying $z$ in
\eqref{eq:arc-normal} uses the $C^1$ error, and varying $t$
costs at most $C\int_{t_x}^{t_y}|b|\le CeL$. The leading
difference $\cB(z^y-z^x)e_2$ has zero second component. Thus
\[
 d=-(\Delta_3,\Delta_1)^T+O(e|\Delta|+eL).
\]
For the multiplication here, write
$V=\binom{I_2+O(e)}{v^T}$ in the order $1,3,2$, with $|v|\le C$.
The leading difference in this order is
$(-\Delta_3,-\Delta_1,0)^T$, so the possibly large last row
multiplies only the error. To keep track of the small factors,
put $D=|\Delta|$ and choose $M$ with $L\le MD$.
The last estimate gives $D\le|d|+|\Delta_2|+Ce(1+M)D$.
In particular $3D/4\le |d|+|\Delta_2|$ for small $e$.
The two diagonal tests in the projected order give
\[
 R_1|d|^2\le \tr\big(V^T(A_x-A_y)V\big)
                \le Ce|\Delta_2|+Ce^4L^2.
\]
Thus the same factor $L^2$ occurs in the trace bound once we
use the preceding estimate of $|\Delta_2|$. No division by the
length of the pulse is needed.
We have $L\le C|\Delta|$ and $L\le1$, so
$|\Delta_2|\le C e^4|\Delta|$. The leading pair in $d$ has
norm at least $|\Delta|-|\Delta_2|$, giving $|d|\ge c_*|\Delta|$
for small $e$. Testing on $d/|d|$ yields
\[
 c_*e^2|\Delta|^2\le R_1|d|^2\le Ce^4L^2\le C'e^4|\Delta|^2.
\]
This is impossible for small $e$ since $\Delta\ne0$. The argument
also covers $L=0$.
\end{proof}

\subsection{A uniform choice of coordinates in Lemma~\ref{lem-arc}}

We give a variant of the reduction and of Step~1. It uses one
projection on each whole arc and permits a change of shear at
the two endpoints alone. We need it only for distinct times with
$b$ nonzero somewhere between them. Equal times are covered
by Steps~2 and~3, with $L=0$ in the exceptional case. If $b$ vanishes throughout the intervening
interval, use the unsheared coordinates based at the earlier time.
Then \eqref{eq:arc-raw} applies throughout, with $q=k_0(t_{\rm early})
=O(e)$. Both points are in the unit cube in the $z$ coordinates by
nesting. Thus the projection is regular throughout the intervening
arc and the two plane tests preceding Section~\ref{sec:arcD} apply
directly, with $T_0=1$.

Take $(t_*,a)=(1,1)$ on the first arc and $(3,2)$ on the second,
and start with the shear in coordinate $a$ on both arcs.
On the second arc the interval from $3$ to $3+\tau/2$ has $b=0$.
Thus taking the base at $3$ preserves the bounds used above,
by \eqref{eq:arc-rescale}. Before the base, the $aa$ entry
of the unsheared slope is $O(e^3)$, so the initial shear is
regular. From the base on we have $|z_l|\le1$ for every $l$,
and \eqref{eq:arc-speed} gives regularity. Hence
\eqref{eq:arc-order} applies on the whole arc.

Here is an explicit cutoff for the large coordinate. The later
time is at least $t_*$. If the earlier point has a coordinate
of absolute value greater than $10^4$, it precedes the base
and this coordinate is $z_a$. The other two coordinates have
absolute value at most $2$, by the rates on $A$ and $C$.
Put $u=q/(1-2qp)$ at the earlier point. In the order $a,j,k$,
the quadratic value of its slope on $(0,1,r)$ is, by
\eqref{eq:arc-raw} and \eqref{eq:arc-shear},
\[
  2z_a r+
  \left(u z_a^2+\frac{(1+up)^2}{1-u(z_jz_k)^2}\right)
  (z_k+r z_j)^2 .
\]
Since $q=O(e^3)$ and $|z_a|\le Ce^{-2}$, we have
$|u z_a|,|up|\le 1/512$ and $1-u(z_jz_k)^2\ge1/2$
for small $e$. The parenthesis is bounded in absolute value by
$|z_a|/512+8\le |z_a|/16$. For $r=\pm1$ the error is at most
$|z_a|$. At the later point the absolute values of the same
two tests are at most $200$. Indeed \eqref{eq:arcG} gives at
most $2+4+O(e)$ for the fixed graph. In
\eqref{eq:arcDnegative} we have $|r_l|\le 2$ for small $e$,
by $h_l\ge |b|$ on the first pulse, and on the second by
$h_l\ge c_*$ for $l\ne2$ and $\psi_2/\chi_2=1+O(e)$ for $l=2$.
The scalar product of $n_l$ with either test vector is at most
$2+O(e)$ in absolute value by \eqref{eq:arc-normal}.
The two differences therefore have opposite signs.

For the remaining points we may take $M_*=2\cdot10^4$.
We record a direct change of shear. For a slope $U$ in the
shear in coordinate $a$, write
\[
 P_a(U,\xi)=\xi+(U\xi)_a e_a,\qquad
 E_a(U,\xi)=\xi^TU\xi+(U\xi)_a^2 .
\]
These are the position before the shear and its scalar product
with the gradient, for a tangent vector of position $\xi$ after
the shear. If $P_a(U,\xi)=P_a(V,\eta)$, expansion gives
\[
 E_a(U,\xi)-E_a(V,\eta)
 =\xi^T(U-V)\xi+(1+V_{aa})\big((U\xi)_a-(V\eta)_a\big)^2 .
\]
Indeed $\eta-\xi=((U\xi)_a-(V\eta)_a)e_a$.
Suppose $U\ge V$ and the same two graphs have slopes $K,L$
in the shear in coordinate $i$. It suffices for $K\ge L$ that
\[
                 1+V_{aa}>0,\qquad 1+K_{ii}>0.
\]
Given $x$, solve $P_i(K,y)=P_i(L,x)$ by the second inequality.
The corresponding two tangent vectors have equal positions
before either shear. The identity in coordinate $a$ and the first
inequality give $E_i(K,y)\ge E_i(L,x)$. Applying the identity
in coordinate $i$ to $(L,x),(K,y)$ gives $x^T(L-K)x\le0$.

Choose $i$ as in Step~1. A fixed graph in a shear in coordinate
$l$ has $ll$ entry $O(e)$. A moving graph on the first arc has
$ll$ entry at least $-O(e)$ by \eqref{eq:arcDnegative}. The same
lower bound holds on the second arc off the pulse or on either
face indexed by $1,3$. All the corresponding projections are
regular by \eqref{eq:arc-speed}. Thus the direct change applies
to the two moving graphs whenever these bounds hold at both
points. In Step~2 either graph may then be the moving one,
since only the later one can have a correction on a different
face. When $i=a$ no change is needed.

It remains to consider $i\ne2$ on the second arc with the later
point on face $2$ and $b\ne0$ there. If its slope is the upper
one, increase it to the fixed slope by \eqref{eq:arcDnegative},
then change shear and use Step~2. If the earlier slope is the
upper one, increase that slope to the fixed slope and keep
the shear in coordinate $2$. For Step~3 one can now start the
time integration at $t'=\max(t_{\rm early},3+\tau/2)$, keeping
the earlier $z$ unchanged. The fixed graph at that $z$ is
unchanged by \eqref{eq:arcDflow}, even if $z$ lies outside the
box at $t'$. Moreover $|z_i^{\rm early}|\ge\lambda_i(t')$.
Thus $L=t_{\rm late}-t'$ and the bounds for the constant
rates hold throughout this integration. Finally the pair of
intervals $D_-,A_0$ is covered by shifting both points forward
using \eqref{eq:halfperiod}.

\subsection{A two by two comparison}\label{sec:block}
We next make a calculation for use in comparisons between different
arcs. At a fixed time consider the coordinates before the spatial
pair changes,
\[
                 \xi=\frac{z}{1+k_0p(z)},\qquad
                 \pi=\frac{w(z)}{1+k_0p(z)}.
\]
Here $z=v$ in the intrinsic coordinates at that time. We also
allow the rescaled $z$ when moving the base across a diagonal
interval as in \eqref{eq:arc-raw}. In this subsection the notation
$q$ is as in \eqref{eq:prenormal}, namely $q=k_0/(1-2k_0p(z))$.
The slope in question has the form
\[
 T_i=\cB(z)+qww^T+\mu_i N_i N_i^T,\qquad N_i=e_i+q z_i w.
\]
In this formula $N_i$ denotes the vector in \eqref{eq:prenormal}.
For the fixed-time slope $T$ take $\mu_i=0$. On a moving face $i$
use $z=v$ and $\mu_i=\beta\omega_i/(2h_i-\beta q\omega_i)$.

\begin{lemma}\label{lem-block}
Let $u=z_i$, $\zeta=(z_k,z_j)^T$ and $h=(j,k)$. Change only the
$i$th position, replacing $\xi_i$ by $\xi_i+l\pi_i$. The complementary
block of the new slope is
\begin{equation}\label{eq:block}
 uS+\frac{(1+\mu_i q u^2)(1+2qp)}{1+l(T_i)_{ii}}\,
                          (k_0u^2-l)\zeta\zeta^T .
\end{equation}
Here $p=p(z)$ and $1+l(T_i)_{ii}\ne0$ is assumed.
\end{lemma}
\begin{proof}
We have $w_h=u\zeta$, $uw_i=p$, $(N_i)_h=q u^2\zeta$ and
$(N_i)_i=1+qp$. Also $\cB_{hh}=uS$, $\cB_{hi}=\zeta$. Thus
writing $a=1+\mu_i q u^2$ we get
\[
 (T_i)_{hh}=uS+q u^2 a\,\zeta\zeta^T,\quad
 (T_i)_{hi}=(1+qp)a\,\zeta,\quad
 (T_i)_{ii}=q w_i^2+\mu_i(1+qp)^2 .
\]
By \eqref{eq:arc-shear} with $\theta=-l$, the change subtracts
$l(T_i)_{hi}(T_i)_{ih}/(1+l(T_i)_{ii})$ from the first block.
The coefficient of $\zeta\zeta^T$ in the result is
\[
 \frac{a}{1+l(T_i)_{ii}}
 \left[q u^2+l\{q u^2(T_i)_{ii}-(1+qp)^2a\}\right].
\]
The expression in braces is $q^2p^2-(1+qp)^2=-1-2qp$ since the
terms involving $\mu_i$ cancel. Finally $q=k_0(1+2qp)$ gives
\eqref{eq:block}.
\end{proof}

In the applications $1-2k_0p>0$ so $1+2qp=1/(1-2k_0p)>0$,
and the denominator in \eqref{eq:block} is positive.
For the fixed-time slope $a=1$. For a moving face $u^2=1$,
so $a=2h_i/(2h_i-\beta q\omega_i)>0$ as verified in
Section~\ref{sec:halfsheets}. Thus it suffices to determine
the sign of $k_0u^2-l$ in order to bound the block above or below
by $uS$. The usefulness of this calculation is that the remaining
changes in the two pairs $j,k$ act on this block alone. Indeed
setting $d(\xi_i+l\pi_i)=0$ holds the new $i$th position fixed,
so the two remaining gradient differentials equal this block
times the two remaining position differentials. Multiplying the
new $i$th position by a nonzero constant or changing its paired
gradient alone leaves that condition and this block unchanged.

\subsection{Comparison with the preceding interval}\label{sec:crossDB}

\begin{lemma}\label{lem-cross}
If the first point is on $D_-$ and the second on $B_0$ or $C_0$,
their Hessians are incomparable for all sufficiently small $e$.
\end{lemma}
\begin{proof}
We use the unsheared coordinates at time $1$, the end of $A_0$,
for both points. Write $K_D$ and $K_B$ for the two slopes in these
coordinates, with $B$ including $C_0$. For a symmetric matrix $T$
put $T[x]=x^TTx$. The difficulty is that the negative normal
correction on $D_-$ need not be bounded. We shall use a maximum
of quadratic forms in which this correction can be discarded for
an upper bound. For a lower bound on a plane, we first maximize
in the normal coordinate.

\smallskip
\noindent\emph{Step 1. Transfer to the end of $A_0$.}
For $-1\le t\le0$, write
\[
 R_j(t)=\mathcal G_j(0)^{-1}\mathcal G_j(t)
   =\begin{pmatrix}a_j&b_j\\ c_j&d_j\end{pmatrix},
 \qquad \theta_j=-b_j/a_j,\qquad g_j=c_j a_j .
\]
Here $c_j$ denotes a matrix entry only in this proof.
Put $b=-\beta\ge0$, $m(t)=\int_t^0 b$ and $F_j(t)=\int_0^t L_j$.
By \eqref{eq:periodtable} with axes $1,3$ exchanged, away from
the transitions the three $L_j$ differ from $f/2,f,-f/2$,
respectively, by $O(e^2)$. The integral of the absolute error on
the transitions is $O(\tau(1+|\log e|))$. Consequently
\[
 |F_j|\le2f,\qquad \left|\int_0^t H\right|\le2f,\qquad
 0\le\int_t^0(L_1+L_3)\le10e^2,\qquad m(-1)\ge e/4 .
\]
In the third inequality one can also use $L_1+L_3=2h_2$ and
$h_2=e^3$ off the transitions.

Each row $(x,y)$ of $R_j$ satisfies
$x'=L_jx+by$, $y'=bx-L_jy$ by \eqref{eq:cubeevol}.
Thus for $\tilde x=x\exp(-F_j)$, $\tilde y=y\exp(F_j)$ we have
\[
 \tilde x'=b\exp(-2F_j)\tilde y,\qquad
 \tilde y'=b\exp(2F_j)\tilde x .
\]
The exponential factors lie in $[1/16,16]$. The maximum $M$ of
the absolute values of the normalized entries over this interval
satisfies $M\le1+80eM$ since $R_j(0)=I_2$ and $b\le5e$.
Thus each normalized diagonal entry is $1+O(e)$, in particular
between $1/2$ and $2$. Integrating the two off-diagonal equations
backwards now shows
\[
 1/8\le a_j,d_j\le8,\quad -4000e\le b_j,c_j\le0,\quad
 m(t)/1024\le\theta_j\le1024m(t),\quad \theta_j\le32000e .
\]
For example, $-b_j\exp(F_j)$ lies between $m(t)/32$ and $32m(t)$.

Put $\kappa=k_0(t)$ and $R=\exp(2\int_0^t H)$. We have $|\kappa|=O(e)$ and
$k_0(-1)\ge-Ce^3$ by Section~\ref{sec:controls}.
Since $1/16\le R\le16$, \eqref{eq-ratio} gives
$(R\kappa)'=Rb(1-\kappa^2)\ge b/32$. Hence for every $j$
\[
 R(t)(\kappa+\theta_j)\ge-Ce^3+
        \frac{m(-1)-m(t)}{32}+\frac{m(t)}{16384}>0 .
\]
The strict inequality holds uniformly, including both endpoints.

For two distinct indices $j,k$ put
\[
 \Delta_{jk}=a_j a_k-b_j b_k,\qquad
 N_{jk}=c_j a_k-d_j b_k .
\]
The terms involving $b$ cancel upon differentiation, giving
\[
 \Delta_{jk}'=(L_j+L_k)(a_j a_k+b_j b_k)\ge0,\qquad
 N_{jk}'=(L_j+L_k)(c_j a_k+d_j b_k)\le0 ,
\]
since $L_j+L_k=2h_i$ for the third index $i$. At time zero the
two quantities are $1$ and $0$. Thus
\[
 0<\Delta_{jk}\le1,\qquad N_{jk}\ge0,\qquad
 a_j a_k\le 1+Ce^2 .
\]
Positivity follows also from
$\Delta_{jk}=a_j a_k(1-\theta_j\theta_k)$.
As $|c_3a_1+d_3b_1|\le1$ for small $e$, the integral estimate
for $L_1+L_3$ gives $N_{31}\le10e^2$. Since
$a_3d_3=1+b_3c_3\ge1$, we obtain the useful bound
\begin{equation}\label{eq:cross-thin}
 g_3+\theta_1\le (a_3/a_1)N_{31}\le640e^2 .
\end{equation}

To change the base from $0$ to $1$, multiply the two rows by
$D_j$ and $1/D_j$, respectively, where
\[
 D_j=\exp\left(-\int_0^1 L_j\right),\qquad
 D_1=\frac{\sqrt{a_e}}{eE_e},\qquad D_2=D_3=\frac{e}{\sqrt{a_e}} .
\]
Put $A_j=D_j a_j$. In the transfer formulas $D_j,A_j$ denote
scalar factors. Since $a_e,E_e\to\sqrt3$, for small $e$
\begin{equation}\label{eq:cross-scale}
 A_1=O(1/e),\qquad A_2,A_3=O(e),\qquad
 D_jD_k\le 2/3,\qquad A_jA_k\le 7/10\quad(j\ne k).
\end{equation}

\smallskip
\noindent\emph{Step 2. The slope on $D_-$.}
Take any saturated index $i$ and the intrinsic slope $T_i$ of
\eqref{eq:prenormal}, with $q=k_0(t)/(1-2k_0(t)p(v))$.
Since $\mu_i\le0$ and $q=O(e)$, we have
$T_i\le8 I_3$. For a tangent pair $(x,y)$ with $y=T_i x$ write
$X$ for its new position, omitting the common scalar from the
pair change. Put $\Theta=\diag(\theta_j)$ and $r_j=X_j/A_j$.
Then $x=r+\Theta y$. If $X=0$ we have
\[
 0\le y^T\Theta y=T_i[\Theta y]\le 8|\Theta y|^2
             \le \tfrac12 y^T\Theta y .
\]
It follows that $\Theta y=0$, hence $x=0$. This proves regularity
without any lower bound on $T_i$. Across $A_0$ regularity follows
directly from the diagonal transfer.

We claim that
\begin{equation}\label{eq:cross-max}
 K_D[X]=\sum_j g_j r_j^2+
 \max_{z\in\R^3}\left\{T_i[r+\Theta z]-z^T\Theta z\right\}.
\end{equation}
Indeed the new gradient has entries
$(c_j x_j+d_j y_j)/D_j$. Taking its inner product with $X$ and
using $a_jd_j-b_jc_j=1$ gives $\sum_j g_j r_j^2+r^Ty$.
This is the right hand side evaluated at $z=y$. The difference
between the expression at $z$ and at $y$ is
$T_i[\Theta(z-y)]-(z-y)^T\Theta(z-y)\le0$.

Suppose $X_i=0$ and write $u=v_i=\pm1$. For fixed $z_j,z_k$,
maximize first in $z_i$. If $\theta_i>0$ the quadratic coefficient
is $-\theta_i(1-\theta_i(T_i)_{ii})<0$. Completing the square gives
the complementary block in Lemma~\ref{lem-block} with $l=-\theta_i$.
If $\theta_i=0$ the same formula holds directly. This block is at
least $uS$ by $k_0+\theta_i>0$ and \eqref{eq:block}.
Replace it by $uS$ for a lower bound. The remaining maximum
corresponds to the two equations
\[
    x_j=r_j+\theta_j u x_k,\qquad
    x_k=r_k+\theta_k u x_j .
\]
They have a unique solution since $1-\theta_j\theta_k>0$.
Equivalently, transform the graph $(x_j,x_k,u x_k,u x_j)$
by the two remaining pair changes. Its position matrix has rows
$D_j(a_j,u b_j)$ and $D_k(u b_k,a_k)$. Its gradient matrix has
rows $(c_j,u d_j)/D_j$ and $(u d_k,c_k)/D_k$. Multiplication by
the inverse position matrix gives
\begin{equation}\label{eq:DBsandwich}
 (K_D)_{\{j,k\},\{j,k\}}\ \ge\
 \frac{1}{\Delta_{jk}}\begin{pmatrix}
     N_{jk}/D_j^2 & u/(D_jD_k)\\
     u/(D_jD_k)&N_{kj}/D_k^2
 \end{pmatrix}
 \ \ge\ \sigma S,\qquad
 \sigma=\frac{u}{D_jD_k\Delta_{jk}} .
\end{equation}
In particular $|\sigma|\ge3/2$.

\smallskip
\noindent\emph{Step 3. The later slope and the first exclusion.}
For a point on $B_0$ we have $0\le\beta\le h_l$ on every axis,
so $0\le\mu_l\le1$ for a saturated $l$ by \eqref{eq:prenormal}
and $|q|=O(e)$. Thus the intrinsic slope is
$\cB(V)+\mu_l e_l e_l^T+O(e)$ with $V=v^{\rm late}$.
For a point on $C_0$, first use the diagonal transfer back to
time $2$. By \eqref{eq:arc-rescale} and \eqref{eq:arc-raw}
the resulting slope is $\cB(V)+O(e)$ with
$V_j=\exp(-2\int_2^{t_y}h_j)v^{\rm late}_j$ and $|V_j|\le1$.
Indeed the coefficient in the rescaled formula uses $k_0(2)=O(e)$.
In both cases the remaining transfer to time $1$ is $I_2+O(e)$
in each pair, since the integral of the generator over $B_0$
in norm is $O(e)$. On bounded slopes the position matrix is then
$I_3+O(e)$ with inverse $I_3+O(e)$. This proves regularity and
\begin{equation}\label{eq:cross-late}
 \cB(V)[X]-Ce|X|^2\le K_B[X]\le
 \cB(V)[X]+Ce|X|^2+10X_l^2,\qquad |V_j|\le1 .
\end{equation}
On $C_0$ we can choose any $l$.

The projection is regular along a path joining the two points,
since it is regular at all intervening times on every face and
the cube surface is path connected. Therefore either physical
order would persist in this chart by \eqref{eq:arc-order}.
If $K_B\ge K_D$, interchange $j,k$ if needed so that $j\ne l$.
Set $X_i=0$, $X_j=1$, $X_k=u/100$. The lower bound in
\eqref{eq:DBsandwich} gives $K_D[X]\ge 3/100$, while
\eqref{eq:cross-late} gives $K_B[X]\le2/100+1/1000+O(e)$,
a contradiction.

\smallskip
\noindent\emph{Step 4. The reverse exclusion.}
Let $B=\cB(v)$, $w=w(v)$ for the earlier point and put
$P_j=(1+10^6e)\theta_j$. We claim that
\begin{equation}\label{eq:cross-major}
 K_D[X]\le \sum_j g_j r_j^2+B[r]+2|q|(w^Tr)^2+
                           \sum_j P_j(Br)_j^2 .
\end{equation}
Drop the nonpositive normal term in \eqref{eq:cross-max}.
For $d=\Theta z$, use $(w^T(r+d))^2\le2(w^Tr)^2+2(w^Td)^2$
and $B[d]+2|q|(w^Td)^2\le3|d|^2$. For each $j$, with
$\theta=\theta_j$ and $a=(Br)_j$, the terms still involving $z_j$
are bounded by
\[
 2\theta z_j a+3\theta^2 z_j^2-\theta z_j^2
     \le\frac{\theta a^2}{1-3\theta}\le P_j a^2 .
\]
Here $\theta\le32000e$ and $e$ is sufficiently small. This proves
\eqref{eq:cross-major}.

If $K_D\ge K_B$, the right side of \eqref{eq:cross-major} minus
the lower bound in \eqref{eq:cross-late}, with $X_j=A_j r_j$,
is a nonnegative quadratic form $M[r]$. Since
$g_j\le0$, $|g_j|+P_j=O(e)$, \eqref{eq:cross-scale} gives
\[
 M_{11}=O(1/e),\qquad M_{22},M_{33}=O(e),\qquad
 M_{23}=v_1+O(e).
\]
Hence $|M_{23}|^2\le M_{22}M_{33}$ gives $v_1=O(e)$.
Now $w_3=v_1v_2$ and $P_1-\theta_1=O(e^2)$, so
\eqref{eq:cross-thin} yields
\[
 0\le M_{33}=g_3+P_1v_2^2+O(e^3)
           \le -P_1(1-v_2^2)+O(e^2).
\]
In particular $|M_{13}|\le\sqrt{M_{11}M_{33}}=O(\sqrt e)$.
Since $M_{13}=v_2-A_1A_3V_2+O(e)$, we get $|v_2|\le4/5$,
and the preceding inequality then gives $P_1=O(e^2)$.
Likewise $0\le M_{22}=g_2+P_1v_3^2+O(e^3)\le Ce^2$.
It follows that $M_{12}=v_3-A_1A_2V_3+O(e)=O(\sqrt e)$, so
$|v_3|\le4/5$. Thus no coordinate of $v$ is saturated, a
contradiction.
\end{proof}

\section{Comparisons on different half periods}\label{sec:early}

The comparisons in Section~\ref{sec:arc} are local in the time
parameter. To see which other pairs need to be considered, group
the intervals into consecutive sets
\[
              \mathcal I_n=D_{n-1}\cup A_n\cup B_n\cup C_n,
                       \qquad n\in\mathbb Z.
\]
The grouping begins with $D_{n-1}$ because the bounds of
Lemma~\ref{lem:limitingsheets} are on exactly $\mathcal I_0$.
That lemma and \eqref{eq:halfperiod} suffice for groups far apart.
For neighboring groups it can happen that the \emph{limits} of
the two Hessians are ordered. We have to exclude order of the
Hessians themselves before taking the limit. We first treat the
two possible orders separately and then give the complete division
into cases in Section~\ref{sec:assembly}.

We continue to argue by contradiction along sequences $e\downarrow0$.
All matrices called slopes are derivatives of the new gradient
with respect to the new position. We record three conventions for
the calculations below.

\smallskip
\noindent\emph{Changes of pairs.}
At a given time the intrinsic coordinates are the pairs
$(\xi_i,\pi_i)$ of Section~\ref{sec:block}, before applying the
three spatial matrices $\mathcal G_i$. Fixing a base time means
applying the \emph{same} inverse spatial matrices at that base to
all the points under comparison. A common scalar on position and
gradient cancels in the slope. If the transfer for the column
$(m_i,n_i)^T$ from the earlier time to the later time is $U_i$,
the map from the earlier intrinsic pair to the coordinates at the
later base is $U_i^{-T}$, by \eqref{eq:arc-transfer}. In the reverse
direction the map is $U_i^T$. Thus for two successive symmetric
transfers $P_1,P_2$, with column transfer $P_2P_1$, the first map
applies $P_1^{-1}$ and then $P_2^{-1}$. The reverse map applies
$P_2$ and then $P_1$.

In the diagonal matrix notation $A,B,C,D$ from the order argument
of Section~\ref{sec:arc}, recall that the image of a slope $T$ is
\begin{equation}\label{eq:seven-transform}
                (C+DT)(A+BT)^{-1}.
\end{equation}
For diagonal $A$ with nonzero entries the regularity test is
invertibility of $I+A^{-1}BT$. In particular if
$\norm{A^{-1}B}=O(e)$ and $\norm T=o(1/e)$, the product
$A^{-1}BT$ tends to zero. For small $e$ the inverse of
$I+A^{-1}BT$ then has operator norm at most $2$, by the
geometric series. The same test applies to a whole segment
of slopes if it applies with these bounds at both ends.
A change of the form $(\xi,\pi)\mapsto (N^{-1}\xi,N\pi)$ with
$N$ positive diagonal acts on slopes by $T\mapsto NTN$.

\smallskip
\noindent\emph{Negligible errors.}
As in Section~\ref{sec:controls}, this means errors which are
$o(e^m)$ for every positive integer $m$. Here and below these may
be discarded when multiplying by matrices bounded by a fixed
power of $1/e$. For inversion, let $P$ be invertible,
$\norm{P^{-1}}\le C e^{-m}$ and $E_0$ negligible. Then
$\norm{P^{-1} E_0}\to0$, so $P+E_0=P(I+P^{-1}E_0)$ is invertible,
and
\[
 (P+E_0)^{-1}-P^{-1}=-(I+P^{-1}E_0)^{-1}P^{-1}E_0P^{-1}
\]
is negligible. This justifies using the constant transfers when
computing \eqref{eq:seven-transform} once we check the indicated
inverse bounds. On a transition this applies to the transfer, even
to a part of it, since the length is at most $\exp(-1/e^2)$ and
the generator is $O(1+|\log e|)$. The moving slope at an endpoint
of the comparison always uses the actual instantaneous coefficients.
When deriving a matrix inequality with an error of norm at most
$\eta$, we may enlarge an upper bound by $\eta I$ or decrease a
lower bound by $\eta I$. This follows from
$|v^T E_0 v|\le\eta|v|^2$. In particular we will only discard such
errors in estimates with a proved strict margin.

\smallskip
\noindent\emph{Order and regularity.}
In Lemma~\ref{lem-early} we apply \eqref{eq:arc-order} along a
path joining the two original Hessians. We may vary $v$ on the cube
boundary at a fixed time to join two paths. When comparing a
two-dimensional block with an upper or lower bound, we check
regularity on the straight segment to that bound.
In Lemma~\ref{lem-remote} we use a variational argument at the
two endpoints. In either proof the same change of pairs is
applied to both endpoints. A principal block of a
nonnegative matrix is nonnegative, since we may test it on vectors
whose remaining components vanish.

\subsection{Comparison across the half period}

\begin{lemma}\label{lem-early}
For all sufficiently small $e>0$, if $x$ lies in $D_-,A_0,B_0$
and $y$ in $D_0,A_1$, then $\mathcal H_x\ge\mathcal H_y$ is
impossible.
\end{lemma}
\begin{proof}
Suppose $\mathcal H_x\ge\mathcal H_y$ along a sequence $e\downarrow0$.
By passing to subsequences we may fix the intervals containing $x,y$
and the faces containing their parameters. Recall that on an edge
we may use either incident face.

\smallskip
\noindent\emph{Step 1. A restriction on the earlier point.}
Suppose first $x$ lies in $D_-$ or $A_0$. The corresponding
matrices are bounded by Lemma~\ref{lem:limitingsheets} and
\eqref{eq:halfperiod}. Extract a subsequence with
$\mathcal H_x\to X$, $\mathcal H_y\to Y$. For every vector $v$,
$v^T(X-Y)v$ is a limit of nonnegative numbers. Thus $X\ge Y$.
The point $y$ shifted back one half period is in $D_-$ or $A_0$.
The first row of its limiting matrix is zero by \eqref{eq:AA}.
The interchange of axes $1,3$ and the additive diagonal in
\eqref{eq:halfperiod} give
\[
        Y_{33}=Y_{23}=0,\qquad
        Y_{22}\ge \tfrac12-U_*=-\tfrac16.
\]
In particular $X_{33}\ge0$. By \eqref{eq:AA} and nonnegativity
of the determinant of $(X-Y)_{[23]}$,
\[
 (X_{22}+U_*)X_{33}\le X_{23}^2
 \le (X_{22}-Y_{22})X_{33}
 \le (X_{22}+U_*-1/2)X_{33}.
\]
Subtracting the two extremes gives $X_{33}\le0$. Hence
$X_{33}=X_{23}=0$.

We recover information on the point from these two zero entries.
Use the notation of \eqref{eq:Qs} at $x$ and write $z_A$ for the
scalar called $z$ there, to distinguish it from the vector $z$
used below. We have
\[
 \begin{aligned}
 (\mathcal H_x)_{22}+U_*
    &=\frac{P^{-r}}{g}\frac{1-\mathfrak c}{r\mathfrak d}+o(1),\\
 (\mathcal H_x)_{23}^2
    &=\frac{P^{1-r}}{g}\frac{\mathfrak t^2}{\mathfrak d^2}+o(1),
 &(\mathcal H_x)_{33}&=1-P+P Q_{33}+o(1).
 \end{aligned}
\]
Here $1\le P\le2$, $0\le\mathfrak c\le3/4$ in the leading
polynomial for small $e$, and $\mathfrak d$ is bounded away from zero. The
first left hand side tends to $X_{22}+U_*\ge1/2$, so
$\mathfrak d$ is bounded above as well. The second identity gives
$\mathfrak t\to0$. Since
\[
 \mathfrak d=(1+r\mathfrak b)(1-\mathfrak c)+r\mathfrak t^2,
 \qquad \mathfrak b\ge0,
\]
it follows that
$Q_{33}=1-(1+r\mathfrak b)/\mathfrak d+o(1)
       =-\mathfrak c/(1-\mathfrak c)+o(1)$.
Consequently $(P-1)+P\mathfrak c/(1-\mathfrak c)\to0$.
Both terms are nonnegative, so $P\to1$ and $\mathfrak c\to0$.

On $A_0$ we have $\gamma=\tfrac12 E^{-2t_x}\ge1/(2E^2)$,
and on $D_-$ we have $\gamma=1-P/2\to1/2$. Use
$\mathfrak c\ge\gamma(v_2^x)^2$ and
$\mathfrak t=z_A v_1^x-\gamma v_2^xv_3^x$ in the leading
polynomial. We have proved
\[
                v_2^x\longrightarrow0,\qquad
                z_A v_1^x\longrightarrow0 .
\]
On $D_-$, $z_A=1/e$. Both $v_1^x$ and $v_2^x$ would then have
absolute value strictly less than one, hence $|v_3^x|=1$. On this
face $\ell_2=0$, $\mathfrak b=\gamma(v_3^x)^2\to1/2$ and
$\mathfrak d\to 2$. Thus $Q_{22}\to 1/(2r)-1/r=-1/4$ and
$X_{22}=-1/(4g)=-1/3$, contrary to $X_{22}\ge Y_{22}\ge-1/6$.
This excludes $D_-$.

\smallskip
\noindent\emph{Step 2. Bringing the earlier point to $B_0$.}
For $x$ on $A_0$ or $B_0$ put $t_*=\max(t_x,1)$, and define
\[
           z_j=v_j^x\exp\left(2\int_{t_x}^{t_*}h_j\right).
\]
If $x$ is in $B_0$, $z=v^x$ and the moving slope in the intrinsic
coordinates at $t_*$ is $T_l$ of \eqref{eq:prenormal} for the
saturated index $l$. If $x$ is in $A_0$, the intervening change is
diagonal. Its slope in the coordinates at time $1$ is the fixed-time
slope
\[
    \cB(z)+\frac{k_0(1)}{1-2k_0(1)p(z)}w(z)w(z)^T .
\]
Indeed, as in \eqref{eq:arc-rescale}, writing $r_j=\exp(2\int_{t_x}^{1}h_j)$ and
$r_*=\prod_j r_j$, we have $k_0(t_x)=r_* k_0(1)$ by
\eqref{eq-ratio}. The inverse position factors are
$r_j/\sqrt{r_*}$ and the inverse gradient factors
$\sqrt{r_*}/r_j$. After multiplication by the common factor
$\sqrt{r_*}$, the numerators of the two coordinates become
$z_j$ and $r_*w_j(v^x)/r_j=w_j(z)$ and their denominator is
$1+k_0(1)p(z)$. We can use all three derivatives in $v$ because
$\beta=0$ on $A_0$.

In both cases
\begin{equation}\label{eq:earlybounds}
      |z_1|=o(e^{-1}),\qquad |z_2|+|z_3|=O(1).
\end{equation}
For $A_0$ the second and third factors are at most $E_e$, and
\[
 z_1=\frac{a_e}{e^2}\exp(-2h_1t_x)v_1^x
    =\frac{a_e}{e}\,z_A v_1^x=o(e^{-1})
\]
by Step 1. For $B_0$ the bounds follow from $|v_j^x|\le1$.

\smallskip
\noindent\emph{Step 3. A common base and the order in its coordinates.}
Let $I$ be the support of the negative pulse in $D_0$. Its left
endpoint is $t_b=3+\tau/2$, by the choice of the interpolation.
Use the coordinates of Section~\ref{sec:arc} with
base $t_b$, including the final shear which subtracts the gradient
coordinate from the position in pair $2$. Set
\[
 M=\sqrt{c_e}/e,\qquad M_1=M_3=M,\qquad M_2=E/M .
\]
Before this shear the pair changes from the intrinsic coordinates
at $t_*$ are, up to negligible errors,
\begin{equation}\label{eq:seven-early-pairs}
 \begin{pmatrix}d'/M_j&s/M_j\\M_js&M_ja'\end{pmatrix},
 \qquad
 \begin{pmatrix}a'&-s\\-s&d'\end{pmatrix}
 =\exp\left(\rho\begin{pmatrix}1&-1\\-1&-1\end{pmatrix}\right),
 \qquad \rho=\int_{t_*}^{t_b}\beta .
\end{equation}
In fact we first apply the inverse transpose of the remaining
transfer on $B_0$, then the inverse diagonal transfer on $C_0$,
then a diagonal factor differing negligibly from the identity up
to $t_b$. On the constant part of $B_0$ the generator is the
displayed matrix times $\beta$. The interpolation errors in this
description are negligible. Since the displayed generator without
$\rho$ has square $2I$, the exponential has entries
\[
 s=\sinh(\sqrt2\rho)/\sqrt2,\qquad
 a'=\cosh(\sqrt2\rho)+s,\qquad d'=\cosh(\sqrt2\rho)-s .
\]
In particular $0\le s=O(e)$, $a'-d'=2s$, $a'd'-s^2=1$ and
$a',d'=1+O(e)$.

We check that the projection is regular along a path from $x$ to
$y$ for this one change of coordinates.

\smallskip
\noindent (a) We check regularity for every face point from time
$2$ to time $5$. First let $2\le t\le t_b$. Use $z_i=\lambda_i v_i$
with base $t_b$ as in \eqref{eq:arc-lambda}, and put $q=k_0(t_b)$.
Since $\beta=0$ throughout this interval, \eqref{eq-ratio} gives
\[
 q\lambda_1\lambda_2\lambda_3=k_0(t),\qquad
 |q p(z)|=|k_0(t)p(v)|\le Ce .
\]
Thus the unsheared position is regular. Indeed its derivative in
$z$ is the derivative of $z/(1+q p(z))$, with determinant
$(1-2q p(z))/(1+q p(z))^4$. By \eqref{eq:arc-raw} the unsheared
slope is
\[
 \cB(z)+u w(z)w(z)^T,\qquad u=\frac{q}{1-2q p(z)} .
\]
Here the potentially large coordinate $z_2$ does not occur in
$w_2=z_1z_3$. Both $\lambda_1$ and $\lambda_3$ are bounded on
$C_0$ by the rates there, and their extra factors up to $t_b$
are $1+o(1)$. Hence the shear in pair $2$ multiplies the position
determinant by $1-u(z_1z_3)^2=1+O(e^3)>0$. The same calculation
applies to the moving slope since the coupling is zero.

From $t_b$ on, all three half lengths are at most one. This is the
second arc of Section~\ref{sec:arc} with the shear in pair $2$,
and \eqref{eq:arc-speed} gives regularity. For the later point we
will also use that all three half lengths are at most $9/8$ on
$[3,t_b]$ for small $e$, since $\int_3^{t_b}H=o(1)$. In particular
the bounded-coordinate estimates apply at $y$ on either side of
$t_b$. At a point with $\beta\ne0$ on $D_0$, the interpolation
rules give $h_2=e^3$ on the entire interval from $t_b$ up to that
point, including the endpoint $t_b$.

\smallskip
\noindent (b) At any time in $B_0$ take that time in place of $t_*$
in \eqref{eq:seven-early-pairs}. Multiply the final position in
pair $j$ by $M_j$ and divide its gradient by $M_j$. These two
factors cancel in the quadratic form. In these coordinates the
matrices, including the shear, are
\[
 \begin{pmatrix}
 d'-\theta_j s & s-\theta_j a'\\
 s & a'
 \end{pmatrix},
 \qquad \theta_1=\theta_3=0,\quad \theta_2=M_2^2,
\]
up to negligible errors. Each first row has entries $1+O(e),O(e)$.
For each saturated index $l$ the intrinsic slope $T_l$ is bounded
by \eqref{eq:prenormal}. Here $q=k_0(t)/(1-2k_0(t)p(v))$.
Indeed $h_l\ge\beta\ge0$, $q=O(e)$ and
the three cube variables have absolute value at most one. Thus
the position projection, restricted to this graph, has matrix
$I+O(e)$ and is regular.

\smallskip
\noindent (c) On $A_0$ follow the fixed direction $v^x$ up to
time $1$. The three absolute values in Step 2 can only decrease
as the starting time increases. Uniformly along this path we have
$|p(z)|=o(1/e)$ and $|w(z)|=o(1/e)$. Since $k_0(1)=O(e^3)$, the
denominator in Step 2 tends to one, and the slope brought to time
$1$ has norm $o(1/e)$. The position projection in (b) with this
slope is $I+o(1)$, hence regular as well.

Follow $v^x$ all the way to time $t_y$ and then move on the cube
boundary at that time from $v^x$ to $v^y$. The latter path exists
since the boundary is path connected. Part (a) applies on the
entire last slice. The Hessian varies continuously, so
\eqref{eq:arc-order} gives $K_x\ge K_y$ for the two moving slopes
in the coordinates at $t_b$, with the shear and without the extra
factors in (b).

\smallskip
\noindent\emph{Step 4. Excluding face $2$ on $B_0$.}
In fact this face is excluded in the original coordinates.
Suppose $x$ is on $B_0$ and $|v_2^x|=1$. In the notation of
\eqref{eq:BCden} we have $Y^2=1$ and $\lambda=0$. This also holds
at an edge since $\omega_1=0$ there. Thus $D_*$ is bounded above
and below by positive constants, and the same holds for
$\mathcal D$. By \eqref{eq:BCvector},
\[
 (\mathcal H_x)_{33}=-\frac{1}{a\mathcal D}+o(1)\le -c_*
\]
for a fixed $c_*>0$. For $y$, shifting back by one half period
and applying \eqref{eq:AA} and \eqref{eq:halfperiod} gives
$(\mathcal H_y)_{33}=o(1)$. This contradicts the assumed order.

\smallskip
\noindent\emph{Step 5. An upper bound on a complementary block.}
Take a saturated index $i\in\{1,3\}$ at $x$. There is one by
Step 1 on $A_0$ and by Step 4 on $B_0$. Put $u=|z_i|\ge1$ and
let $k$ be the other index in $\{1,3\}$. Write
$S=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
In this step use the displayed matrices in
\eqref{eq:seven-early-pairs} without their negligible errors,
retaining the actual slope at $t_*$. We estimate the resulting
error in Step 6.

Change pair $i$ first, with position ratio $l=s/d'$. On $B_0$
use the moving slope on face $i$, and on $A_0$ the fixed-time
slope of Step 2. In both cases
\begin{equation}\label{eq:seven-lsign}
                k_0(t_*)u^2-l=-de+o(e)<0 .
\end{equation}
Indeed, on $B_0$ at elapsed time $\sigma$ we have $u=1$,
$k_0(t_*)=-de\sigma+o(e)$, and $\rho=de(1-\sigma)+o(e)$ by
Section~\ref{sec:controls}, uniformly on both transitions as well.
Use $s=\rho+O(e^3)$ and $d'=1+O(e)$. On $A_0$ we have $t_*=1$,
$k_0(1)u^2=o(e)$ by \eqref{eq:earlybounds}, and $\rho=de+o(e)$.

Write $p=p(z)$ and $q=k_0(t_*)/(1-2k_0(t_*)p)$ as in
Lemma~\ref{lem-block}.
In \eqref{eq:block} the denominator $1+l(T_i)_{ii}$ tends to one
since $\norm{T_i}=o(1/e)$. Also $1+2qp=(1-2k_0p)^{-1}>0$, and
$1+\mu_i q z_i^2$ is one on $A_0$ and $1+O(e)$ on $B_0$. Thus
the complementary block in the order $(2,k)$ is
\[
 Z=Z_0+\alpha\zeta\zeta^T,\qquad
 Z_0=z_i S,\quad \zeta=(z_k,z_2)^T,\qquad \alpha\le0.
\]
Both $Z$ and $Z_0$ have norm $o(1/e)$. Indeed the change in
the block of $T_i$ is
$-l(T_i)_{[2k],i}(T_i)_{[2k],i}^T/(1+l(T_i)_{ii})$, of norm
$O(e)o(1/e)^2=o(1/e)$.

Keep the new position in pair $i$ equal to zero. Before applying
the diagonal factors, the remaining change sends a block $L$ to
\[
 R(L)=(sI+a'L)P(L)^{-1},\qquad P(L)=d'I+sL .
\]
Both $P(Z)$ and $P(Z_0)$ tend to the identity, so their
determinants are positive. In particular $R(Z)\le R(Z_0)$.
To see this directly, put $v=P(Z_0)^{-1}\zeta$. Using $a'd'-s^2=1$
and subtracting gives
\[
 \begin{aligned}
 R(Z)-R(Z_0)&=P(Z_0)^{-1}(Z-Z_0)P(Z)^{-1}\\
 &=\alpha\frac{\det P(Z_0)}{\det P(Z)}vv^T .
 \end{aligned}
\]
Indeed $P(Z)v=(1+s\alpha\zeta^Tv)\zeta$, and the scalar in
parentheses is $\det P(Z)/\det P(Z_0)$ by the determinant formula
for a rank one change.

Write $N=\diag(M_2,M)$, $W=NR(Z)N$ and
$\Delta=d'^2-s^2u^2$. Since $Z_0^2=u^2I$ and $M_2 M=E$,
\[
 W\le NR(Z_0)N
 =\frac{1}{\Delta}
 \begin{pmatrix}
 M_2^2s(d'-a'u^2)& E z_i\\
 E z_i&M^2s(d'-a'u^2)
 \end{pmatrix}.
\]
Here $0<\Delta\le a'd'-s^2=1$ and both diagonal entries are
nonpositive, since $a'\ge d'>0$, $s\ge0$ and $u\ge1$.
Put $T=Ez_i/\Delta$. Then $|T|\ge E$.

\smallskip
\noindent\emph{Step 6. Testing the two matrices on the same vector.}
Choose $p_i=0$ and $(p_2,p_k)=(-T,1)$. In the calculation of
Step 5 take the position before the final shear to be $(b,1)$
on the complementary plane, with $b$ chosen so that the second
gradient component is $b+T$. This amounts to
$(1-W_{11})b=W_{12}-T$, which has a unique solution since
$W_{11}\le0$. The position after the shear is then $p$. The
quadratic form before the shear is at most $2Tb$ by Step 5.
The shear subtracts $(b+T)^2$, so the value is at most
$-T^2-b^2$.

We check the error at this same final position, allowing both
$T$ and $b$ to be unbounded. Let $\xi$ denote the input position
at $t_*$ in the calculation just made. Before the shear the
normalized position map in Step 3(b) is $I+o(1)$, with bounded
inverse. Its output is $(0,M_2 b,M)$ in the order $(i,2,k)$,
so $|\xi|\le Ce^{-1}(1+|b|)$. After the shear let $P_0,G_0$ be
the normalized position and gradient maps of that calculation
and $P_1,G_1$ the corresponding exact maps. The position maps
and their inverses are bounded by Step 3. Both gradient maps
have norm $O(1/e)$ by the bound on the slope at $t_*$. Taking
the errors in the normalized pair matrices at most $e^{10}$,
we have
\[
 \norm{P_1-P_0}+\norm{G_1-G_0}\le Ce^9.
\]
For the exact input $\xi'=P_1^{-1}P_0\xi$ this gives
$|\xi'-\xi|\le Ce^9|\xi|$, hence
$|G_1\xi'-G_0\xi|\le Ce^8|\xi|$. Pairing with the common normalized
position $P_0\xi$ gives an error at most
$Ce^8|\xi|^2\le Ce^6(1+b^2)$. In particular, for small $e$,
\begin{equation}\label{eq:earlytest}
 p^T K_xp\le -T^2-b^2+e^3(1+b^2)\le -T^2+e^3 .
\end{equation}
Let $Z'$ be the $i$th component at $y$ in the rescaled variable
of \eqref{eq:arcDflow} based at $t_b$. Then $|Z'|\le1+o(1)$,
including the initial part of $D_0$ before $t_b$. By Step 5,
$|T|\ge E-o(1)$ since $|z_i|\ge1$. As $E>1$, for some $c_*>0$
independent of $e$,
\[
            |T-Z'|\ge c_*(1+|T|).
\]
Indeed $(v-|Z'|)/(1+v)$ increases for $v\ge0$, so at
$v=|T|$ its lower limit is at least $(E-1)/(E+1)$.
For instance, for all sufficiently small $e$ we have
$|T|\ge 3/2$ and $|Z'|\le 9/8$ since $E=\sqrt3$.
Then $|T|-9/8\ge(1+|T|)/8$. If the scalar $Z'-T$ is
perturbed by at most $(1+|T|)/16$, the square of the result
is still at least $(1+T^2)/256$. This applies even to a
sequence on which $|T|$ is unbounded.

If $y$ is on face $1$ or $3$, or outside $I$, the correction
in \eqref{eq:arcDnegative} is $O(e)$, by \eqref{eq:arcrank}.
In \eqref{eq:arcG} the restriction of $\cB$ to $(2,k)$ is $Z'S$
and the restriction of $\cB e_2$ is $(0,Z')^T$. Hence
\[
 (K_y)_{[2k]}=\begin{pmatrix}0&Z'\\Z'&(Z')^2\end{pmatrix}+O(e),
 \qquad
 p^TK_y p=-T^2+(T-Z')^2+O(e)(1+T^2).
\]
The latter is at least $-T^2+(c_*^2-Ce)(1+T^2)$ and so is strictly
larger than \eqref{eq:earlytest} for small $e$.

It remains to consider face $2$ in $I$. Here the correction need
not be small. Use instead \eqref{eq:arcDplus},
$K_y=A+R_1n_2n_2^T$ with $R_1\ge c_*e^2$. At the fixed level
$s_y=z_2^y=\pm\lambda_2(t_y)$ and initial time $t_b$,
\eqref{eq:arcDlevel} gives
\[
    A_{22}=-\frac1{1+k_0(t_b)s_y^2}=-1+O(e^3),\quad
    A_{2k}=0,\quad A_{kk}=0 .
\]
In fact at $t_b$ the pair matrix in \eqref{eq:arcDflow} has
entries $a_2=d_2=1$, $b_2=-1$, $c_2=0$ in the notation of
\eqref{eq:arcDlevel}, the complementary block of $A$ is
$s_y S$ and $k_0(t_b)=O(e^3)$. Since $h_2=e^3$ on $I$,
$\lambda_2(t)=1+O(e^3)$ there. Therefore
$|\lambda_2(t)^2-s_y^2|\le Ce^3$ throughout $[t_b,t_y]$ and
\eqref{eq:arcDspecial} bounds the change of $A$ at this level
by $Ce^3\int_I|\beta|=O(e^4)$. In particular
$A_{[2k]}=\diag(-1,0)+O(e^3)$ at $y$.
The formula $n_2=e_2+\cB e_2+O(e)$ gives
$p\cdot n_2=Z'-T+O(e)(1+|T|)$, of absolute value at least
$c_*(1+|T|)$ after decreasing $c_*$. It follows that
\[
          p^T K_y p\ge -T^2+(c_* e^2-Ce^3)(1+T^2)
\]
with a new positive $c_*$. Since $e^3=o(e^2)$, this also
contradicts $K_x\ge K_y$ and \eqref{eq:earlytest}.
\end{proof}

\subsection{The opposite comparison and the remaining pairs}\label{sec:remote}

\begin{lemma}\label{lem-remote}
For all sufficiently small $e>0$, the inequality
$\mathcal H_y\ge\mathcal H_x$ is impossible in each of the
following cases.
\[
\begin{array}{c|cc}
 &x&y\\ \hline
 \mathrm{I}&D_-,A_0,B_0&D_0,A_1\\
 \mathrm{II}&\text{terminal part of }B_0,\ C_0&B_1,C_1,D_1,A_2
\end{array}
\]
\end{lemma}

\begin{proof}
Suppose otherwise along a sequence $e\downarrow0$ in one of these
cases. We will again change coordinates, this time to the base at
the start of $B_j$, with no final shear. Use $j=0$ in case I
and $j=1$ in case II. In both cases the later point lies in
$B_j,C_j,D_j,A_{j+1}$.

We simplify the two slopes before changing coordinates. Write
$\mathcal H^0$ for the fixed-time slope of
Section~\ref{sec:halfsheets}. Put
\[
 \widetilde{\mathcal H}_y=
 \begin{cases}
   \mathcal H_y,& y\text{ on }B_j,C_j,\\
   \mathcal H_y^0,& y\text{ on }D_j,A_{j+1},
 \end{cases}
 \qquad
 \widetilde{\mathcal H}_x=
 \begin{cases}
   \mathcal H_x,& x\text{ on }D_-,A_0,\\
   \mathcal H_x^0,& x\text{ on }B_0,C_0 .
 \end{cases}
\]
The sign rule following \eqref{eq:postnormal} gives
$\widetilde{\mathcal H}_y\ge\mathcal H_y\ge\mathcal H_x
 \ge\widetilde{\mathcal H}_x$. The two choices agree at the
common endpoints. We retain the original order for use in Step 5.

\smallskip
\noindent\emph{A variational comparison at the two endpoints.}
Denote the slopes corresponding to $\widetilde{\mathcal H}_x$ and
$\widetilde{\mathcal H}_y$ at the chosen base by $X$ and $Y$.
In this comparison only, let $M,N,C_*$ be the diagonal matrices
of $m_i,n_i,c_i$ at that base. At time $1$ we have $m_i>0$,
$k_1>0$, $k_2=-re/a_e$ and $k_3=e/a_e$. At time $5$ the outer
indices are exchanged. Thus $\det N<0$ in both cases. Put
\[
        A=N^{-1}M+X,\qquad B=N^{-1}M+Y .
\]
We will check that the two graphs exist and
\[
          \det(M+NX)>0,\qquad \det(M+NY)>0 .
\]
Here is how we check these signs. At its own time a slope
$S=T$ or $T_i$ of \eqref{eq:prenormal} has positive position
determinant on passing to physical coordinates. This follows from
\eqref{eq:detfactor} and positivity of the $m_i$ and of both
projection determinants. Thus it suffices that the position
determinant on passing from its own time to the chosen base be
positive, since the determinants multiply under composition.
We omit common positive scalars on position and gradient.

It follows that $\det A,\det B<0$. Moreover $B$ has a positive
direction. On the third coordinate axis for $j=0$, or the first
for $j=1$, its diagonal entry is $a_e/e+O(1)$ by the bounds on
$Y$ in Steps 1--3 below. Thus $B$ has exactly one negative
eigenvalue. Choose a linear form $\ell$ such that $B$ is
nonnegative on $\ker\ell$, and choose $r_0$ with $A[r_0]<0$,
where $A[u]=u^TAu$ and similarly for $B$.

For $Au=Bv=w$ the two physical positions coincide at $\xi=Nw$.
The first physical gradient is $C_*\xi+M^{-1}Xu$. Its pairing
with $\xi$ equals
\[
      w^T(NC_*N+NM^{-1})w-w^Tu .
\]
For the second gradient the last term is $-w^Tv$. The order
of the two physical slopes therefore gives $B[v]\le A[u]$.
In particular $s_0=B^{-1}Ar_0$ satisfies $B[s_0]<0$, so
$\ell(s_0)\ne0$. For any $z$ take
\[
 t=\frac{\ell(z-B^{-1}Az)}{\ell(s_0)},\qquad
 u=z+tr_0,\qquad v=B^{-1}Az+ts_0 .
\]
Then $Au=Bv=w$ and $A[u-z]\le0\le B[v-z]$. Expanding about $z$
gives
\[
 2w^Tz-B[z]+B[v-z]\le 2w^Tz-A[z]+A[u-z].
\]
Hence $A[z]\le B[z]$ and $Y\ge X$. We apply this argument once
the two position determinants have been checked.

\smallskip
\noindent\emph{Step 1. The later point on $B_j,C_j$.}
We need the following estimates in the two possible ranges of $y$.
For $y$ on $B_j,C_j$,
\begin{equation}\label{eq:laterB}
       Y=\cB(Z)+R e_l e_l^T+O(e),\qquad |Z_i|\le1,\quad 0\le R\le C
\end{equation}
for some index $l$ and some $Z\in\R^3$. For $y$ on $D_j,A_{j+1}$,
\begin{equation}\label{eq:laterD}
 Y_{[13]}=O(e),\quad Y_{ii}\le-5de/21+o(e)\ (i=1,3),\quad
 eY_{22}\le6c/(7E^2)+o(1).
\end{equation}
In particular the bound on the second diagonal entry in
\eqref{eq:laterD} permits growth of order $1/e$.

In Steps 1 and 2 use the index order for $j=0$, interchanging the
outer axes if $j=1$. Write $[a,a+1]$ for the full interval
$B_j$ or $D_j$ containing the pulse, including the interpolation
regions. For a point at time $t$ on the following diagonal interval,
$C_j$ or $A_{j+1}$, first return to time $a+1$.
The pair factors are $r_i,1/r_i$ with $r_i=\exp(\int_{a+1}^t L_i)$. The position determinant is positive. By
\eqref{eq:perioddiag} and \eqref{eq:prenormal} the resulting
slope is again the fixed-time $T$, now at time $a+1$,
with $v_i$ replaced by $v_i/(r_k r_l)$ for $\{i,k,l\}=\{1,2,3\}$.
Indeed the earlier $k_0$ is $(r_1r_2r_3)^2$ times the later one,
and the slope is multiplied on both sides by $\diag(1/r_i)$.
The new variables have absolute value at most one since
$L_k+L_l=2h_i>0$. Write $v$ for these variables or, on $[a,a+1]$,
for the original ones.

For $0\le s\le1$ the transfer from time $a+s$ back to time $a$
is the transpose of the forward column transfer
by \eqref{eq:arc-transfer}. Denote its entries locally by
\[
 \begin{pmatrix}a_i&b_i\\ c_i&d_i\end{pmatrix},\qquad
 D_*=\diag(a_i),\qquad P=\diag(b_i/a_i),\qquad
 J_*=\diag(c_i/a_i).
\]
On the graph of $S$ the position matrix is $D_*(I+PS)$ and the
slope after the change is
\[
 J_*+D_*^{-1}L D_*^{-1},\qquad L=S(I+PS)^{-1},
\]
by $a_id_i-b_ic_i=1$. In both applications $a_i$ are bounded
above and away from zero, $P=O(e)$ and $S=O(1)$. Thus the
position determinant is positive and $L=S-SPS+O(e^2)$.
For $S=T$ this gives $L=\cB(v)+O(e)$ and
\begin{equation}\label{eq:remote-fixed}
 L_{ii}=q v_k^2 v_l^2-P_{kk}v_l^2-P_{ll}v_k^2+O(e^2),
 \qquad \{i,k,l\}=\{1,2,3\},
\end{equation}
since $q=O(e)$ by the estimates for $k_0$.

On $B_j$ put $\rho=d_e e s$. The constant transfer and the
negligible transition errors give uniformly
\[
          a_i=1+O(e),\qquad b_i,c_i=-\rho+O(e^2).
\]
On a moving face $l$ take $S=T_l$ in \eqref{eq:prenormal}.
Since $0\le\beta\le h_l$, we have $0\le\mu_l\le1$ for small $e$,
and $N_l=e_l+O(e)$. This proves \eqref{eq:laterB} with $Z=v$
and $R=\mu_l$. For a point on $C_j$ take $S=T$ and $R=0$.

\smallskip
\noindent\emph{Step 2. The later point on $D_j,A_{j+1}$.}
Use the start of $D_j$ as a temporary base and write $G$ for
the slope there. Here $S=T$. Let $L_i$ in the next formulas
denote the constant rates on $D_j$, in the index order just
specified. They tend to $-f/2,f,f/2$, respectively. Uniformly
for $0\le s\le1$,
\[
 a_i=\exp(L_i s)+O(e^2),\qquad
 P_{ii},(J_*)_{ii}=fe\int_0^s\exp(-2L_i u)\,du+O(e^2).
\]
Indeed the constant generator has diagonal entries $L_i,-L_i$
and mixed entries $fe$. To first order the mixed entry of its
exponential is $fe\exp(L_i s)\int_0^s\exp(-2L_i u)\,du$, by
variation of constants. The diagonal has no linear correction.
The remainder is uniform by boundedness of the rates, and the
interpolations have negligible effect on the transfer.

Set $Z_i=\exp(-(L_k+L_l)s)v_i$. We have $|Z_i|\le1$ and
$G=\cB(Z)+O(e)$. For the middle entry observe that
\[
 P_{11}\ge-o(e),\qquad P_{33}=e(1-\exp(-fs))+o(e),\qquad
 (J_*)_{22}=\tfrac e2(1-\exp(-2fs))+o(e).
\]
By \eqref{eq:periodDrat} and $r=2$,
\[
 q=k_0+O(e^2)=\tfrac e2(1-\exp(-2fs))+O(e^2)
       \le e(1-\exp(-fs))+O(e^2).
\]
In \eqref{eq:remote-fixed} the term $qv_1^2v_3^2$ is therefore
at most $P_{33}v_1^2+o(e)$. We conclude that $L_{22}\le o(e)$
and
\[
          G_{22}\le (J_*)_{22}+o(e)\le(3/8+o(1))e ,
\]
using $f=\log 2$. All the estimates hold up to the ends of the
pulses, including the interpolations.

\smallskip
\noindent\emph{Step 3. Returning from the temporary base.}
Apply the transfer across $C_j$ and then that across $B_j$, in
each case from the end of the interval to its beginning. Put
\[
 n=\sqrt{c_e}/e,\qquad N=\diag(n,E/n,n).
\]
The first change is $(\xi,\pi)\mapsto(N\xi,N^{-1}\pi)$.
The resulting slope $Q=N^{-1}GN^{-1}$ has
\[
 Q_{[13]}=O(e^2),\qquad Q_{[13],2}=(Z_3,Z_1)^T/E+O(e),
 \qquad eQ_{22}\le\frac{3c}{8E^2}+o(1).
\]
Indeed the three multipliers are $1/n^2,1/E,n^2/E^2$. Exchanging
the two outer axes does not change $N$.

We keep the actual smoothed matrices across $B_j$, writing them
locally as
\[
 \begin{pmatrix}a_i&b_i\\ c_i&d_i\end{pmatrix},\qquad
 a_i d_i-b_i c_i=1,\qquad h=d_e e .
\]
By the first order expansion on $B_j$,
$a_i=1+O(e)$, $b_i=-h+O(e^2)$ and $c_i=-h+O(e^2)$.
Define
\[
 \ell_i=\left(\frac{-b_i}{h a_i}\right)^{1/2},
 \qquad r_i=\frac1{a_i\ell_i},\qquad p_i=\frac{c_i}{a_i}.
\]
Then $\ell_i,r_i>0$, $\ell_i,r_i=1+O(e)$ and
$p_i=-h+O(e^2)$. Write
$P=\diag(\ell_i)$, $R=\diag(r_i)$, $Q'=PQP$.
The position matrix on the graph of $Q$ is exactly
\[
        \diag(a_i)P(I-hQ')P^{-1}.
\]
Subtracting $p_i$ times the position from the gradient in pair $i$
leaves $1/a_i$ times the incoming gradient. Thus, whenever the
position matrix is invertible, the new slope is
\begin{equation*}
 Y=\diag(p_i)+R\frac{(I-hQ')^{-1}-I}{h}R .
\end{equation*}

To check its determinant and estimate the inverse, set
$A=Q'_{[13]}$, $v=Q'_{[13],2}$, $q=Q'_{22}$. In the order $1,3,2$,
\[
 I-hQ'=\begin{pmatrix}L&-hv\\-hv^T&1-hq\end{pmatrix},
 \qquad L=I_2-hA=I_2+O(e^3).
\]
Let $w=L^{-1}v$ and $\mathcal S=1-hq-h^2v^Tw$.
Each component of $v$ has absolute value at most $1/E+O(e)$.
The upper bound on $eQ_{22}$ and $cd/E^2=3/2$ give
\[
 \mathcal S\ge 1-\frac{3cd}{8E^2}+o(1)=\frac7{16}+o(1).
\]
Consequently $\det L\,\mathcal S>0$, and the full position
determinant is positive. Direct multiplication gives
\[
 (I-hQ')^{-1}=
 \begin{pmatrix}
 L^{-1}+h^2ww^T/\mathcal S & hw/\mathcal S\\
 hw^T/\mathcal S&1/\mathcal S
 \end{pmatrix}.
\]
In particular
\[
 eY_{22}=ep_2+\frac{er_2^2}{h}(1/\mathcal S-1)
 \le \frac1d\left(\frac{16}7-1\right)+o(1)
 =\frac{6c}{7E^2}+o(1).
\]
On the outer block $(L^{-1}-I_2)/h=O(e^2)$ and $w=v+O(e^3)$.
Thus $Y_{[13]}=O(e)$, and for $i=1,3$,
\[
 Y_{ii}\le de\left(-1+\frac{16}{7E^2}\right)+o(e)
             =-\frac5{21}de+o(e).
\]
This proves \eqref{eq:laterD}.

Here are finite margins for the same argument. It suffices that
$1\le c_e\le1.30$, $3\le d_e\le3.47$,
$|G_{11}|,|G_{13}|,|G_{33}|\le2$,
$|G_{12}|,|G_{23}|\le1.001$ and $G_{22}\le0.376 e$.
For all sufficiently small $e$ take
$|\ell_i-1|,|r_i-1|\le10^{-4}$, $|p_i+h|\le e/1000$
and $h\le1/100$. Then the entries of $A/h$ have absolute value
at most $1/1000$, the entries of $v$ at most $0.58$, and
\[
 hq\le 3.47\cdot1.001\cdot1.30\cdot0.376/3<0.57 .
\]
The two by two inverse formula gives
$L^{-1}=I_2+h^2F$ with $|F_{ij}|\le0.01$.
Indeed $\det L\ge1/2$ and the numerators of the entries of $F$
are bounded by $1/1000+2h^2/10^6$. Thus $|w_i|\le0.59$
and $\mathcal S\ge0.42$. The entries of
$F+ww^T/\mathcal S$ have absolute value at most
$0.01+0.59^2/0.42<0.85$. Using $r_i r_j\le1.001$ in the
formula for $Y$ now yields
\[
 -1\le Y_{ii}\le-e/4\quad(i=1,3),\qquad |Y_{13}|\le1,
 \qquad eY_{22}\le3/4 .
\]
These estimates use only the stated upper bound on $G_{22}$.

\smallskip
\noindent\emph{Step 4. Case I.}
For $x$ on $B_0$, Step 1 with $S=T$ gives a positive position
determinant for the change to the base. For $x$ on $D_-,A_0$
use Section~\ref{sec:crossDB}. The change from physical positions
to positions at time $1$ is regular throughout $D_-,A_0$ by
Step 2 of the proof of Lemma~\ref{lem-cross}. Its determinant
is positive at time $1$ by \eqref{eq:detfactor}, and stays
positive by continuity, keeping the same face point as the time
varies. The inverse determinant is positive as well. Steps 2
and 3 give the sign for $y$. The variational comparison now
gives $Y\ge X$. We claim that $X_{ii}\ge-Ce^2$ for some
$i\in\{1,3\}$. This contradicts \eqref{eq:laterD} since in case I
the later point must be on $D_0,A_1$.

If $x$ is on $D_-$, take a saturated index $l$ and choose
$i\in\{1,3\}$ different from $l$. By \eqref{eq:DBsandwich} the
complementary block of $X$ at time $1$ is bounded below by a
multiple of the interchange matrix. This lower bound has zero
diagonal, so $X_{ii}\ge0$.

On $A_0$ we have
\[
       X=\cB(z)+\frac{k_0(1)}{1-2k_0(1)p(z)}\,w(z)w(z)^T
\]
by the diagonal rescaling used in Step 2 of Lemma~\ref{lem-early}.
Here we have no restriction from that lemma on $v_1^x$. We use
instead $|z_1|\le a_e/e^2$, $|z_2|,|z_3|\le E_e$ and
$k_0(1)=O(e^3)$, so the denominator is $1+O(e)>0$.
Also $k_0(1)>0$ because $k_0(0)/e\to3/8$ and
$k_0'=-2Hk_0$ throughout $A_0$. Thus every diagonal entry of $X$
is nonnegative.

On $B_0$ choose $i\in\{1,3\}$ different from a saturated index,
and write $k,l$ for the other two indices. With $\rho=d_e e s$
as in Step 1, $k_0=-\rho+O(e^2)$ from the estimates on $B_0$,
so $q=-\rho+O(e^2)$. Also $P_{kk},P_{ll},(J_*)_{ii}$ all equal
$-\rho+O(e^2)$. Thus \eqref{eq:remote-fixed} gives
\[
 X_{ii}=-\rho+\rho(v_k^2+v_l^2-v_k^2v_l^2)+O(e^2)
       =-\rho(1-v_k^2)(1-v_l^2)+O(e^2)=O(e^2).
\]
The last equality uses saturation of one of $k,l$. This proves
the claim in all three intervals.

\smallskip
\noindent\emph{Step 5. Case II, restricting the earlier point.}
We first use the original inequality $\mathcal H_y\ge\mathcal H_x$
before replacing either slope. On a subsequence both have limits
by Lemma~\ref{lem:limitingsheets} and \eqref{eq:halfperiod}. Denote
these limits by $H_y,H_x$. We claim
\[
            (H_x)_{[13]}\le(H_y)_{[13]}\le\diag(-1,0).
\]
Indeed, if $y$ lies in $B_1,C_1$, the limit one half period earlier
is nonpositive, and the additive block under the shift tends to
$\diag(-1,0)$. If $y$ lies in $D_1,A_2$, go back a full period to
$D_-,A_0$. There the limiting block is bounded above by
$\diag(0,1)$ by \eqref{eq:AA}, and one full period adds $-I_2$
on this block.

By Lemma~\ref{lem:limitingsheets}, $H_x$ is nonpositive of rank at
most one. Its $[13]$ block therefore has a nonzero null vector
$(v_1,v_3)^T$. Testing the claim on that vector gives
$0\le-v_1^2$, hence $v_1=0$ and $v_3\ne0$. Thus
\[
       (\mathcal H_x)_{11}\le -1+o(1),\qquad
       (\mathcal H_x)_{33}=o(1).
\]
In the notation on $B_0,C_0$ of Section~\ref{sec:halfsheets},
$p_1=O(e^2)$, so $p_1-(\mathcal H_x)_{11}\ge1/2$ for small $e$.
It follows from \eqref{eq:BCexact} that $\mathcal D=O(e^2)$.
By the lower bound in \eqref{eq:BCden} we have
$|v_3^x|+|\zeta v_2^x|=O(e)$. The $33$ entry in
\eqref{eq:BCvector} then gives
$(\zeta v_2^x)^2/\mathcal D=o(1)$, improving this to
\begin{equation}\label{eq:seven-v}
              v_3^x=O(e),\qquad \zeta v_2^x=o(e).
\end{equation}
Here $\zeta=1$ on the terminal part of $B_0$, and
$\zeta=\exp(-2h_2s)$ at elapsed time $s$ on $C_0$.

\smallskip
\noindent\emph{Step 6. The earlier point in case II.}
Use the intrinsic coordinates at the end of $C_0$, time $3$.
For $x$ on $C_0$ set $s=t_x-2$ and for $x$ on the terminal
interpolation of $B_0$ put $s=0$. The remaining part of $C_0$
gives the following rescaling of the three variables,
\[
 z_1=E^{1-s}v_1^x,\qquad
 z_2=(c_e/e^2)\zeta v_2^x,\qquad z_3=E^{1-s}v_3^x ,
\]
since $\exp(2h_2)=c_e/e^2$ on $C_0$. Thus
\begin{equation}\label{eq:seven-z}
 |z_1|\le E,\qquad e z_2=o(1),\qquad z_3=O(e),\qquad
                     \max(|z_1|,|z_2|)\ge1 .
\end{equation}
For the last inequality, $|v_3^x|<1$ by \eqref{eq:seven-v}, so at
least one of the first two indices is saturated, and both of the
first two multipliers are at least one.

For this step we use the fixed-time slope at $x$. At time $3$ it
becomes, up to negligible errors,
\[
 T=\cB(z)+q\,w(z)w(z)^T,\qquad
 q=\frac{k_0(3)}{1-2k_0(3)p(z)}=O(e^3).
\]
For $x$ on $C_0$ this is exact by the same diagonal formula as
in Lemma~\ref{lem-early}. Indeed $k_0(3)=O(e^3)$, $p(z)=o(1)$
by \eqref{eq:seven-z}, and $|w(z)|=o(1/e)$. In particular
$\norm T=o(1/e)$. On the terminal interpolation of $B_0$ first
change to time $2$. This change differs negligibly from the identity
in the intrinsic pairs. The initial fixed-time slope there is
bounded by \eqref{eq:prenormal}, and $k_0(t_x)-k_0(2)$ is
negligible, so using $v^x$ at time $2$ introduces only a negligible
error in that slope. The ensuing diagonal change has only polynomial
growth. This proves the same assertion for that interpolation.

Write the constant transfer across $D_0$ in pair $i$ as
$\left(\begin{smallmatrix}a_i&s_i\\s_i&d_i\end{smallmatrix}\right)$.
Set $D=\diag(d_i)$ and $K=\diag(s_i/d_i)$. We compute their
limits explicitly. The generator in that pair has diagonal
entries $L_i,-L_i$ and mixed entry $fe$, where
\[
      L_1=l_1,\qquad L_2=l_2,\qquad L_3=-l_1+2\nu .
\]
These tend to $-f/2,f,f/2$, respectively. With
$\tau_i=\sqrt{L_i^2+f^2e^2}$, the exponential has entries
\[
 a_i=\cosh\tau_i+L_i\frac{\sinh\tau_i}{\tau_i},\quad
 d_i=\cosh\tau_i-L_i\frac{\sinh\tau_i}{\tau_i},\quad
 s_i=fe\frac{\sinh\tau_i}{\tau_i}.
\]
Thus $a_id_i-s_i^2=1$ and $d_i\to\exp(-\lim L_i)$.
Since $f=\log 2$, we also have
\[
 \frac{s_1}e,\frac{s_3}e\longrightarrow 2\sinh(f/2)=1/\sqrt2,
 \qquad \frac{s_2}e\longrightarrow \sinh f=3/4 .
\]
Consequently
\begin{equation}\label{eq:seven-D}
 D\to\diag(\sqrt2,1/2,1/\sqrt2),\qquad
 K/e\to\diag(1/2,3/2,1).
\end{equation}

To reach the start of $B_1$, the inverse transpose across $D_0$
is followed by the inverse diagonal transfer across $A_1$. The
latter acts on slopes by multiplication on both sides by
\[
        M=\diag(m,m,E_e/m),\qquad m=\sqrt{a_e}/e ,
\]
since on $A_1$ the roles of $1,3$ on $A_0$ are interchanged.
The inverse transpose across $D_0$ has pair entries
$\left(\begin{smallmatrix}d_i&-s_i\\-s_i&a_i\end{smallmatrix}\right)$
up to negligible errors. Therefore
\begin{equation}\label{eq:seven-X}
    X=M\left[-K+D^{-1}T(I-KT)^{-1}D^{-1}\right]M
                    \quad\text{up to negligible errors}.
\end{equation}
To check the formula, the position matrix before the diagonal
transfer is $D(I-KT)$. The gradient matrix is $-K$ times this
position matrix plus $D^{-1}T$, by $a_i-s_i^2/d_i=1/d_i$.

We verify regularity and the size of the error in
\eqref{eq:seven-X} directly at the earlier point. Use the maximum
norm and its induced matrix norm in this verification. For all
small $e$, \eqref{eq:seven-z} gives
\[
 |z_1|,|z_3|\le2,\qquad |ez_2|\le1/16 .
\]
Thus $\norm{z}_\infty\le1/(16e)$ and $\norm{w(z)}_\infty\le1/e$.
The estimate on $C_0$ in Section~\ref{sec:controls} gives
$k_0(3)/e^3\to-d/(cE^2)=-8/9$. Thus $|k_0(3)|\le16e^3$.
Since $|p(z)|\le2/e$, the denominator
defining $q$ is at least $1/2$. In particular
\[
 \norm{T}_\infty\le3/(16e)+96e\le1/(5e).
\]
Write $T'$ for the actual slope at time $3$. The negligible
error in it is at most $e^{30}$ for small $e$, so that
$\norm{T'}_\infty\le1/(4e)$.

Let $P_0,J_0$ be the position and gradient matrices of the ideal
transfer on the graph of $T$, and $P,J$ their actual counterparts
on the graph of $T'$, all before the final diagonal change.
For each of the two transfers write the blocks as
$\left(\begin{smallmatrix}A&B\\ C&F\end{smallmatrix}\right)$,
where the four blocks are diagonal. The limits in
\eqref{eq:seven-D} and the negligible errors give
\[
 A_{ii}\ge2/5,\qquad
 \norm{B}_\infty\le11e/10,\quad
 \norm{C}_\infty\le1,\quad \norm{F}_\infty\le10 .
\]
For $U=T$ or $T'$ as appropriate, the position matrix is $A+BU$.
It has positive determinant since
$\norm{(A+tBU)u}_\infty\ge(2/5-11/40)\norm{u}_\infty$
for $0\le t\le1$. Hence both position inverses have norm at most
$10$, and the actual slope $L=JP^{-1}$ has norm at most $100/e$
since $J=C+FT'$. The last diagonal change has positive position
determinant as well. This gives the determinant sign on the earlier
side of the variational comparison. Together with Steps 1--3 it
gives $Y\ge X$.

For precision, take the errors in each of the four transfer blocks
to be at most $e^{50}$. Then
\[
 \max(\norm{P-P_0}_\infty,\norm{J-J_0}_\infty)
 \le e^{50}(1+1/(4e))+10e^{30}\le12e^{20}.
\]
Given a test vector $v$, solve $P_0 u=Mv$. We have
$\norm{u}_\infty\le10\norm{Mv}_\infty$, and
\[
 \norm{J_0u-LMv}_\infty
 \le \norm{(J_0-J)u}_\infty+\norm{L(P-P_0)u}_\infty
 \le 2000e^{19}\norm{u}_\infty .
\]
With $\widehat X=MJ_0P_0^{-1}M$ and $\norm{M}_\infty\le3/e$ this
gives
\[
 |v^T(\widehat X-X)v|
 \le3\norm{Mv}_\infty\norm{J_0u-LMv}_\infty
 \le540000e^{17}\norm{v}_\infty^2\le e\,|v|^2.
\]
The same argument with arbitrary powers in the two initial
error bounds proves negligibility.

\smallskip
\noindent\emph{Step 7. A lower bound in two coordinates.}
Choose $i\in\{1,2\}$ with $|u|\ge1$, where $u=z_i$.
This is possible by \eqref{eq:seven-z}. In particular $e u=o(1)$.
In \eqref{eq:seven-X} we first use the ideal slope $\widehat X$
of Step 6. The difference $X-\widehat X$ is negligible by the
estimate just proved.

The first position ratio in pair $i$ is $l=-s_i/d_i$. Use
Lemma~\ref{lem-block} with $k_0=k_0(3)$ and $\mu_i=0$. We have
\[
    k_0(3)u^2=o(e),\qquad s_i/d_i\ge c_* e,\qquad
                1+l T_{ii}=1+o(1).
\]
The first follows from $k_0(3)=O(e^3)$ and $e u=o(1)$, the second
from \eqref{eq:seven-D} and the third from $\norm T=o(1/e)$.
Since $1-2k_0(3)p(z)>0$, the sign in \eqref{eq:block} is
positive. After changing only this pair, the complementary block
is bounded below by $uS$ with $S$ the interchange matrix. Both
blocks have norm $o(1/e)$ since the change of the block has norm
at most $Ce\norm T^2$. The remaining position ratios are $O(e)$,
so the segment joining the blocks is regular. We may thus apply
the remaining changes and the final diagonal transfer to both
blocks, preserving the order. Call the image of $uS$ under these
changes $X^-$. For the complementary indices $j,k$,
\[
        Y_{[jk]}\ge X_{[jk]}\ge X^- -\eta_e I_2,\qquad
                  \eta_e=\norm{X-\widehat X}.
\]
We used the exact order involving $X$ and allowed the negligible
error only in the second inequality.

Write $M_j=M_{jj}$. To compute $X^-$, apply
\eqref{eq:seven-transform} in two variables to the slope $uS$.
The position and gradient matrices before the last diagonal
transfer are, respectively,
\[
       \begin{pmatrix}d_j&-s_j u\\-s_k u&d_k\end{pmatrix},
       \qquad
       \begin{pmatrix}-s_j&a_j u\\a_k u&-s_k\end{pmatrix}.
\]
The position determinant $D_*=d_jd_k-s_js_k u^2=d_jd_k+o(1)$
stays positive by \eqref{eq:seven-D} and $eu=o(1)$. Multiplying
the second matrix by the inverse of the first, and using
$a_jd_j-s_j^2=1$ for its first mixed entry, gives
\begin{equation}\label{eq:seven-lower}
 X^-_{jj}=\frac{M_j^2(a_j s_k u^2-s_j d_k)}{D_*},\qquad
 X^-_{jk}=\frac{M_j M_k u}{D_*}.
\end{equation}
Here we label the rows of the two by two matrix by the original
indices $j,k$. The other diagonal entry is obtained by exchanging
$j,k$.

\smallskip
\noindent\emph{Step 8. The two choices of $i$.}
If $i=1$, then $1\le|u|\le E$. Use $j=2,k=3$ in
\eqref{eq:seven-lower}. Since $M_2^2=a_e/e^2$ and $u$ is bounded,
\[
 \begin{aligned}
 e X^-_{22}
   &= a_e\,\frac{a_2(s_3/e)u^2-(s_2/e)d_3}{D_*}\\
   &= a\,\frac{(2/\sqrt2)u^2-(3/4)/\sqrt2}{1/(2\sqrt2)}
           +o(1)
    = a(4u^2-3/2)+o(1)\ge5a/2+o(1).
 \end{aligned}
\]
But \eqref{eq:laterB} gives $eY_{22}=o(1)$, and
\eqref{eq:laterD} gives $eY_{22}\le6c/(7E^2)+o(1)$ in the other
range. Since $c=3a/4$, $E^2=3$, both upper bounds are strictly
below $5a/2$ in the limit. This contradicts
$eY_{22}\ge eX^-_{22}-e\eta_e$.

If $i=2$, then $|u|$ need not be bounded, though $eu=o(1)$.
Here $j=1,k=3$. To bound $X^-_{11}$ from below in
\eqref{eq:seven-lower} we need the sign even when $|u|=1$.
We claim the exact inequality for the constant transfers
\[
                       a_1 s_3\ge s_1 d_3 .
\]
For a constant generator with first diagonal entry $L$ and
mixed entry $fe$, start its column at $(0,1)^T$. At time $t$
the entries are
$fe\sinh(t\tau)/\tau$ and $\cosh(t\tau)-L\sinh(t\tau)/\tau$,
where $\tau^2=L^2+f^2e^2$. The first is nonnegative and the second
is at least $\exp(-t\tau)>0$. The ratio $w_L$ of the first to
the second satisfies
\[
       w_L'=2Lw_L+fe(1-w_L^2),\qquad w_L(0)=0
\]
by the two equations for the column. If $L\ge L'$, the difference
$W=w_L-w_{L'}$ satisfies
\[
 W'=\big(2L-fe(w_L+w_{L'})\big)W+2(L-L')w_{L'},\qquad W(0)=0.
\]
Multiplication by the positive integrating factor for the
coefficient of $W$ gives $W\ge0$. Take $L=L_3=-L_1+2\nu$ and
$L'=-L_1$. Changing $L_1$ to $-L_1$ exchanges the two coordinates
of the generator and thus exchanges the diagonal entries of its
exponential. Hence $w_L(1)=s_3/d_3$ and $w_{L'}(1)=s_1/a_1$.
This proves the claim.

Since $u^2\ge1$, \eqref{eq:seven-lower} now gives
\[
 X^-_{11}\ge0,\qquad |X^-_{33}|\le Ce^3(1+u^2)=o(1),\qquad
 |X^-_{13}|=\frac{E_e|u|}{D_*}\ge E-o(1).
\]
For the middle bound use $M_3=O(e)$ and $s_1,s_3=O(e)$.
For the last one use $M_1M_3=E_e$ and $D_*\to1$.
Consider the nonnegative matrix
$W=Y_{[13]}-X^-+\eta_e I_2$. Both diagonal entries are bounded
above since the diagonal entries of $Y_{[13]}$ are bounded in
\eqref{eq:laterB} and \eqref{eq:laterD}. At least one diagonal
entry of $W$ tends to zero. In fact in \eqref{eq:laterB} the
term $R e_l e_l^T$ can affect at most one of the two entries,
and in \eqref{eq:laterD} both entries of $Y_{[13]}$ tend to zero.
More precisely, we may fix the index $l$ by taking a subsequence.
Even without doing this, put $b_e=\min(W_{11},W_{33})$.
On a coordinate unaffected by $R e_l e_l^T$ the diagonal
entry of $Y$ is $O(e)$, while the corresponding entry of
$X^-$ is bounded below by $-o(1)$. Hence $0\le b_e=o(1)$
and $W_{11}W_{33}\le Cb_e$. Only a lower bound on $X^-_{11}$
is needed here.
Thus $0\le W_{11}W_{33}=o(1)$ with the same convention on indices.
On the other hand $|Y_{13}|\le1+o(1)$ in both displays, so
$|W_{13}|\ge E-1-o(1)$. This contradicts
$W_{13}^2\le W_{11}W_{33}$ since $E>1$. This finishes case II.
\end{proof}

\subsection{Conclusion of the comparisons}\label{sec:assembly}

\begin{proposition}\label{prop-global}
For all sufficiently small $e>0$, the function $u_0$ given by
\eqref{eq:u} with the coefficients of Section~\ref{sec:controls}
satisfies
\[
       \gap(D^2u_0(x)-D^2u_0(y))>0
                 \quad\text{for all distinct } x,y\in\R^3\setminus\{0\}.
\]
\end{proposition}

\begin{proof}
We give the full division into cases below. Here is a summary for
use with the preceding lemmas. After a common shift, let $x$ be the
earlier point in $\mathcal I_0$ and $y$ the later point in
$\mathcal I_n$. In the table $B_0^*$ denotes only the terminal
interpolation in $B_0$. A reference to a step is to the present proof.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\hline
$n$ & Interval of $x$ & Interval of $y$ & Argument\\
\hline
$0$ & $A_0,B_0,C_0$ & $A_0,B_0,C_0$ & Lemma~\ref{lem-arc}\\
$0$ & $D_-$ & $D_-,A_0$ & Lemma~\ref{lem-arc} after a shift\\
$0$ & $D_-$ & $B_0,C_0$ & Lemma~\ref{lem-cross}\\
$1$ & $C_0$ & $D_0,A_1$ & Lemma~\ref{lem-arc}\\
$1$ & $D_-,A_0,B_0$ & $D_0,A_1$ & Lemmas~\ref{lem-early} and \ref{lem-remote}, case I\\
$1$ & any & $B_1,C_1$ & Step 2, then case II for $B_0^*,C_0$\\
$2$ & any & $D_1,A_2$ & Step 3, then case II for $B_0^*,C_0$\\
$2$ & any & $B_2,C_2$ & Step 3\\
$\ge3$ & any & any & Steps 1 and 3\\
\hline
\end{tabular}
\end{center}
Here cases I and II refer to Lemma~\ref{lem-remote}.
A real symmetric matrix fails to have eigenvalues of both signs
if and only if it is nonnegative or nonpositive. The zero matrix
is included in both possibilities. Hence failure of the assertion
would give $e\downarrow0$ and distinct points with one Hessian
greater than or equal to the other. At each $e$ call the earlier
point $x$ and the later point $y$, ordering arbitrarily if the
two times agree. Pass to a subsequence on which the direction of
the inequality is the same. At shared endpoints we may assign
each time to the interval starting there. All estimates used
below hold also up to the endpoints of their respective intervals.

\smallskip
\noindent\emph{Step 1. Reduction to fixed groups.}
Recall $\mathcal I_n=D_{n-1}\cup A_n\cup B_n\cup C_n$.
By \eqref{eq:halfperiod}, shifting both parameters by a half
period and interchanging the first and third coordinates of both
cube points changes the difference of Hessians by conjugation
by the same permutation matrix. This operation and its inverse
preserve the order, and distinct parameters give distinct points
by Lemma~\ref{lem-cube}. Thus we may put $x$ in $\mathcal I_0$
and $y$ in $\mathcal I_n$ with $n\ge0$.

Let $X_e,Y_e$ be their Hessians and let $Z_e$ be the Hessian of
the point obtained by moving $y$ back $n$ half periods, with the
same rule for the cube variable. There is a bound for $X_e,Z_e$
independent of $e,n$ by Lemma~\ref{lem:limitingsheets}. With $R$
the permutation interchanging axes $1,3$ and
$D_e=\diag(-1-\delta,1/2,\delta)$ from \eqref{eq:halfperiod},
we have $RD_e R^T+D_e=J$ and $RJR^T=J$. Applying the half-period
formula twice, and iterating, gives
\begin{equation}\label{eq:seven-groups}
 Y_e=\begin{cases}
       Z_e+mJ,& n=2m,\\
       RZ_eR^T+D_e+mJ,& n=2m+1 .
     \end{cases}
\end{equation}
If $n$ is unbounded, pass to a subsequence with $n\to\infty$.
Then $(Y_e-X_e)/n\to J/2$, whose quadratic form is positive on
$e_2$ and negative on $e_1$. The same is true eventually along
the sequence, contradicting either order. Hence $n$ is bounded.

We may now fix $n$ and the two intervals by taking subsequences,
and further assume $X_e\to X$, $Z_e\to Z$, $Y_e\to Y$ by boundedness
in finite dimension. An inequality between $X_e,Y_e$ passes to
the same inequality between $X,Y$ by testing on each vector.
For intervals $B_0$ we may also pass to a subsequence to specify
whether the point lies in the terminal interpolation. We will use
the limits to eliminate cases and the previous lemmas on the
original points when the limits alone give no contradiction.

\smallskip
\noindent\emph{Step 2. The same or successive groups.}
For $n=0$ both points are in $D_-,A_0,B_0,C_0$.
If neither point is on $D_-$, use the first arc $A_0,B_0,C_0$
in Lemma~\ref{lem-arc}. If $x$ is on $D_-$ and $y$ on $D_-$ or
$A_0$, shift both by one half period. The two points now lie
in $D_0,A_1$, a subset of the second arc $C_0,D_0,A_1$.
Lemma~\ref{lem-arc} applies again. The pairs from $D_-$ to
$B_0,C_0$ are exactly those of Lemma~\ref{lem-cross}.

For $n=1$, first suppose $y$ lies in $D_0,A_1$. When $x$ is in
$C_0$, both are on the second arc of Lemma~\ref{lem-arc}. For
$x$ on $D_-,A_0,B_0$, Lemma~\ref{lem-early} excludes
$X_e\ge Y_e$ and case I of Lemma~\ref{lem-remote} excludes
$Y_e\ge X_e$.

Now suppose $n=1$ and $y$ lies in $B_1,C_1$. Here $Z$ is
nonpositive and $Z_{22}\ge-4/21$ by Lemma~\ref{lem:limitingsheets}.
Thus \eqref{eq:seven-groups} gives
\[
  Y_{22}=Z_{22}+\tfrac12\ge\tfrac12-4/21>0\ge X_{22},
       \qquad Y_{11}=Z_{33}-1\le-1 .
\]
The first inequality rules out $X_e\ge Y_e$. The opposite order
would force $X_{11}\le Y_{11}\le-1$. But $X_{11}=0$ on $D_-,A_0$
and also when $x$ is on $B_0$ outside the terminal interpolation,
by Lemma~\ref{lem:limitingsheets}. Thus only that interpolation
and $C_0$ remain, both covered by case II of Lemma~\ref{lem-remote}.

\smallskip
\noindent\emph{Step 3. Groups separated by at least two shifts.}
For a group zero limit $W$, Lemma~\ref{lem:limitingsheets} gives
\[
       -U_*\le W_{22}\le0,\qquad
       W_{[13]}\le\diag(0,1),\qquad
       \ker W_{[13]}\ne\{0\}.
\]
Indeed on $D_-,A_0$ the first row vanishes and $W_{33}\le1$.
On $B_0,C_0$ the whole matrix is nonpositive of rank at most one,
so its two by two block has rank at most one as well.
Apply this to both $X$ and $Z$. By \eqref{eq:seven-groups} for
$n\ge2$,
\[
             Y_{22}=Z_{22}+n/2\ge n/2-U_*>0\ge X_{22},
\]
so we need only exclude $Y_e\ge X_e$. For the $[13]$ block,
\eqref{eq:seven-groups} yields
\[
          Y_{[13]}\le
          \begin{cases}
             \diag(-m,1-m),& n=2m,\\
             -m I_2,& n=2m+1 .
          \end{cases}
\]
In the odd case the interchange sends the upper bound
$\diag(0,1)$ to $\diag(1,0)$ and the limiting shift adds
$\diag(-1,0)$ before subtracting $mI_2$.
For $n\ge3$ both applicable upper bounds are negative definite.
Testing $Y_{[13]}\ge X_{[13]}$ on a nonzero vector in
$\ker X_{[13]}$ gives a contradiction.

For $n=2$ we still have $Y_{11}\le-1$, so as in Step 2 only the
terminal interpolation of $B_0$ and $C_0$ are possible for $x$.
If $y$ is on $B_2,C_2$, the sharper estimate $Z_{[13]}\le0$ gives
$Y_{[13]}\le-I_2$, and the same null vector gives a contradiction.
The remaining possibilities $y$ on $D_1,A_2$ are covered by
case II of Lemma~\ref{lem-remote}. This exhausts all groups and
rules out the assumed sequence.
\end{proof}

\section{Proof of Proposition~\ref{prop-main}}\label{sec:approx}

We first explain why the passage from $u_0$ to an analytic
function requires some care. For a pair of distinct points the strict inequality
\eqref{ineq-strict} below persists under a sufficiently small $C^2$
perturbation. The size of that perturbation may tend to zero as the
points approach each other. For nearby points we shall instead
estimate two scalar third derivatives, with signs chosen before
averaging. We will use the same two signs all along the segment
joining the points.

\subsection{The three facts about the piecewise smooth function}
Choose $e>0$ once and for all sufficiently small for
Sections~\ref{sec:controls}--\ref{sec:early}. In particular the two
projection inequalities of Lemma~\ref{lem:limitingsheets} hold and
Proposition~\ref{prop-global} applies. We will only use the following
conclusions of the construction.

\begin{enumerate}[label={\rm(\roman*)},leftmargin=*]
\item For $\sigma=\exp(-T)$, $0<\sigma<1$, the function $u_0$ satisfies
\[
                u_0(\sigma x)=\sigma^2\big(u_0(x)+q_J(x)\big).
\]
It is locally $C^{2,1}$ off $0$, i.e., its second derivatives are
locally Lipschitz there. It has smooth extensions from each closed face
near every point of that face. These statements follow from
\eqref{eq:scaling} and Lemma~\ref{lem-cube}.
\item By Proposition~\ref{prop-global},
\begin{equation}\label{ineq-strict}
 \gap(D^2u_0(x)-D^2u_0(y))>0
                    \quad (x,y\ne0,\ x\ne y).
\end{equation}
\item Fix $x_*\ne0$ and a unit vector $\xi_*$. If $\mathcal T_i$ is
the third derivative at $x_*$ of the extension from an incident face
$i$, Lemma~\ref{lem-cubic} gives unit vectors $p_+,p_-$ such that
\begin{equation}\label{eq:common-sign}
 \mathcal T_i[\xi_*,p_+,p_+]>0,\qquad
 \mathcal T_i[\xi_*,p_-,p_-]<0
                     \quad\text{for every such }i.
\end{equation}
Here an incident face means a face containing the parameter of $x_*$.
For example, at an open edge there are two such faces. The vectors
$p_+,p_-$ may depend on $x_*,\xi_*$ and are the same for both faces.
\end{enumerate}

The rest of the proof uses no estimates on the coefficients in
\eqref{eq:cubeevol}. In particular, all constants below may depend
on the fixed choice of $e$.

\subsection{A periodic function on the cylinder}
In this section $t=-\log|x|$. The time variable used to move the
cube will be denoted by $\tau$. Increasing $\tau$ by $8$ increases
$t$ by $T$. There is no need for $t$ to be a function of $\tau$
alone. Set
\[
 V=T u_0,\qquad f(t,\omega)=\exp(2t)V(\exp(-t)\omega)-tq_J(\omega).
\]
Using (i) at $x=\exp(-t)\omega$ and $q_J(x)=\exp(-2t)q_J(\omega)$
gives
\begin{align*}
 f(t+T,\omega)
 &=\exp(2t)\big(V(x)+Tq_J(x)\big)-(t+T)q_J(\omega)\\
 &=f(t,\omega).
\end{align*}
This explains the factor $T$ in $V$. In particular
\begin{equation}\label{eq:Vrep}
         V(x)=tq_J(x)+|x|^2 f(t,\omega),\qquad \omega=x/|x|.
\end{equation}

Write $\mathcal M=(\R/T\mathbb Z)\times\Sph^2$ and
$\Xi(x)=([-\log|x|],x/|x|)$, where brackets mean reduction modulo
$T$. On a sufficiently small neighborhood of any $x_*\ne0$ this
map has a smooth inverse. Indeed, choose the representative $t$ in
the open interval of length $T$ centered at $-\log|x_*|$ and send
$([t],\omega)$ to $\exp(-t)\omega$. We use the metric
\[
 d\big(([t],\omega),([s],\eta)\big)
       =\min_{k\in\mathbb Z}|t-s+kT|+|\omega-\eta|
\]
on $\mathcal M$ and measure $d\mu=ds\,d\eta$, with one period for
$s$ and surface area measure for $\eta$.

The homeomorphism in Lemma~\ref{lem-cube} induces a homeomorphism
\[
 (\R/8\mathbb Z)\times\partial\mathcal C\ \longrightarrow\ \mathcal M,
 \qquad ([\tau],v)\longmapsto\Xi(x(\tau,v)).
\]
Indeed it is well defined by the scaling law. Equal images under
$\Xi$ mean that the positions differ by a factor $\sigma^k$.
Applying the inverse map in Lemma~\ref{lem-cube} then gives the
same $v$ and a difference of $8k$ in the times, with the points
ordered accordingly. This proves injectivity. Surjectivity follows
by taking a representative in punctured space. A continuous
bijection from a compact space to a Hausdorff space has continuous
inverse since it maps closed sets to compact, hence closed, sets.

Thus the six closed faces give six compact pieces of $\mathcal M$.
Near a given point only the incident pieces occur, since the union
of all other pieces is closed. The images of the edges, including
vertices, form a set $\mathcal E$ of $\mu$-measure zero. For clarity,
each edge times $[0,8]$ is parametrized by a rectangle, and its map
into $\mathcal M$ is smooth up to the sides. In local coordinates
on a compact subrectangle it is Lipschitz. Subdividing into squares
of side at most $1/m$ covers its image by $O(m^2)$ balls of radius
$C/m$, of total volume $O(1/m)$. A finite number of charts suffices,
with bounded volume densities after shrinking the charts. Letting
$m\to\infty$ proves the assertion. The seam of a time interval
causes no difficulty since the formula for $f$ is periodic on
the whole line.

It follows from (i) and the smooth local inverse of $\Xi$ that $f$
is $C^{2,1}$ on $\mathcal M$, and is smooth up to each closed piece
from its interior. In particular all third derivatives taken on the
interiors in fixed smooth directions are bounded. To see uniformity,
cover each closed piece by finitely many neighborhoods on which
the smooth extensions and their derivatives through order three
are bounded, then take the maximum over the six pieces.

To check this also at the ends of a period, take two local choices
of $t$ on a connected overlap. They differ by $kT$ for a fixed
integer $k$. The corresponding points in punctured space are
$x$ and $\sigma^k x$, and (i) gives
\[
 V(\sigma^k x)=\sigma^{2k}\big(V(x)+kTq_J(x)\big).
\]
For $k<0$ use (i) first at $\sigma^{-1}x$ and then iterate.
The two expressions for $f$ thus agree on the overlap. On the
interior of each piece we may differentiate this equality three
times. Taking limits from that interior shows that the resulting
one-sided derivatives are independent of the choice of the lift.

\subsection{A positive polynomial average}
For $q=([t],\omega)$ and $q'=([s],\eta)$ put
\[
 K(q,q')=\frac{1+\cos(2\pi(t-s)/T)}2\,\frac{1+\omega\cdot\eta}2.
\]
For each integer $N\ge1$ and bounded measurable $g$ define
\begin{equation}\label{eq-poly}
 \begin{split}
 c_N^{-1}&=\int_{\mathcal M}K(q,q')^N\,d\mu(q'),\\
 (\mathcal A_N g)(q)&=c_N\int_{\mathcal M} K(q,q')^N g(q')\,d\mu(q'),
                   \qquad P_N=\mathcal A_N f .
 \end{split}
\end{equation}
Translations of the circle and rotations of the sphere preserve
$\mu$ and preserve $K$ when applied to both arguments. Any $q$ can
be sent to any other point by such a transformation. Thus $c_N$ is
independent of $q$. It is finite and positive since the integrand
is continuous, nonnegative and equal to one at $q'=q$. In particular
the measure
\[
                d\nu_{N,q}(q')=c_N K(q,q')^N\,d\mu(q')
\]
is a probability measure and $\nu_{N,q}(\mathcal E)=0$.

Expand $\cos(2\pi(t-s)/T)$ by the subtraction formula and
$\omega\cdot\eta$ as $\sum_i\omega_i\eta_i$. By the binomial formula
$K^N$ is a finite sum of products of a function of $q'$ and monomials in
\[
              \cos(2\pi t/T),\ \sin(2\pi t/T),\
                    \omega_1,\omega_2,\omega_3 .
\]
Integration changes only their coefficients. Products of sines
and cosines are finite sums of sines and cosines of integer
multiples of $2\pi t/T$, by the addition formulas. Hence $P_N$
has the polynomial form required in Proposition~\ref{prop-main}.

For instance, put $\theta=2\pi t/T$ and $\phi=2\pi s/T$.
Start with the constant $1$ and multiply $N$ times by
\[
 \tfrac14\big(1+\cos\theta\cos\phi+\sin\theta\sin\phi\big)
                   \big(1+\textstyle\sum_i\omega_i\eta_i\big).
\]
At each multiplication use the product formulas for sines and
cosines and collect the powers of $\omega$. This gives a finite
sum of terms
\[
 \omega^\gamma\big(a_{\gamma k}(q')\cos(k\theta)
                   +b_{\gamma k}(q')\sin(k\theta)\big)
\]
with continuous real coefficients. Replace $a_{\gamma k}$ by
$c_N\int_{\mathcal M}a_{\gamma k}(q')f(q')\,d\mu(q')$ and do
the same for $b_{\gamma k}$. The resulting polynomial is $P_N$.

\begin{lemma}\label{lem:concentration}
For every $\delta>0$,
\[
 \sup_{q\in\mathcal M}\nu_{N,q}\{q'\mid d(q,q')\ge\delta\}
                       \longrightarrow0 .
\]
For continuous $g$ we have $\mathcal A_N g\to g$ uniformly.
\end{lemma}
\begin{proof}
If the indicated set of pairs is empty the first assertion holds.
Otherwise $K$ has maximum $a<1$ on this compact set of pairs,
since each factor is in $[0,1]$ and both equal one only if $q=q'$.
Choose $0<d_0<\delta$ so that $K\ge b=(1+a)/2$ when $d(q,q')<d_0$.
Such a choice works for every $q$ by uniform continuity.
Every ball of radius $d_0$ has the same positive measure $m_0$ by
the invariances above. Thus the ratio of the integral on the
indicated set to the full integral is at most
$\mu(\mathcal M)(a/b)^N/m_0$, which tends to zero.

For the lower bound on the denominator one may take
$d_0<\min\{T,2,\delta\}$. The ball about $([t],\omega)$ contains
the product of the arc of length $d_0$ centered at $[t]$ and the
cap $|\eta-\omega|<d_0/2$. Since
$|\eta-\omega|^2=2(1-\eta\cdot\omega)$, the height of this cap is
$d_0^2/8$. Its area is $2\pi$ times its height, as is seen by
integrating $2\pi\sin\theta\,d\theta$ from the pole.
Thus the denominator is at least $b^N\pi d_0^3/4$, uniformly in
the center.

For the second assertion choose $\delta$ by uniform continuity
so that $|g(q')-g(q)|<\eta$ at distance less than $\delta$. Integrate
this difference on the ball and on its complement separately. Its
absolute average is at most $\eta$ plus $2\sup |g|$ times the
probability of the complement. First let $N\to\infty$ and then let
$\eta\downarrow0$.
\end{proof}

\subsection{Differentiating the averages}
We keep one measure fixed during all the differentiations at
a given point. For this purpose identify $[t]$ with
$(\cos(2\pi t/T),\sin(2\pi t/T))$. Arclength in this coordinate
differs from $dt$ by a constant, which cancels in the probability
measure in \eqref{eq-poly}. Thus we may regard $\mathcal M$ as
$\Sph^1\times\Sph^2$. In these coordinates each factor of $K$
is $(1+a\cdot b)/2$ for points on the corresponding sphere.
Orthogonal maps on the two factors preserve both $K$ and $\mu$.

For a nonzero vector $v$ let
\[
      S_v w=2\frac{v\cdot w}{v\cdot v}v-w .
\]
This orthogonal map fixes $v$ and changes the sign on $v^\perp$.
For unit vectors $a,b$ with $a+b\ne0$ put
$R(a,b)=S_{a+b}S_a$. Then $R(a,a)=I$ and $R(a,b)a=b$, since
$2(a+b)\cdot a=|a+b|^2$. For $x\ne0$ and $y$ close to $x$
apply $R(a,b)$ on each sphere with $a,b$ the corresponding
components of $\Xi(x),\Xi(y)$. Denote the product map by $R_{x,y}$.
It depends smoothly on $(x,y)$ near every $(x,x)$, is the identity
for $y=x$, and sends $\Xi(x)$ to $\Xi(y)$.

Put
\[
 W(y)=(-\log |y|)q_J(y),\qquad
 U_N(y)=W(y)+|y|^2 P_N(\Xi(y)).
\]
For fixed $x$, define
\begin{equation}\label{eq:cartfields}
        B(x,y,q')=W(y)+|y|^2 f(R_{x,y}q') .
\end{equation}
The change of variable $q''=R_{x,y}q'$ in \eqref{eq-poly}
gives the first of the two identities
\begin{equation}\label{eq:avgfields}
  U_N(y)=\int_{\mathcal M}B(x,y,q')\,d\nu_{N,\Xi(x)}(q'),
  \qquad V(y)=B(x,y,\Xi(x)).
\end{equation}
The second follows from \eqref{eq:Vrep}. In particular $y$ varies
in a neighborhood of $x$ in both identities.

Write $G_j(x,q')=D_y^j B(x,x,q')$ for $j=0,1,2$, taking the
derivatives in the second variable before putting $y=x$. Put
\begin{equation}\label{eq:array-function}
 \mathcal D(x,q')=
 \begin{cases}
 D_y^3 B(x,x,q') & q'\notin\mathcal E,\\
 0 & q'\in\mathcal E .
 \end{cases}
\end{equation}
Off $\mathcal E$, $R_{x,y}q'$ remains in the open piece of $q'$
for $y$ sufficiently near $x$. Hence the third derivative here
is well defined.

\begin{lemma}\label{lem:avgfields}
For $j=0,1,2$ the array $G_j$ is continuous for $x\ne0$ and
$q'\in\mathcal M$, and
\[
 D^jU_N(x)=\int_{\mathcal M}G_j(x,q')\,d\nu_{N,\Xi(x)}(q'),
 \qquad D^jV(x)=G_j(x,\Xi(x)).
\]
We have
\begin{equation}\label{eq:UC2}
                U_N\longrightarrow V\quad\text{in }C^2
                \text{ on every compact annulus off }0.
\end{equation}
At order three,
\begin{align}
 D^3U_N(x)&=\int_{\mathcal M}\mathcal D(x,q')\,
                    d\nu_{N,\Xi(x)}(q'),\label{eq:averageD}\\
 D^3V(x)&=\mathcal D(x,\Xi(x))\qquad
                    \text{if }\Xi(x)\notin\mathcal E .\label{eq:diagD}
\end{align}
\end{lemma}
\begin{proof}
The functions $D_y^j B$, $j\le2$, are jointly continuous near
$\{(x,x)\}\times\mathcal M$ because $f$ is $C^2$ on the cylinder.
Thus on a sufficiently small closed ball in $y$ about $x$, the
first and second derivatives are bounded uniformly in $q'$.
Differentiate \eqref{eq:avgfields} twice, keeping $x$ fixed.
The bounds and the mean value theorem justify differentiation
under the integral by dominated convergence, also at each $y$
in the interior of the ball.

For the third differentiation, shrink the ball so that
\[
 \norm{D_y^2B(x,y,q')-D_y^2B(x,x,q')}\le C_x|y-x|
                    \qquad(q'\in\mathcal M).
\]
Indeed $f$ is $C^{2,1}$. Cover the cylinder by finitely many
smaller coordinate neighborhoods whose closures are contained
in charts with Lipschitz second derivatives of $f$. Since
$R_{x,x}=I$, compactness allows one ball for which $R_{x,y}q'$
stays in the corresponding larger chart whenever $q'$ is in
a smaller one. The derivatives of the map in these coordinates
through order three are uniformly bounded on the smaller closed
sets. The chain and product rules give the displayed bound.
The resulting difference quotients in any coordinate direction
are uniformly bounded. For $q'\notin\mathcal E$ they converge to
the corresponding derivative in \eqref{eq:array-function}.
Since $\nu_{N,\Xi(x)}(\mathcal E)=0$, dominated convergence gives
\eqref{eq:averageD}. Applying three derivatives to the second
identity in \eqref{eq:avgfields} on an open piece gives
\eqref{eq:diagD}.

Finally fix a compact annulus $K$ and $j\le2$. By continuity
on $K\times\mathcal M$, $\norm{G_j}\le M$ there. Given $\eta>0$,
choose $\delta>0$ so that $d(q,q')<\delta$ gives
$\norm{G_j(x,q)-G_j(x,q')}<\eta$ uniformly in $x\in K$.
The two identities at order $j$ imply
\[
 \sup_{x\in K}\norm{D^jU_N(x)-D^jV(x)}
 \le\eta+2M\sup_{q\in\mathcal M}\nu_{N,q}\{q'\mid d(q,q')\ge\delta\}.
\]
Use Lemma~\ref{lem:concentration} and then let $\eta\downarrow0$.
This proves \eqref{eq:UC2} across the edges as well.
\end{proof}

For $x=y+s\xi\ne0$ and a linear functional $L$ on matrices,
\eqref{eq:averageD} gives
\[
 \frac{d}{ds}L(D^2U_N(y+s\xi))=
 \int_{\mathcal M} L\big(\mathcal D(x,q')[\xi,\cdot,\cdot]\big)
                       \,d\nu_{N,\Xi(x)}(q').
\]
The same measure occurs for all the entries and all the tests
at $x$.

\subsection{Two test vectors that work on a whole ball}
For a three-index array $A$ write
$A[\xi,p,p]=\sum_{i,j,k} A_{ijk}\xi_i p_j p_k$,
with the entries of a third derivative in the corresponding order.

\begin{lemma}\label{lem:local-tests}
Fix $x_*\ne0$ and $|\xi_*|=1$. There are $r_*,d_*,a_*>0$,
an integer $N_*$ and unit vectors $p_+,p_-$ such that for
\[
 |x-x_*|<r_*,\qquad |\xi|=1,\quad |\xi-\xi_*|<d_*,\qquad N\ge N_*,
\]
one has
\begin{equation}\label{eq:sharp-test}
 D^3U_N(x)[\xi,p_+,p_+]\ge a_*,
 \qquad D^3U_N(x)[\xi,p_-,p_-]\le-a_* .
\end{equation}
We may take $r_*<|x_*|/2$.
\end{lemma}
\begin{proof}
Let $q_*=\Xi(x_*)$. Choose $p_\pm$ by \eqref{eq:common-sign}.
Write $p_1=p_+$, $p_{-1}=p_-$. The number
\[
  4a_*=\min_{i,\,s=\pm1}sT\mathcal T_i[\xi_*,p_s,p_s]
\]
is strictly positive, since there are finitely many incident faces
and $T>0$. On an incident face $i$, take a smooth local extension
$f_i$ from its piece near $q_*$ and form $\mathcal D_i(x,q')$
by using $f_i$ in \eqref{eq:cartfields} and taking three
$y$ derivatives at $y=x$. This expression is jointly continuous
near $(x_*,q_*)$. It agrees with \eqref{eq:array-function}
in the interior of the piece. Moreover
\[
                 \mathcal D_i(x_*,q_*)=T\mathcal T_i .
\]
Indeed, take a sequence from the interior tending to $q_*$,
lift it near $x_*$ by the local inverse of $\Xi$, and apply
\eqref{eq:diagD}. The third derivatives of $V=T u_0$ from that
piece extend to the indicated tensor.

We can therefore choose $r_*,d_*,\delta>0$ so that
\begin{equation}\label{eq:good-patch}
         s\,\mathcal D(x,q')[\xi,p_s,p_s]\ge 2a_*
                       \quad (s=\pm1)
\end{equation}
whenever $x,\xi$ are as in the lemma and $q'\notin\mathcal E$,
$d(q',q_*)<2\delta$. To do this, first avoid the finitely many
nonincident closed pieces, then intersect the neighborhoods of
continuity for both signs on every incident piece. Shrink $r_*$
so that $d(\Xi(x),q_*)<\delta$ and $r_*<|x_*|/2$. For all such $x$,
\eqref{eq:good-patch} thus holds almost everywhere on the ball of
radius $\delta$ about $\Xi(x)$.

On the rest of $\mathcal M$ the same expression is bounded below
by $-M$ independently of $x,\xi,N$. Indeed the local extensions
in \eqref{eq:array-function} are continuous on the corresponding
closed pieces locally in $(x,q')$. A finite cover suffices on the
product of the closed ball about $x_*$ and the cylinder.
Choose $N_*$ by
Lemma~\ref{lem:concentration} so that for $N\ge N_*$ the probability
of that remainder is at most $a_* /(2a_*+M)$. Integrating
\eqref{eq:good-patch} on the ball and using the lower bound on its
complement gives, by \eqref{eq:averageD},
\[
 sD^3U_N(x)[\xi,p_s,p_s]\ge
            2a_*-(2a_*+M)\frac{a_*}{2a_*+M}=a_* .
\]
This proves both inequalities with the same choices.
\end{proof}

\subsection{An estimate on one prescribed annulus}
\begin{lemma}\label{lem:gap-annulus}
Let $K=\{x\mid r_0\le|x|\le r_1\}$, $0<r_0<r_1<\infty$.
There are $N_K\in\mathbb N$ and $c_K>0$ such that
\begin{equation}\label{eq-poly-gap}
      \gap(D^2U_N(x)-D^2U_N(y))\ge c_K|x-y|
                         \qquad(x,y\in K,\ N\ge N_K).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1. Short segments.}
For every $(x_*,\xi_*)\in K\times\Sph^2$ use the open neighborhood
\[
 B_{r_*/2}(x_*)\times
            \{\xi\in\Sph^2\mid |\xi-\xi_*|<d_*\}
\]
with the constants of Lemma~\ref{lem:local-tests}. Take a finite
subcover indexed by $j=1,\ldots,m$, and set
\[
   l=\min\{r_0/2,r_1'/2,\ldots,r_m'/2\},\qquad
   a=\min_j a_j,\qquad N'=\max_j N_j .
\]
Here $r_j'$ denotes the radius $r_*$ of the $j$th application, before
halving. Both $l$ and $a$ are positive.

Suppose $0<|x-y|<l$, $x,y\in K$, and put $\xi=(x-y)/|x-y|$.
Choose one member of the subcover containing $(y,\xi)$. If its
center in the first variable is $x_j$, then for $0\le s\le1$,
\[
 |y+s(x-y)-x_j|\le |y-x_j|+s|x-y|<r_j'/2+l\le r_j'.
\]
Hence the same two vectors from that member work on the whole
segment. For either test vector $p$ the fundamental theorem of
calculus gives
\begin{align*}
 &p^T\big(D^2U_N(x)-D^2U_N(y)\big)p\\
 &\hspace{12mm}=|x-y|\int_0^1
       D^3U_N(y+s(x-y))[\xi,p,p]\,ds .
\end{align*}
For $N\ge N'$ the right side is at least $a|x-y|$ with $p=p_+$
and at most $-a|x-y|$ with $p=p_-$. The largest eigenvalue is the
maximum of the quadratic form on the unit sphere. Applying this to
the matrix and its negative gives \eqref{eq-poly-gap} with $a$ for
these pairs. This step uses the signs on fixed vectors. Integrating
an unspecified family of indefinite matrices would not suffice,
since two opposite indefinite matrices have zero average.

\smallskip
\noindent\emph{Step 2. The separated pairs.}
The set of $(x,y)\in K^2$ with $|x-y|\ge l$ is compact, nonempty
and disjoint from the diagonal. The continuous function
$\gap(D^2V(x)-D^2V(y))$ has there a positive minimum $b$ by
\eqref{ineq-strict} and $V=T u_0$. Choose $N''$ by \eqref{eq:UC2}
so that $\sup_K\norm{D^2U_N-D^2V}\le b/4$ for $N\ge N''$.
Using the Lipschitz bound for $\gap$ at the start of
Section~\ref{sec:formulas} gives the lower bound
$b-2(b/4)=b/2\ge b|x-y|/(4r_1)$. Thus we can take
$N_K=\max(N',N'')$ and $c_K=\min(a,b/(4r_1))$.
For $x=y$ the two sides vanish.
\end{proof}

\subsection{One polynomial for all radii}
\begin{proof}[Proof of Proposition~\ref{prop-main}]
We finish by specifying the order of choices. Applying
Lemma~\ref{lem:gap-annulus} separately to infinitely many annuli
would leave $N$ dependent on the annulus. We will need the lemma
on only one annulus, determined before choosing $N$.

Put $H_N=D^2U_N$. Periodicity of every $P_N$ gives
\[
 U_N(\sigma x)=\sigma^2(U_N(x)+Tq_J(x)),\qquad
 H_N(\sigma x)=H_N(x)+TJ .
\]
The second equality follows by differentiating twice, which
contributes $\sigma^2$ on the left. Iterating and also substituting
$\sigma^{-1}x$ gives
\begin{equation}\label{eq:period-all}
                    H_N(\sigma^k x)=H_N(x)+kTJ
                                  \quad (k\in\mathbb Z).
\end{equation}

Let $K_0=\{x\mid\sigma\le |x|\le1\}$. By \eqref{eq:UC2} take
$N_0$ so that $\sup_{K_0}\norm{H_N}\le C=1+\sup_{K_0}\norm{D^2V}$
for all $N\ge N_0$. Set $S=2C+1$ and
\[
 K_*=\{x\mid\exp(-S-T)\le |x|\le\exp(S)\}.
\]
Take $N_{K_*}$ and $c_{K_*}$ from Lemma~\ref{lem:gap-annulus}.
Fix any $N\ge\max(1,N_0,N_{K_*})$ and put $P=P_N$.

For $x,y\ne0$ write
\[
 x=\sigma^i x',\qquad y=\sigma^j y',\qquad
                 x',y'\in K_0,\quad i,j\in\mathbb Z .
\]
For example, take $i$ to be the integer part rounded down of
$-\log|x|/T$, then $|x'|\in(\sigma,1]$. With $k=i-j$,
\eqref{eq:period-all} yields both equalities
\[
 H_N(x)-H_N(y)=H_N(x')-H_N(y')+kTJ
                       =H_N(\sigma^k x')-H_N(y').
\]
When $|k|T>S$, the first expression has $\gap$ at least
$|k|T-2C>1$, since $\gap(kTJ)=|k|T$. This lower bound is at least
$|x-y|/(2\max(|x|,|y|))$ by the triangle inequality.
When $|k|T\le S$, both arguments in the second expression belong
to $K_*$. In this case we obtain
\begin{align*}
 \gap(H_N(x)-H_N(y))
    &\ge c_{K_*}|\sigma^k x'-y'|
      =c_{K_*}\sigma^{-j}|x-y|\\
    &=c_{K_*}\frac{|y'|}{|y|}|x-y|
      \ \ge\ \sigma c_{K_*}\frac{|x-y|}{\max(|x|,|y|)} .
\end{align*}
Thus the same constant works for every such choice of $P=P_N$,
\begin{equation}\label{eq:normalized-global}
 \gap(D^2U(x)-D^2U(y))
  \ge c_*\frac{|x-y|}{\max(|x|,|y|)}
  \quad (x,y\ne0),\qquad c_*=\min\{1/2,\sigma c_{K_*}\}>0.
\end{equation}
Taking $c_R=c_*/R$ proves \eqref{eq-ann}.
\end{proof}

\section{Proofs of the three theorems}\label{sec:end}

\subsection{A smooth uniformly elliptic operator}

We have estimates for differences of Hessians. We now use these estimates
to find the equation. We first construct a smooth function vanishing on
the prescribed set of Hessians, with a positive definite derivative near
the set. We then extend it to all matrices, keeping quantitative bounds
on the derivative. For nearby points we can integrate a bound on the
derivative along the joining segment. For distant points the segment
may leave the neighborhood, and we use \eqref{eq:gap} directly.

Write $E=\Sym(3)$ in this section. It is a six-dimensional Euclidean
space with inner product $\langle X,Y\rangle=\tr(XY)$ and norm
$\norm X=\langle X,X\rangle^{1/2}$. For general arrays we use
the Euclidean norm of the entries in orthonormal bases. We identify a real linear functional
on $E$ with its representing matrix in this inner product. In particular
the derivative of $F$ in the direction $N$ is $\tr(DF(X)N)$.
For $F\in C^1(E)$, \eqref{eq:ell} is equivalent to
\[
                    \lambda I\le DF(X)\le\Lambda I
                          \qquad (X\in E).
\]
Indeed, apply \eqref{eq:ell} with $N=s vv^T$ for a unit vector $v$,
divide by $s>0$ and let $s\downarrow0$. This gives the two bounds on
$v^TDF(X)v$. Conversely, for $N\ge0$ write
$N=\sum_i a_i v_i v_i^T$ in an orthonormal eigenbasis, where $a_i\ge0$.
The matrix bounds give
$\lambda\sum_i a_i\le\tr(DF(X)N)\le\Lambda\sum_i a_i$.
Use $\sum_i a_i=\tr N$ and integrate the derivative along $X+tN$
for $0\le t\le1$.

\begin{lemma}\label{lem-extension}
Let $S\subset E$ be a nonempty smooth embedded submanifold without
boundary satisfying \eqref{eq:gap} with $S$ in place of $\cH$.
Suppose one of the following holds.
\begin{enumerate}[label={\rm(\roman*)},leftmargin=*]
\item $S$ is compact.
\item $S$ is closed, $S+Q=S$ for some $Q\ne0$, and the translates of
a compact subset of $S$ by $kQ$, $k\in\mathbb Z$, cover $S$.
\item $S$ is relatively closed in $E\setminus\{0\}$,
$0\notin S$ and $b S=S$ for some $b>1$.
\end{enumerate}
In {\rm(i)}, {\rm(ii)} let $K=S$. In {\rm(iii)} let
$K=\{M\in S\mid\norm M\ge r\}$ for any fixed $r>0$.
Then there is a smooth uniformly elliptic operator $F$ on $E$
vanishing on $K$. All its derivatives of positive order are bounded
and the ellipticity constants depend only on $c$ in \eqref{eq:gap}.
\end{lemma}

\begin{proof}
\emph{Step 1. A positive definite normal at a given point.}
Fix $p\in S$ and denote the tangent space $T_pS$ by $W$, viewed
as a linear subspace of $E$. We first prove
\[
                  \gap(M)\ge c\norm M\qquad(M\in W).
\]
In fact there is a smooth curve $p(s)$ in $S$ with $p(0)=p$ and
$p'(0)=M$, obtained by taking a straight line in a coordinate chart.
Apply \eqref{eq:gap} to $p(s),p$ in both orders and divide by $s>0$.
The assertion follows from the continuity of $\gap$ on letting $s$
tend to zero.

Consider the set $\mathcal D=\{C\in E\mid C\ge0,\ \tr C=1\}$.
It is closed and convex. The eigenvalues of $C\in\mathcal D$ are
nonnegative and sum to one, so the sum of their squares is at most
one and at least $1/3$ by Cauchy--Schwarz. Thus $\mathcal D$ is
compact. Choose $C\in\mathcal D$ minimizing the distance to $W$.
Write
\[
             C=M+A_p,\qquad M\in W,\quad A_p\in W^\perp .
\]
Orthogonality gives $\norm{A_p}\le\norm C\le1$. If $v$ is a unit
eigenvector for the smallest eigenvalue of $M$, then
\[
     0\le v^TCv=v^TMv+v^TA_pv\le-c\norm M+\norm{A_p}.
\]
In the last inequality we used $\lambda_1(-M)\ge c\norm M$ and
$|\langle A_p,vv^T\rangle|\le\norm{A_p}$.
Consequently
\[
  \frac1{\sqrt3}\le\norm C\le\norm M+\norm{A_p}
         \le(1+c^{-1})\norm{A_p},\qquad
  \norm{A_p}\ge \alpha:=\frac{c}{\sqrt3(1+c)}.
\]

We need a lower bound on every eigenvalue of $A_p$. For any unit
vector $w$, $C+s(ww^T-C)$ belongs to $\mathcal D$ for $0\le s\le1$.
Let $\Pi^\perp$ denote the orthogonal projection onto $W^\perp$.
By minimality, the right derivative at $s=0$ of
$\norm{A_p+s\Pi^\perp(ww^T-C)}^2$ is nonnegative. Hence
\[
 0\le \langle A_p,ww^T-C\rangle=w^TA_pw-\norm{A_p}^2 .
\]
Indeed, writing $B=\Pi^\perp(ww^T-C)$ and subtracting the
minimum value gives
\[
   0\le 2\langle A_p,B\rangle+s\norm B^2\qquad(0<s\le1)
\]
after division by $s$. Since $A_p\perp W$, we can drop $\Pi^\perp$
in the inner product, and
$\langle A_p,C\rangle=\langle A_p,M+A_p\rangle=\norm{A_p}^2$.
Together with the upper bound on the norm, this gives
\begin{equation}\label{eq:normal-bounds}
               A_p\perp W,\qquad \alpha^2 I\le A_p\le I .
\end{equation}

\smallskip
\noindent\emph{Step 2. A local function vanishing on $S$.}
Write $\Pi=I_E-\Pi^\perp$ for the projection onto $W$.
In a neighborhood of $p$, the manifold is a graph
\[
            p+z+h(z),\quad z\in W,\qquad
            h(z)\in W^\perp,\quad h(0)=0,\quad Dh(0)=0.
\]
Here $z$ ranges over a neighborhood of zero in $W$. Indeed the
differential at $p$ of $X\mapsto \Pi(X-p)$ restricted to $S$ is
the identity on $W$, so the inverse function theorem gives the graph.
The embeddedness ensures that it contains every point of $S$ in a
sufficiently small ambient ball about $p$. The tangent space of the
graph at $p$ is $W$, giving $Dh(0)=0$.

For $X$ near $p$ set
\[
          g_p(X)=\langle A_p,X-p-h(\Pi(X-p))\rangle .
\]
On the graph the second argument of the inner product is $z\in W$,
so $g_p=0$ there. Also $Dg_p(p)=A_p$. Let
$\mathcal B_d(p)=\{X\in E\mid\norm{X-p}<d\}$. By continuity and
\eqref{eq:normal-bounds} we can take $d_p>0$ such that $g_p$ is
smooth on a neighborhood of $\overline{\mathcal B_{2d_p}(p)}$,
vanishes on $S$ there and satisfies
\[
         \lambda_0 I\le Dg_p\le 2I,\qquad \lambda_0=\alpha^2/2
                       \quad\text{on }\overline{\mathcal B_{2d_p}(p)} .
\]
In case (iii) choose $2d_p<\norm p$ as well.
More explicitly, for $Z\in E$,
\[
 Dg_p(X)[Z]=\langle A_p,Z-Dh(\Pi(X-p))[\Pi Z]\rangle .
\]
Thus the difference from $\langle A_p,Z\rangle$ is bounded by
$\norm{Dh(\Pi(X-p))}\norm Z$. Take the ball small enough that
the first factor is at most $\alpha^2/2$, and put $Z=ww^T$ with
$|w|=1$ to obtain both inequalities.

\smallskip
\noindent\emph{Step 3. A uniform neighborhood of $K$.}
In case (i) let $D=S$, and in case (ii) let $D$ be the compact
subset in the hypothesis. In case (iii) take
$D=S\cap\{1\le\norm X\le b\}$, which is compact by relative closedness.
Use the following transformations $T_k$ of $E$ and numbers $a_k$.
\[
 \begin{array}{c|ccc}
       &k&T_k X&a_k\\ \hline
  {\rm(i)}&0&X&1\\
  {\rm(ii)}&k\in\mathbb Z&X+kQ&1\\
  {\rm(iii)}&k\in\mathbb Z&b^k X&b^k
 \end{array}
\]
Thus $DT_k=a_k I_E$, $T_kS=S$, and $S=\bigcup_k T_kD$. In case (iii)
the last assertion follows by choosing $k$ with
$1\le b^{-k}\norm X<b$ for $X\in S$.

Choose finitely many $p_j\in D$ such that the balls
$\mathcal B_{d_j}(p_j)$ cover $D$, where $d_j=d_{p_j}$.
For each $j$ choose a smooth nonnegative function $\psi_j$ supported in
$\overline{\mathcal B_{2d_j}(p_j)}$ and positive on $\mathcal B_{d_j}(p_j)$.
For example use $\exp(-1/(4d_j^2-\norm{X-p_j}^2))$ inside the larger
ball and zero elsewhere. The extension is smooth since each derivative
of $\exp(-1/t)$ for $t>0$ is a polynomial in $1/t$ times $\exp(-1/t)$
and tends to zero at $t=0$. Define
\[
 \psi_{jk}(X)=\psi_j(T_{-k}X),\qquad
 g_{jk}(X)=a_k g_{p_j}(T_{-k}X)
              \quad\text{near }\operatorname{supp}\psi_{jk}.
\]
The factor $a_k$ cancels the derivative of $T_{-k}$, so
$\lambda_0I\le Dg_{jk}\le2I$ on this support. Also $g_{jk}=0$ on
its intersection with $S$.

The supports are locally finite in $E$ in case (ii), since
$\norm{kQ}\to\infty$ as $|k|\to\infty$. In case (iii) they are
locally finite in $E\setminus\{0\}$. Indeed the original finitely many
supports lie in an annulus $d'\le\norm X\le d''$ with $d'>0$, and
only finitely many of its dilates meet any fixed compact subset of
the punctured space. Thus on the open set $V$ where
$\Psi=\sum_{j,k}\psi_{jk}>0$, working off zero in case (iii), we can set
\[
              G(X)=\frac{2}{\lambda_0}
                   \frac{\sum_{j,k}\psi_{jk}(X)g_{jk}(X)}{\Psi(X)}.
\]
To see the finiteness directly in (iii), a dilated support meeting
$\{X\mid u\le\norm X\le v\}$, $0<u<v$, must satisfy
$u/d''\le b^k\le v/d'$. In (ii), if the original supports lie in
$\mathcal B_R(0)$, meeting $\mathcal B_v(0)$ requires
$|k|\norm Q\le v+R$. Thus around each point in the indicated space
both sums reduce to finite sums on a whole neighborhood.
Each product is extended by zero outside the neighborhood where it
is defined. The function is smooth, $V$ contains $S$, and $G=0$ on $S$.
At $p\in S$ the terms from differentiating the weights vanish since
$g_{jk}(p)=0$ whenever $p\in\operatorname{supp}\psi_{jk}$. Hence
\[
 DG(p)=\frac{2}{\lambda_0}
     \sum_{\psi_{jk}(p)>0}\frac{\psi_{jk}(p)}{\Psi(p)}Dg_{jk}(p).
\]
The coefficients inside the sum are positive and add up to one. Thus
\[
              2I\le DG(p)\le (4/\lambda_0)I .
\]
Replacing $X$ by $T_lX$ gives $\psi_{jk}(T_lX)=\psi_{j,k-l}(X)$
and $g_{jk}(T_lX)=a_l g_{j,k-l}(X)$ on the corresponding support.
Shifting the summation index gives $T_lV=V$ and
$G(T_lX)=a_lG(X)$. Differentiating $m$ times, with $l=k$, yields
\[
             D^mG(T_kX)=a_k^{1-m}D^mG(X)\qquad(m\ge1).
\]

Set $L_0=1+4/\lambda_0$. By continuity and compactness of $D$ there
is $d>0$ such that $\{\dist(X,D)\le d\}\subset V$ and
$I\le DG\le L_0I$ on this closed neighborhood. It is compact, so
$\norm{D^mG}$ is bounded there by a number $C_m$ for each $m\ge1$.
If $p=T_k q\in K$ with $q\in D$, then $a_k\ge a_*$, where $a_*=1$
in (i), (ii) and $a_*=r/b$ in (iii), since $\norm p=a_k\norm q$ in (iii).
Take $0<3r_0<a_*d$ and write
\[
                 K_\eta=\{X\in E\mid\dist(X,K)<\eta\}.
\]
For $X\in K_{3r_0}$ choose $p=T_k q\in K$ with $\norm{X-p}<3r_0$.
Then $\norm{T_{-k}X-q}=a_k^{-1}\norm{X-p}<d$. The derivative
identities prove that $K_{3r_0}\subset V$ and
\begin{equation}\label{eq:uniform-tube}
 I\le DG(X)\le L_0I,\qquad
 \norm{D^mG(X)}\le C_m a_*^{1-m}\quad(X\in K_{3r_0},\ m\ge1).
\end{equation}
Here $L_0$ depends only on $c$. The radius $r_0$ and the bounds on
higher derivatives may depend on the manifold and, in (iii), on $r$.

\smallskip
\noindent\emph{Step 4. Extension to all of $E$.}
The functions used to extend $G$ will be translates of the function
\[
 \mathcal P(B)=\max_{I\le A\le LI}\tr(AB),
 \qquad
 L=\max\{L_0,1+(1+\sqrt3)/c\}.
\]
The maximum is attained since the set of admissible $A$ is compact.
For any such $A$ we have $\norm A\le\sqrt3L$, and
$\tr N\le\tr(AN)\le L\tr N$ for $N\ge0$. Therefore
\[
 \begin{aligned}
 |\mathcal P(B)-\mathcal P(B')|&\le\sqrt3L\norm{B-B'},\\
 \tr N\le\mathcal P(B+N)-\mathcal P(B)&\le L\tr N\qquad(N\ge0).
 \end{aligned}
\]
For instance, take the maximum in $A$ in
$\tr(AB)+\tr N\le\tr(A(B+N))\le\tr(AB)+L\tr N$.

For $p,q\in K$ and $B=p-q$, choose a unit eigenvector $v$ of $B$
for $\lambda_1(B)$. The admissible matrix $I+(L-1)vv^T$ gives
\[
   \mathcal P(B)\ge\tr B+(L-1)\lambda_1(B)
     \ge (-\sqrt3+(L-1)c)\norm B\ge\norm B .
\]
We used $|\tr B|=|\langle I,B\rangle|\le\sqrt3\norm B$ and
\eqref{eq:gap}. This positive lower bound is useful for points
whose joining segment may leave the neighborhood in
\eqref{eq:uniform-tube}.

Choose $0<\eta<r_0$ with
$2(1+\sqrt3L+\sqrt3 L_0)\eta\le r_0$. We claim
\begin{equation}\label{eq-near}
          G(X)-G(Y)\le\mathcal P(X-Y)\qquad(X,Y\in K_\eta).
\end{equation}
If $\norm{X-Y}<r_0$, every point of the segment is at distance
less than $\eta+r_0<3r_0$ from $K$. Thus $DG$ along the segment
is admissible in the maximum, and
\[
 G(X)-G(Y)=\int_0^1\langle DG(Y+t(X-Y)),X-Y\rangle\,dt
              \le\mathcal P(X-Y).
\]
If $\norm{X-Y}\ge r_0$, choose $p,q\in K$ with $\norm{X-p}<\eta$
and $\norm{Y-q}<\eta$. Now $G(p)=G(q)=0$. Since the short segments
from $X$ to $p$ and from $Y$ to $q$ are in $K_\eta$, we have
$G(X)-G(Y)\le |G(X)|+|G(Y)|\le 2\sqrt3 L_0\eta$. On the other hand
\[
 \begin{aligned}
  \mathcal P(X-Y)&\ge\mathcal P(p-q)-2\sqrt3 L\eta\\
                 &\ge r_0-2(1+\sqrt3 L)\eta\ge2\sqrt3 L_0\eta.
 \end{aligned}
\]
This proves \eqref{eq-near} in both cases.

For $X\in E$ let
\[
             f(X)=\inf_{Y\in K_\eta}\{G(Y)+\mathcal P(X-Y)\}.
\]
For $X\in K_\eta$ every term is at least $G(X)$ by \eqref{eq-near},
and choosing $Y=X$ gives equality. In particular $f$ is finite at
some $X_0$ since $K\ne\emptyset$. In (iii) this follows by multiplying
any $p\in S$ by a sufficiently large power of $b$. The terms defining
$f(X)$ differ from the corresponding terms for $f(X_0)$ by at most
$\sqrt3 L\norm{X-X_0}$, uniformly in $Y$. Taking infima gives finite
upper and lower bounds for $f(X)$. The same argument for arbitrary
pairs proves that $f$ is $\sqrt3 L$-Lipschitz. Finally for $N\ge0$
each term increases by a number in $[\tr N,L\tr N]$ when $X$ is
replaced by $X+N$. Taking the infimum gives \eqref{eq:ell} for $f$
with constants $1,L$.

\smallskip
\noindent\emph{Step 5. Smoothing without changing the zero values on $K$.}
Choose $\varphi\in C_c^\infty(E)$ nonnegative, supported in the
unit ball and of integral one for Euclidean volume on $E$. For $s>0$
let $\varphi_s(X)=s^{-6}\varphi(X/s)$ and
\[
        f_s=f*\varphi_s,\qquad
        \chi=\mathbf 1_{K_{\eta/2}}*\varphi_{\eta/6}.
\]
Both functions are smooth. Differentiation of the kernel is justified
on every compact set since the integrals there involve a fixed bounded
set and the other factor is locally bounded. We have $0\le\chi\le1$,
$\chi=1$ on $K_{\eta/3}$ and
$\operatorname{supp}\chi\subset\{\dist(X,K)\le2\eta/3\}\subset K_\eta$
by the triangle inequality. Every derivative of $\chi$ is bounded by
the $L^1$ norm of the corresponding derivative of $\varphi_{\eta/6}$.
For each fixed ball of $X$'s, difference quotients with step at
most one of any derivative of $\varphi_s(X-Y)$ vanish outside a
fixed larger ball of $Y$'s and are bounded there by the next
derivative. Thus dominated convergence applies. The cutoff claims
use only $\eta/3+\eta/6=\eta/2$ and $\eta/2+\eta/6=2\eta/3$.

One may instead convolve the $5/\eta$-Lipschitz function
\[
 g(X)=\sup\big(\{0\}\cup
 \{\min(1,3-5\norm{X-A}/\eta)\mid A\in K\}\big)
\]
with $\varphi_{\eta/16}$. The Lipschitz bound is common to all terms,
hence passes to their supremum and to the average. The average is
one on $K_{\eta/3}$ and vanishes outside $K_{2\eta/3}$, since
$1/3+1/16<2/5$ and $3/5+1/16<2/3$.

The ellipticity inequalities for $f$ at $X-Z$ and $X-Z+N$ survive
integration against $\varphi_s(Z)\,dZ$. Therefore $I\le Df_s\le LI$.
Also
\[
   |f_s(X)-f(X)|
     \le\int_E\sqrt3 L\norm Z\varphi_s(Z)\,dZ\le\sqrt3 Ls .
\]
For $m\ge1$ the integral of $D^m\varphi_s$ is zero, by integration of
a derivative of a compactly supported function. Thus
\[
 \begin{aligned}
  D^mf_s(X)&=\int_E (f(X-Z)-f(X))D^m\varphi_s(Z)\,dZ,\\
  \norm{D^mf_s(X)}&\le\sqrt3 Ls^{1-m}
                 \int_E\norm Z\,\norm{D^m\varphi(Z)}\,dZ .
 \end{aligned}
\]
The subtraction is made after differentiating the kernel. In particular
there is no need to differentiate $f$.
Indeed each component of $D^m\varphi_s$ integrates to zero first
in any one of its differentiation variables by the fundamental
theorem of calculus, and then in the remaining variables by Fubini.
In the estimate put $Z=sY$. The factor $s^{-6-m}$ from the kernel
derivative is multiplied by $s^6$ from volume and $s$ from $\norm Z$.

Put $F=f_s+\chi(G-f_s)$, extending the product by zero outside
$K_\eta$. This is smooth since the support of $\chi$ is separated
from the complement of $K_\eta$. We have $F=G$ on $K_{\eta/3}$.
On $K_\eta$ we compute
\[
              DF=(1-\chi)Df_s+\chi DG+(G-f_s)D\chi .
\]
The first two terms together lie between $I$ and $LI$. The last
term has norm at most $\sqrt3 Ls\sup_E\norm{D\chi}$ since $G=f$ on
$K_\eta$. Choose $s>0$ so that this bound is at most $1/2$.
The absolute value of the quadratic form of the error on any unit
vector is then at most $1/2$. Outside $K_\eta$ we have $DF=Df_s$.
It follows that
\[
                    \tfrac12 I\le DF\le (L+\tfrac12)I
                         \qquad\text{on }E .
\]
These bounds depend only on $c$. By \eqref{eq:uniform-tube} and the
bounds on $D^mf_s$, every derivative of $G-f_s$ is bounded on
$K_\eta$, including the function itself by $G=f$ there. The product
rule gives the claimed bounds on all derivatives of $F$ of positive
order.
To make the bound explicit, put $U_j=\sup_E\norm{D^j\chi}$ and
$V_j=\sup_{K_\eta}\norm{D^j(G-f_s)}$, with $D^0$ denoting the
function itself. In particular $V_0\le\sqrt3Ls$. For $m\ge1$,
\[
 \sup_E\norm{D^mF}\le\sup_E\norm{D^mf_s}
                 +\sum_{j=0}^m \binom m j U_jV_{m-j}.
\]
Each term is obtained by assigning $j$ of the $m$ derivatives to
$\chi$. Permuting the indices does not change the Euclidean norm
of the tensor product, which equals the product of the two norms.
Outside $K_\eta$ the correction vanishes on a neighborhood.
\end{proof}

\subsection{The equation at the origin}

For the sign convention in \eqref{eq:ell}, an upper test function
$\phi$ for $v$ at $x_0$ must satisfy $F(D^2\phi(x_0))\ge0$.
Here $\phi$ is $C^2$ near $x_0$, $v(x_0)=\phi(x_0)$ and
$v\le\phi$ in a neighborhood of $x_0$. For a lower test the two
inequalities are reversed. The following lemma applies regardless
of the size of the Hessian near the origin.

\begin{lemma}\label{lem-visc}
Let $v\in C^1(B_1)\cap C^2(B_1\setminus\{0\})$ satisfy \eqref{eq-u}
classically off $0$. Then $v$ solves \eqref{eq-u} in $B_1$ in the
viscosity sense.
\end{lemma}
\begin{proof}
First, \eqref{eq:ell} implies continuity. For $B\in E$ and
$d=\norm B$, the bounds $-dI\le B\le dI$ give
\[
  F(M)-3\Lambda d\le F(M-dI)\le F(M+B)\le F(M+dI)
                                      \le F(M)+3\Lambda d .
\]
At $x_0\ne0$ an upper contact gives $D^2v(x_0)\le D^2\phi(x_0)$,
so $0=F(D^2v(x_0))\le F(D^2\phi(x_0))$. A lower contact gives
the reversed inequality.

Suppose $\phi$ touches $v$ from above at $0$. Choose $R\in(0,1)$
so that $\phi$ is defined in a neighborhood of $\overline B_R$ and
$v\le\phi$ on $\overline B_R$. For $0<s<R$, let $x_s$ maximize
\[
           w_s(x)=v(x)-\phi(x)-s|x|^2-s^2x_1
                          \quad\text{on }\overline B_R .
\]
The function is continuous and $w_s(0)=0$. On the boundary we have
$w_s\le-sR^2+s^2R<0$, so the maximum occurs in $B_R$.
Since $v-\phi$ has a local maximum at zero, $Dv(0)=D\phi(0)$.
Therefore $Dw_s(0)=-s^2e_1\ne0$ and $x_s\ne0$. The linear
perturbation is used precisely to exclude the origin. Moreover
\[
          0\le w_s(x_s)\le -s|x_s|^2+s^2|x_s|,
                     \qquad 0<|x_s|\le s .
\]
At this nonzero maximum $D^2w_s(x_s)\le0$. Hence
\[
             0=F(D^2v(x_s))\le F(D^2\phi(x_s)+2sI).
\]
As $s\downarrow0$, continuity gives $0\le F(D^2\phi(0))$.
If $\phi$ is a lower test, then $-\phi$ is an upper test for
$-v$, which solves the equation with $\widetilde F(M)=-F(-M)$
off zero. This operator satisfies \eqref{eq:ell} with the same
constants, since
$\widetilde F(M+N)-\widetilde F(M)=F(-M)-F(-M-N)$.
We obtain $0\le\widetilde F(-D^2\phi(0))=-F(D^2\phi(0))$.
\end{proof}

\subsection{Application to the three functions}

We first prove Theorem~\ref{thm-log}, and then use the same $T$
and $P$ to prove Theorems~\ref{main-thm} and~\ref{thm-power}.
We record three elementary observations to be used in the proofs.
First, let $H:\R^3\setminus\{0\}\to E$ be a smooth map with
$\operatorname{rank} DH(x)=3$ at every point. Suppose that whenever
$H(x_j)\to H(x)$, one can pass to a subsequence and choose $y_j$
such that $H(y_j)=H(x_j)$ and $y_j\to x$. Then the image of $H$
is a smooth embedded submanifold without boundary.

Indeed at $x$ we can select three components of $H$ in a basis of $E$
for which the $3\times3$ derivative is invertible. By the inverse
function theorem these components give coordinates in an open
neighborhood $O$ of $x$. In these coordinates the other three
components are smooth functions, so $H(O)$ is a graph over an
open set. Some ball about $H(x)$ intersects the whole image only in
$H(O)$. Otherwise there would be $H(x_j)\notin H(O)$ with
$\norm{H(x_j)-H(x)}<1/j$. The points $y_j$ in the stated condition
would eventually belong to $O$, a contradiction. This proves the
assertion. Allowing $y_j$ to differ from $x_j$ accounts for the
periodicity of $D^2u$.
In particular the local graph gives the subspace topology on this
part of the image. In the chosen splitting $E=\R^3\times\R^3$,
write the graph as $(z,\gamma(z))$. The coordinate change
$(z,w)\mapsto(z,w-\gamma(z))$ has smooth inverse
$(z,w)\mapsto(z,w+\gamma(z))$. On the ball just obtained, shrunk
so that its projection lies in the domain of $\gamma$, the image
is therefore carried onto the intersection of an open set with
$\R^3\times\{0\}$.

Second, let $g$ be a continuous vector field on $B_1$ or on $\R^3$,
$C^1$ off $0$, with $g(0)=0$. For $0<\theta\le1$, suppose
\begin{equation}\label{eq:modulus-input}
      |g(x)|\le C|x|^\theta,\qquad
      \norm{Dg(x)}\le C|x|^{\theta-1}\qquad(x\ne0).
\end{equation}
Then $|g(x)-g(y)|\le 6C|x-y|^\theta$. To prove this, take $x\ne y$
and set $s=|x-y|$. If $\min(|x|,|y|)\le2s$, both radii are at most
$3s$. The first bound gives $|g(x)-g(y)|\le 2C(3s)^\theta$.
Otherwise each point $z$ of the segment is in the domain and
$|z|\ge |x|-s>s$. As $\theta-1\le0$, we have
$\norm{Dg(z)}\le Cs^{\theta-1}$. Integration along the segment gives
$|g(x)-g(y)|\le Cs^\theta$.

Third, given $0<a<1$, let $\mathcal A_a=\{x\mid a\le|x|\le1\}$.
For every $x\ne0$ there is $k\in\mathbb Z$ with $a^kx\in\mathcal A_a$.
Indeed, with $\ell=-\log a>0$, choose $k=\lceil\log|x|/\ell\rceil$.
Then $-\ell<\log|x|-k\ell\le0$, so $a<|a^kx|\le1$.
We shall use this with $a=\exp(-T)$ and $a=\rho$.

For the logarithmic and power solutions write $r_x=|x|$, $\omega=x/r_x$,
$t=-\log r_x$ and
\[
                         R(x)=r_x^2 P(t,\omega)\qquad(x\ne0).
\]
We have $|R(x)|\le C r_x^2$ and $|DR(x)|\le C r_x$ globally.
In fact $P$ and its first derivatives are bounded on
$[0,T]\times\Sph^2$ and periodic in $t$. To compute the derivatives
in $\omega$ use the polynomial extension of $P$ in that variable.
Since $Dt=-\omega/r_x$ and
$D\omega=(I-\omega\omega^T)/r_x$, the chain rule gives
\[
 DR(x)=r_x\big(2P\omega-P_t\omega
                 +(I-\omega\omega^T)D_\omega P\big).
\]
All constants here are independent of $\eps$.

\begin{proof}[Proof of Theorem~\ref{thm-log}]
By \eqref{def-U}, $U=tq_J+R$ is real analytic off $0$.
Put $\sigma=\exp(-T)$. In \eqref{def-U} the substitution
$x\mapsto\sigma x$ adds $T$ to $t$ and leaves $\omega$ unchanged.
Since $q_J(\sigma x)=\sigma^2q_J(x)$ and $P$ is periodic in $t$,
this proves \eqref{eq-period}, including at $0$ since both sides
vanish there.

We explain why \eqref{eq-log} follows from \eqref{eq-period}.
For this implication it suffices that $U$ be $C^2$ away from $0$.
Write $H=D^2U$ there. Differentiating \eqref{eq-period} twice and
cancelling $\sigma^2$ gives $H(\sigma x)=H(x)+TJ$. Since
$\log(1/|\sigma x|)=\log(1/|x|)+T$, the function
\[
                  H(x)-J\log(1/|x|)
\]
is unchanged when $x$ is replaced by $\sigma x$, hence also by
$\sigma^kx$ for every $k\in\mathbb Z$. It is continuous on the
compact annulus $\mathcal A_\sigma$. By the third observation its
bound there holds for all $x\ne0$, proving \eqref{eq-log}.

We now estimate the function and its first two derivatives directly.
Since $|Jx|=|x|$, we have $|q_J(x)|\le r_x^2/2$. Thus
\[
 \begin{aligned}
 |U(x)|&\le C r_x^2(1+|t|),\\
 DU(x)&=tJx-q_J(x)\omega/r_x+DR(x)=tJx+O(r_x),\\
 D^2U(x)&=tJ+O(1).
 \end{aligned}
\]
The last estimate is \eqref{eq-rough} for $U$, so it holds for
all $x\ne0$ and implies \eqref{eq-log}. Since
$r_x(1+|t|)\to0$ as $x\to0$, we obtain $DU(0)=0$ and $DU$ is
continuous at $0$.

For $0<\nu<1$ and $0<r_x\le1$,
\[
    r_x^{1-\nu}(1+t)
       =\exp(-(1-\nu)t)(1+t)\le 1+(1-\nu)^{-1}
\]
by $\exp(s)\ge s$ for $s\ge0$. The estimates on $DU,D^2U$
therefore imply \eqref{eq:modulus-input} for $g=DU$ on $B_1$
with $\theta=\nu$. This gives $U\in C^{1,\nu}(B_1)$ for each
such $\nu$. On the other hand
$|DU(x)-DU(0)|/r_x\ge t-C$ as $x\to0$, proving the failure of
$C^{1,1}$ on every ball about zero.

Let $S$ be the image of $H=D^2U$ on punctured space.
If $H(x_j)$ converges in $E$, then
\[
     \sqrt3\,|\log |x_j||=\norm{J\log(1/|x_j|)}
                                \le \norm{H(x_j)}+C
\]
is bounded. Thus $x_j$ stays in a compact annulus, and a
subsequence tends to $z\ne0$. Its image tends to $H(z)$, proving
that $S$ is closed. If the limit was $H(x)$, then $z=x$ by
injectivity in Lemma~\ref{lem-hess}. The rank condition there and
the first observation above give embeddedness.

The identity $H(\sigma x)=H(x)+TJ$ gives $S+TJ=S$, since
$x\mapsto\sigma x$ maps the punctured space onto itself.
By the third observation, $S$ is covered by
translates of $H(\{\sigma\le|x|\le1\})$ by $kTJ$ for
$k\in\mathbb Z$. The latter image is compact. By \eqref{eq:gap}
from Lemma~\ref{lem-hess}, we may apply Lemma~\ref{lem-extension}(ii)
with $Q=TJ\ne0$. We obtain a smooth uniformly elliptic $F$
vanishing on $S$, with all derivatives of positive order bounded.
This gives the equation off zero. Lemma~\ref{lem-visc} gives it at
zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main-thm}]
Take $\rho\in(0,1)$ sufficiently small for Lemma~\ref{lem-hess}
to hold and take $u$ from \eqref{def-u}. It is real analytic off
$0$ and satisfies \eqref{eq-bounded} with $s=\rho$. Substituting
$\rho^{-1}x$ for $x$ gives $u(\rho^{-1}x)=\rho^{-2}u(x)$.
Iteration in both directions and differentiation away from $0$
give, for $k\in\mathbb Z$,
\[
 u(\rho^k x)=\rho^{2k}u(x),\qquad
 Du(\rho^k x)=\rho^k Du(x),\qquad D^2u(\rho^k x)=D^2u(x).
\]
Indeed each differentiation with respect to $x$ introduces a
factor $\rho^k$ on the left. Every $x\ne0$ has some such multiple
in the compact annulus $\mathcal A_\rho=\{\rho\le |x|\le1\}$.
Thus $S$, the image of $H=D^2u$ on punctured space, is the
continuous image of $\mathcal A_\rho$ and is compact.

If $H(x_j)\to H(x)$, choose $k_j$ with $\rho^{k_j}x_j\in\mathcal A_\rho$.
Along a subsequence these points tend to $z\in\mathcal A_\rho$.
Then $H(z)=H(x)$ and Lemma~\ref{lem-hess} gives $z=\rho^l x$
for some $l\in\mathbb Z$. Hence $y_j=\rho^{k_j-l}x_j$ tend to
$x$ with $H(y_j)=H(x_j)$. Since the rank condition is also in
Lemma~\ref{lem-hess}, the first observation proves embeddedness.
The estimate \eqref{eq:gap} holds on $S$ by the same lemma.
Lemma~\ref{lem-extension}(i) gives a smooth uniformly elliptic $F$
vanishing on $S$. Thus $u$ satisfies \eqref{eq-u} off $0$.

The functions $|u(x)|/|x|^2$, $|Du(x)|/|x|$ and
$\norm{D^2u(x)}$ are invariant under $x\mapsto\rho x$. They are
bounded on $\mathcal A_\rho$, hence on punctured space. Since
$u(0)=0$, the first bound gives differentiability at $0$ with
$Du(0)=0$, and the second gives continuity of $Du$ there. Applying
\eqref{eq:modulus-input} to $Du$ with $\theta=1$ proves the
global Lipschitz estimate for $Du$. This is the meaning of
$u\in C^{1,1}(\R^3)$ here. Lemma~\ref{lem-visc} gives the equation
at $0$. As in the proof of Theorem~\ref{thm-log}, all derivatives
of $F$ of positive order are bounded by Lemma~\ref{lem-extension}.

If $u$ were twice differentiable at zero, we would have
$u(h)=q_A(h)+o(|h|^2)$ for some symmetric $A$. Indeed, writing
$Du(h)=Bh+o(|h|)$ and using $u(0)=0$ gives
\[
 u(h)=\int_0^1 Du(sh)\cdot h\,ds
     =\tfrac12 h^TBh+o(|h|^2),\qquad A=\tfrac12(B+B^T).
\]
Here $|Du(sh)-B(sh)|\le\eta s|h|$ for every $0\le s\le1$ once
$|h|$ is small enough for a given $\eta>0$.
For each fixed $x\ne0$ we would
then have
\[
         u(x)=\rho^{-2k}u(\rho^kx)=q_A(x)+o(1)\qquad(k\to\infty).
\]
This forces $u=q_A$ everywhere, so $H$ is constant and $DH$ has
rank zero, contradicting Lemma~\ref{lem-hess}. The same argument
excludes every expansion $u(h)=c+\ell(h)+B(h,h)+o(|h|^2)$ with
$\ell$ linear and $B$ bilinear. In fact $u(0)=0$ and $Du(0)=0$
give $c=0$ and $\ell=0$. Substituting $h=\rho^kx$ as above then
gives $u(x)=B(x,x)$ for every $x$.

It remains to determine all the scales in \eqref{eq-bounded} for
this fixed $u$. Suppose $0<s<1$ and $u(sx)=s^2u(x)$ for every $x$.
Differentiating twice at $x\ne0$ gives $s^2H(sx)=s^2H(x)$.
Fix one such $x$. Since $H(sx)=H(x)$, Lemma~\ref{lem-hess} gives
$sx=\rho^k x$ for some $k\in\mathbb Z$. Thus $s=\rho^k$, and
$0<s<1$ and $0<\rho<1$ imply $k\ge1$. Conversely, the iteration
at the start of the proof gives \eqref{eq-bounded} for each such
$k$, including at $x=0$. In particular, $\rho$ is the largest
contracting scale for the solution constructed with this $\rho$.
\end{proof}

Restricting this solution to $B_1$ gives a negative answer to
Question~\ref{q-reg} in dimension three, since it is not twice
differentiable at the origin.

\begin{proof}[Proof of Theorem~\ref{thm-power}]
With $T$ and $P$ as in the proof of Theorem~\ref{thm-log}, take
$u_\eps$ from \eqref{def-power}, using the formula on all of
$\R^3\setminus\{0\}$ for the moment. It is real analytic there.
For $0<\eps<1$ we have
\[
 \begin{aligned}
 u_\eps(x)&=r_x^{-\eps}(\eps^{-1}q_J(x)+R(x)),\\
 Du_\eps(x)&=r_x^{-\eps}
  \left(\eps^{-1}Jx+DR(x)
          -\frac{\omega}{r_x}\big(q_J(x)+\eps R(x)\big)\right).
 \end{aligned}
\]
We have used $D r_x^{-\eps}=-\eps r_x^{-\eps-1}\omega$.
The bounds on $R,DR$, together with \eqref{eq-rough} for $u_\eps$,
give a constant $C\ge1$ independent of $x\ne0$ and small $\eps$
such that
\[
 \begin{aligned}
 |r_x^\eps Du_\eps(x)-\eps^{-1}Jx|&\le Cr_x,\\
 \norm{r_x^\eps D^2u_\eps(x)-\eps^{-1}J}&\le C .
 \end{aligned}
\]
Choose $\eps_0\in(0,1)$ small enough for Lemma~\ref{lem-hess} and
these estimates to hold for $0<\eps<\eps_0$, and so that
$C\eps_0\le1/2$. Since $|Jx|=r_x$ and $\norm J=\sqrt3$, the
triangle inequality and its reverse give
\begin{equation}\label{eq:power-bounds}
 \begin{aligned}
 \frac1{2\eps}r_x^{1-\eps}
      &\le |Du_\eps(x)|\le \frac{2}{\eps}r_x^{1-\eps},\\
 \frac1{2\eps}r_x^{-\eps}
      &\le \norm{D^2u_\eps(x)}\le \frac{3}{\eps}r_x^{-\eps}.
 \end{aligned}
\end{equation}

From the formula for $u_\eps$ we get
$|u_\eps(x)|\le C_\eps r_x^{2-\eps}$, so $Du_\eps(0)=0$.
The gradient bound gives continuity there. By
\eqref{eq:modulus-input} with $\theta=1-\eps$,
$u_\eps\in C^{1,1-\eps}(B_1)$. For every $\nu>1-\eps$,
\[
        \frac{|Du_\eps(x)-Du_\eps(0)|}{r_x^\nu}
                   \ge (2\eps)^{-1} r_x^{1-\eps-\nu}
                              \longrightarrow\infty\quad(x\to0).
\]
This proves $u_\eps\notin C^{1,\nu}(B_r)$ for every
$1-\eps<\nu\le1$ and every $0<r<1$.

Let $H=D^2u_\eps$ on punctured space and let $S$ be its image.
With $\sigma=\exp(-T)$, periodicity of $P$ gives
$u_\eps(\sigma x)=\sigma^{2-\eps}u_\eps(x)$ for every $x$.
Differentiating twice off $0$ gives
$H(\sigma x)=\sigma^{-\eps}H(x)$, hence $bS=S$ for
$b=\exp(\eps T)>1$.

By \eqref{eq:power-bounds}, $S$ avoids zero. If $H(x_j)$ converges to a nonzero
matrix, we have $0<c_1\le \norm{H(x_j)}\le c_2$ for all large $j$.
Solving the two inequalities of \eqref{eq:power-bounds} for the
radii gives
\[
     (2\eps c_2)^{-1/\eps}\le |x_j|\le
                           (3/(\eps c_1))^{1/\eps}.
\]
The sequence has a subsequence tending to $z\ne0$, and its images
converge to $H(z)$. This proves relative closedness in
$E\setminus\{0\}$. As in the logarithmic case, injectivity and
the rank in Lemma~\ref{lem-hess} give embeddedness.
One can also see the compactness assertion from scaling. Write
$x=\sigma^k y$, $k\in\mathbb Z$, $\sigma\le|y|\le1$, using the third
observation. If $m,M$ are the positive minimum and maximum of $\norm H$
on this annulus, then $H(x)=b^kH(y)$ gives $c_1/M\le b^k\le c_2/m$ whenever
$c_1\le\norm{H(x)}\le c_2$. Only finitely many $k$ occur.

We only need the equation on $B_1$. Indeed
$H(x)$ tends to zero at infinity, but for $0<|x|<1$ we have
$\norm{H(x)}\ge1/(2\eps)$ by \eqref{eq:power-bounds}.
Taking $r=1/(2\eps)$ in Lemma~\ref{lem-extension}(iii) thus
gives a smooth uniformly elliptic operator, which we denote by
$F_\eps$, with $F_\eps(H(x))=0$ throughout the punctured ball.
Lemma~\ref{lem-visc} gives the equation at $0$.
For each $\eps$ all derivatives of $F_\eps$ of positive order are
bounded. The ellipticity constants depend only on $c$ in
\eqref{eq:gap}, and Lemma~\ref{lem-hess} gives the same $c$ for all
$0<\eps<\eps_0$. Thus we may choose $\lambda$ and $\Lambda$
independently of $\eps$.
\end{proof}

\section*{Guide to the formal proof}\label{sec:verification}

The accompanying files use Lean~4.24.0 and Mathlib~4.24.0.
The principal declaration is \texttt{Singular3D.Verified.paper}
in \texttt{Paper/Verified.lean}. It has no hypotheses. In the
table below the names in the second column are relative to
\texttt{Singular3D.Verified}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Statement & Lean declaration\\ \hline
Question~\ref{q-reg} in dimension three & \texttt{question11}, \texttt{counterexample}\\
Theorem~\ref{main-thm} (all contracting scales) & \texttt{theorem12}\\
Consequence \eqref{eq-log} of \eqref{eq-period} & \texttt{explicit\_log\_of\_period}\\
Theorems~\ref{thm-log} and \ref{thm-power} with the same $T$
    & \texttt{common\_period}\\
Proposition~\ref{prop-main} & \texttt{proposition21}\\
Proposition~\ref{prop-main} in terms of eigenvalues & \texttt{proposition21\_spectral}\\
Estimate \eqref{eq:normalized-global} & \texttt{normalized}\\
Proposition~\ref{prop-global} & \texttt{proposition73}\\
All three formulas from a single average & \texttt{simultaneous}\\
\hline
\end{tabular}
\end{center}

In \texttt{Paper/Explicit.lean}, \texttt{explicit\_main} gives
Theorems~\ref{main-thm}--\ref{thm-power} and the negative answer to
Question~\ref{q-reg}. For each sufficiently small $\rho$ the same
$u$ works for every $s\in(0,1)$. The file \texttt{ExactScales.lean}
proves the equivalence from Lemma~\ref{lem-hess} and also from
maximality of $\rho$. The proof of \texttt{explicit\_log\_of\_period}
uses \texttt{Singular3D.log\_of\_period} in \texttt{LogConsequence.lean}
and needs only \eqref{eq-period}, $T>0$ and $C^2$ regularity off $0$.
The statement of \texttt{explicit\_separation} displays the polynomial
and both unit test vectors for \eqref{eq:normalized-global}.

In \texttt{Paper/Proposition21.lean},
\texttt{Singular3D.smoothing\_exists21} supplies the averaging data
and \texttt{Singular3D.proposition21} proves Proposition~\ref{prop-main}.
Its spectral form, \texttt{proposition21\_spectral}, uses both largest
eigenvalues and gives $c_R=c_*/R$. The file \texttt{Check21.lean}
checks this proof without importing the main theorems.
The file \texttt{Replay.lean} checks that this spectral statement and
the three statements in \texttt{Explicit.lean} use only Lean and
Mathlib constants and resubmits the logical declarations to Lean's
kernel over Mathlib.

We use real Euclidean space indexed by \texttt{Fin 3}, with coordinates
$0,1,2$. The Hessian is the derivative of the Fr\'echet derivative.
The files \texttt{Question.lean} and \texttt{MatrixStatements.lean} in
\texttt{Paper} give the trace inequalities, both viscosity tests, the
Frobenius norm and the interpretation of $\lambda_1$ as the largest
eigenvalue.

For Proposition~\ref{prop-global}, \texttt{CrossConclusion.lean}
combines the two arcs with Lemma~\ref{lem-cross}.
The files \texttt{EarlySelection.lean} and
\texttt{VariationalReturns.lean} supply the comparisons used in
\texttt{DirectAssembly.lean}. They use the same coefficients from
Section~\ref{sec:controls}.
Proposition~\ref{prop-main} then follows by the polynomial averaging
of Section~\ref{sec:approx}.

In \texttt{Profiles.lean}, \texttt{simultaneous} fixes one motion.
Every sufficiently late average gives a polynomial for which all
three constructions work. We may then fix the constant in
Lemma~\ref{lem-hess} and both ellipticity constants before choosing
$\rho$ or $\eps$. The operator may depend on these choices. Either
nearest integer works in case of a tie.

The file \texttt{Audit.lean} prints the statements and checks all
axiom dependencies. Lean sometimes uses finite inequalities in
place of limits. The verification covers the mathematical declarations
in Lean. The historical discussion and results cited for background
are outside its scope.

\end{document}